\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{needspace}
\usepackage{aliascnt}
\usepackage[hidelinks]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\hypersetup{pdflang={en-US},
  pdftitle={Projectively induced Kähler--Einstein metrics. Codimension three, small degree and anticanonical obstructions},
  pdfauthor={Mirel Caib{\u a}r, Andrea Loi, Roberto Mossa}}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\crefname{theorem}{Theorem}{Theorems}
\Crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{remark}{Remark}{Remarks}
\Crefname{remark}{Remark}{Remarks}

\newcommand{\PP}{\mathbb P}
\newcommand{\CC}{\mathbb C}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\OO}{\mathcal O}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Sec}{\operatorname{Sec}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\FS}{\mathrm{FS}}

\title[Projectively induced K\"ahler--Einstein metrics]
{Projectively induced K\"ahler--Einstein metrics\\[3pt]
 \normalfont\scshape Codimension three, small degree\\
 and anticanonical obstructions}

\author{Mirel Caib\u{a}r, Andrea Loi, and Roberto Mossa}


\begin{document}
{\fontencoding{OT1}\footnotesize\selectfont}

\begin{abstract}
We classify the images of holomorphic isometric immersions of connected
K\"ahler--Einstein $n$-folds in $\PP^{n+3}$ without assuming completeness.
If the image spans $\PP^{n+3}$, then $n=1,2$ or $6$.  Up to
projective-unitary congruence the image is open in the rational
normal quartic, the quadratic Veronese surface or the Pl\"ucker
Grassmannian $\Gr(2,5)\subset\PP^9$, respectively.  In smaller spans
the models are linear spaces, standard quadrics and the twisted cubic.
A complete source maps biholomorphically and isometrically onto its
model and is therefore homogeneous.  This proves the homogeneity
conjecture of Loi and Zedda in codimension at most three.

In arbitrary codimension we classify local images whose Zariski
closure has degree at most $n+3$.  Four more homogeneous models
occur.  On a compact source $Y$ with $n\ge2$, write the hyperplane
bundle as $H=qB$ and $-K_Y=pB$ with $p,q$ coprime.  Then $B^n\le n+3$ suffices for homogeneity.

For $n\ge2$ we prove positivity of the Einstein constant $\lambda$
and compact continuation in $\PP^N$ for $N\le2n+2$.  With the
ambient holomorphic sectional curvature normalized to $4$, we have
$\lambda/2\in\mathbb Z$ for $N\le2n$.  A full immersion of
codimension $e\ge2$ satisfies $n\le3e-4$ with the sole
exception of the Grassmannian case above.

On a compact source, a kernel on the anticanonical bundle gives
obstructions independent of the polarization.  Every curve component
of the common fixed locus of a finite group of holomorphic
automorphisms is rational.  This excludes smooth intersections
of two quadrics in dimension at least two.
\end{abstract}

\maketitle
\begin{NoHyper}
\renewcommand{\thefootnote}{}
\makeatletter
\renewcommand{\@makefntext}[1]{\noindent#1}
\makeatother
\footnotetext{
  \par\noindent
  Andrea Loi and Roberto Mossa acknowledge the support of the Fondazione di Sardegna through the
  project PRoBIKI, and of INdAM--GNSAGA (Gruppo Nazionale per le Strutture Algebriche,
  Geometriche e loro Applicazioni).}
\end{NoHyper}

\section{Introduction}

We study complex submanifolds of projective space for which
the induced Fubini--Study metric is Einstein.  For curves,
Calabi's theory gives the rational normal curves in their spans
\cite[Theorems~9--11 and~13]{Calabi1953}.  For complete hypersurfaces of complex
dimension $n\ge2$, Smyth's classification gives a linear $\PP^n$ and
the standard quadric $Q^n\subset\PP^{n+1}$ \cite{Smyth1967}.
Chern proved that these are already the only local models
\cite{Chern1967}.  In $\PP^{n+2}$ the same list holds by Tsukada's theorem
\cite{Tsukada1986}.  In Hulin's local formulation, every such germ
already lies in a linear $\PP^{n+1}$ \cite[Theorem~8.1]{Hulin1996}.

For $n\ge2$ the first new examples occur in codimension three.
They are the quadratic Veronese surface in $\PP^5$ and the
Grassmannian of lines in $\PP^4$, a sixfold embedded in $\PP^9$
by its ten Pl\"ucker coordinates.  Both standard embeddings induce
invariant metrics on irreducible Hermitian symmetric spaces, hence
Einstein metrics.  We show that, together with the rational normal
quartic, they exhaust the linearly full local models in codimension
three.

\medskip\noindent\textit{Conventions.}
All projective spaces are finite-dimensional.  We normalize
$g_{\FS}$ to have holomorphic sectional curvature $4$ and write
$\Ric(g)=\lambda g$.  A metric induced by a holomorphic immersion
into projective space is \emph{projectively induced}.  The immersion
is \emph{linearly full} if its image spans the target.  For the
standard degree-$m$ Veronese embedding $\nu_m$ we have
$\nu_m^*g_{\FS}=m g_{\FS}$.  We make no completeness assumption
in the local classification.

\begin{theorem}[Linearly full codimension-three classification]
\label{thm:full-main}
Let $(X^n,g)$, $n\ge1$, be a connected K\"ahler--Einstein manifold, and let
\[
   \varphi:(X^n,g)\longrightarrow(\PP^{n+3},g_{\FS})
\]
be a linearly full holomorphic isometric immersion.  After a projective-unitary
transformation, the image is a connected open subset of one of
the following three varieties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The rational normal quartic $\nu_4(\PP^1)\subset\PP^4$ for $n=1$.
\item The quadratic Veronese surface $\nu_2(\PP^2)\subset\PP^5$ for $n=2$.
\item The Pl\"ucker Grassmannian $\Gr(2,5)\subset\PP^9$ for $n=6$.
\end{enumerate}
The resulting map to the model is a local biholomorphic isometry
and need not be injective.  If $g$ is complete, the map is a
biholomorphic isometry onto the whole model.
\end{theorem}

Without completeness, even a linearly full immersion can cover
its image more than once.
For example, in an affine chart $\CC^6$ of $\Gr(2,5)$, take the
open set $\CC^*\times\CC^5$.  Squaring the first coordinate gives
a connected double cover of this set.  Composing with the Pl\"ucker
embedding and taking the pullback metric gives a two-to-one immersion
as in \Cref{thm:full-main}.  Its image spans $\PP^9$, since a hyperplane
containing an open subset of the Grassmannian contains the whole
Grassmannian.

Passing to the span of the image gives the classification in
codimension at most three.  The table below records both the
Einstein constant and the \emph{Gauss factor} $k$.  The projective
Gauss map $\Gamma$ sends a point to its projective tangent $n$-plane.
As we recall in \cref{sec:preliminaries}, in Pl\"ucker coordinates
we have
\[
 \Gamma^*g_{\FS}=kg,\qquad k=n+1-\frac{\lambda}{2}.
\]

\Needspace{19\baselineskip}
\begin{theorem}[Classification in codimension at most three]
\label{thm:main}
Let $(X^n,g)$ be a connected K\"ahler--Einstein manifold with $n\ge1$,
and let $\varphi:(X,g)\to(\PP^{n+3},g_{\FS})$ be a holomorphic
isometric immersion.  Write $\PP^{n+e}$ for the span of the image.
Up to projective-unitary congruence, the image is a connected open
subset of the model determined by $n$ and $e$ in the following table.
No other pair occurs.
\[
\renewcommand{\arraystretch}{1.18}
\begin{array}{cc l cc}
 e& n& \text{Model in its span} & \lambda/2 & k\\ \hline
 0 & \ge1 & \PP^n & n+1 & 0\\
 1 & \ge1 & Q^n\subset\PP^{n+1} & n & 1\\
 2 & 1 & \nu_3(\PP^1)\subset\PP^3 & 2/3&4/3\\
 3 & 1 & \nu_4(\PP^1)\subset\PP^4 & 1/2&3/2\\
 3 & 2 & \nu_2(\PP^2)\subset\PP^5 & 3/2&3/2\\
 3 & 6 & \Gr(2,5)\subset\PP^9 & 5&2
\end{array}
\]
Here $Q^n$ is the standard quadric $\sum_{j=0}^{n+1}Z_j^2=0$
and the Grassmannian has its standard Pl\"ucker embedding.
The map to the model is a local biholomorphic isometry.
If $g$ is complete, it is a biholomorphic isometry onto the whole model.
\end{theorem}

Loi and Zedda ask whether every complete K\"ahler--Einstein manifold
admitting a holomorphic isometric immersion into finite-dimensional
projective space is homogeneous \cite[Conjecture~4.2, p.~60]{LoiZedda2018}.
An immersion of smaller codimension can be composed with a
linear inclusion in $\PP^{n+3}$.  Since the models in \Cref{thm:main}
are homogeneous, we obtain the following consequence.

\begin{corollary}\label{cor:compact-all-dim}
Every complete connected K\"ahler--Einstein manifold admitting
a holomorphic isometric immersion into complex projective space
with codimension at most three is compact and homogeneous.
\end{corollary}

Our earlier classification of projectively induced K\"ahler--Einstein
surfaces \cite[Theorem~1.1]{CaibarLoiSurfaces} allows arbitrary
codimension but assumes compactness.  The compact continuation
in $\PP^5$ supplied by \Cref{prop:extra-positivity} is what allows
us to apply that classification in \Cref{thm:full-main}\textup{(ii)}.
The proof in higher dimensions is independent of the surface result.

Lee \cite[Theorem~1.1 and Corollary~1.5]{Lee2026} proves homogeneity
for compact projectively induced K\"ahler--Einstein threefolds in
arbitrary codimension and determines their polarizations.
Our classifications in codimension at most three and in
small degree are independent of his theorem.  Combining his list
with compact continuation gives exactly two linearly full local
threefold models in $\PP^7$ and none in $\PP^8$
(\Cref{cor:threefold-spans}).

\subsection*{The Einstein constant and the classification}

The bounds used in the classification hold in a wider range
(\Cref{thm:einstein-integrality,thm:strict,prop:extra-positivity,prop:jet-bound}).

\Needspace{3\baselineskip}
\begin{theorem}[Bounds on the Einstein constant]\label{thm:ambient-bounds}
Let $(X^n,g)$, $n\ge2$, be connected and K\"ahler--Einstein and let
$\varphi:(X,g)\to(\PP^N,g_{\FS})$ be a holomorphic isometric immersion.
Then
\[
 \lambda>0\quad\text{if }N\le2n+2,\qquad
 \lambda/2\in\mathbb Z_{>0}\quad\text{if }N\le2n.
\]
For $N\le2n+2$ the image is open in a compact K\"ahler--Einstein
submanifold with the same span and induced metric.
If $\varphi$ is linearly full of codimension $e=N-n\ge2$, then
$0\le k<e$, and for $e\ge n+2$ we have the stronger bound $k<e-1$.
For $2\le e\le n$ we have $k\in\{0,\ldots,e-1\}$ and
$\lambda\ge2(n+2-e)$.
\end{theorem}

For $e=3$ and $n\ge3$, integrality therefore gives
$\lambda/2\ge n-1$.  The Grassmannian attains equality.
On the Veronese surface in $\PP^5$ we have $N=2n+1$ and
$\lambda/2=3/2$, so integrality already fails there.

For surfaces we can now go one dimension further than
\Cref{thm:main}.  There is no linearly full K\"ahler--Einstein
surface germ in $\PP^6$.  Indeed, its compact continuation would
be a Veronese surface or a Segre--Veronese surface of equal
bidegree \cite[Theorem~1.1]{CaibarLoiSurfaces}.  Neither
$\binom{m+2}{2}$ nor $(m+1)^2$ is seven for a positive integer $m$.
Thus the surface list in \Cref{thm:main} still applies in $\PP^6$.

Arezzo, Li and Loi ask whether the Einstein constant of every local
K\"ahler--Einstein submanifold of finite-dimensional projective space
is positive \cite[Problem~1.4]{ArezzoLiLoi2025}.
Hulin proved positivity in the compact case \cite{Hulin2000}
(see \cite[Theorem~4.2, p.~52]{LoiZedda2018} for immersions).
Under rotation invariance Salis proved positivity in arbitrary
finite codimension and studied the classification in codimension
at most three \cite[Theorems~1.1 and~1.2, pp.~285--286]{Salis2017}.  More recently
he proved positivity in the presence of a nonzero local
real-holomorphic Killing field \cite[Theorem~1.1]{Salis2026}.

For $N\le2n$ we use a Taylor expansion at one point.
When $\lambda=0$ and $N=2n$, the monomials of degree at most $n+1$
in Hulin's rank estimate already account for all the Pl\"ucker
coordinates.  A normal component supplies one more independent
term in degree $n+2$.  The same argument excludes $\lambda<0$
(\cref{sec:local}).  Hulin's continuation theorem and Bonnet--Myers
then give a compact continuation $Y$ (\cref{sec:preliminaries}).

The proof of integrality introduces the common root used in both
parts of the paper.  The Hermitian kernels $F,G$ of the embedding
and its Gauss map pair the respective coordinate vectors at two
points.  For $\lambda/2=p/q$ in lowest terms we obtain
\[
 G^q=cF^{(n+1)q-p},\qquad c>0.
\]
The exponents are coprime, so B\'ezout's identity gives a common
root up to scale (\Cref{lem:common-root}).  For $q>1$ the embedding
would be a projection of a $q$-uple Veronese embedding.  In the range
$N\le2n$ the center meets a secant or tangent line, with one
possible exception.  For the quadratic Veronese of $\PP^n$,
the common root forces the projective kernel to have the full
rank $\binom{n+2}{2}$, which is too large.

In the image span, for positive integral $k$, Calabi rigidity equates the span
dimensions of the Gauss map and the degree-$k$ Veronese of the
immersion.  Already at $k=e\ge2$ the Hilbert function exceeds the
number of Pl\"ucker coordinates.  This excludes all integers $k\ge e$.

For $e>n$ we extend the Gauss map to the Zariski closure $Z$
of the image (\Cref{lem:gauss-extension}).  If $\dim Z=n$, its
Nash blow-up is an isomorphism, so $Z$ is smooth by Nobile's
theorem.  The induced metric is Einstein by analytic continuation,
and compact positivity applies.  At $N=2n+1$ Hulin's rank estimate
rules out a larger closure when $\lambda<0$, and the integral bound
already excludes $\lambda=0$.

At $N=2n+2$ a closure of dimension $n+1$ can attain the rank
bound numerically.  We apply the comparison to jets at every
point of $Z$.  Equality forces smoothness and makes the Pl\"ucker
sections a frame of the jet bundle.  Its determinant then forces
$Z$ to be linear, contrary to fullness (\Cref{prop:jet-bound}).

Now assume linear fullness, $n\ge3$ and $e=3$.  Write $-K_Y=rA$ and $H=\OO_Y(1)=sA$
with $A$ primitive and ample.  The two largest Fano indices give
$\PP^n$ and $Q^n$.  On both, symmetry forces the complete system,
whose span is too small for $s=1$ and too large for $s\ge2$.
Thus $n-1\le\lambda/2=r/s\le r\le n-1$, so $-K_Y=(n-1)H$.
A section count gives $H^n\ge5$.  Among the varieties in Fujita's
classification, symmetry excludes degree six, Matsushima's theorem
excludes degree seven, and primitivity of $H$ excludes degree eight.
The remaining quintics are smooth linear sections of $\Gr(2,5)$.
In dimensions four and five their automorphism groups are
nonreductive, so Matsushima's theorem again applies.  The threefold $V_5$ carries a
K\"ahler--Einstein metric \cite{CheltsovShramov2009}.  We exclude
its fundamental embedding by restricting the Einstein equation
to a line and comparing orders of vanishing.  This leaves $\Gr(2,5)$.

\subsection*{Lines, degree and homogeneity}

Hartshorne's conjecture predicts that a smooth projective variety
of dimension $n$ and codimension $e$ is a complete intersection
if $n>2e$.  As Hartshorne observed, $\Gr(2,5)$ shows that the
bound would be sharp \cite[pp.~1017 and~1022]{Hartshorne1974}.
By Hano's theorem the
only complete intersections with Einstein induced metric are
linear spaces and standard quadrics in their spans
\cite[p.~197]{Hano1975}.  For $e\le3$ our classification gives
this metric conclusion whenever $n>2e$, even locally.

For $n\ge2e$ and $e\ge2$, the bound $k<e$ for a full immersion
gives enough lines to apply Marchesi--Massarenti--Tafazolian
\cite[Proposition~3.1]{MMT2011}.  Projective duality determines
the equality cases.

\begin{theorem}\label{thm:line-bound}
Let $\varphi:X^n\to\PP^{n+e}$ be a linearly full holomorphic
isometric immersion of a connected K\"ahler--Einstein manifold,
with $n\ge e\ge2$.  Then
\[
                     n\le 2k+e-1\le3e-3.
\]
Equality $n=2k+e-1$ holds precisely when, up to projective-unitary
congruence, the image is open in the Pl\"ucker Grassmannian
$\Gr(2,5)\subset\PP^9$ or the spinor tenfold
$\operatorname{OGr}_{+}(5,10)\subset\PP^{15}$ in its half-spin embedding.
\end{theorem}

Only the Grassmannian attains $n=3e-3$.  Thus for $e\ge4$ and
$n\ge3e-3$ the image of any such immersion, even without fullness,
is open in a linear space or a standard quadric in its span.
The conjecture on lines discussed in \cref{sec:lines} would
give this conclusion for $n>2e$.

The Barth--Ionescu conjecture concerns smooth nondegenerate
varieties of degree at most $n-1$.  Fedorov in arbitrary
characteristic \cite[Theorem~A]{FedorovDegree} and Li over
$\CC$ \cite[Theorem~1.1]{LiDegree} give proofs that these are
complete intersections with one exception up to projective
equivalence, the Pl\"ucker Grassmannian $\Gr(2,5)$.  Over $\CC$,
Hano's theorem leaves only linear spaces and standard quadrics
among complete intersections with Einstein induced metric.
For the Grassmannian, Bando--Mabuchi uniqueness and Calabi
rigidity give unitary congruence as in
\Cref{thm:compact-codim3-high}.  The degree bound misses the
rational normal quartic, the Veronese surface and the quintic
threefold $V_5$.

With the Einstein hypothesis we can go up to degree $n+3$.
For a local immersion we impose no assumption on the dimension
of the Zariski closure.  That it has dimension $n$ is part of the
conclusion.

\Needspace{17\baselineskip}
\begin{theorem}[Classification in small degree]\label{thm:small-degree}
Let $\varphi:(X^n,g)\to(\PP^N,g_{\FS})$ be a holomorphic isometric
immersion from a connected K\"ahler--Einstein manifold, $n\ge1$.
Let $Z$ be the reduced Zariski closure of the image and write
$\PP^{n+e}$ for its span.  If $\deg Z\le n+3$, then $\varphi(X)$
is open in $Z$.  Up to
projective-unitary congruence in its span, $Z$ is one of the six
models in \Cref{thm:main} or one of the following four.
\[
\renewcommand{\arraystretch}{1.15}
\begin{array}{cc l cc}
 e&n&\text{Model in its span}&\deg Z&k\\ \hline
 4&3&(\PP^1)^3\subset\PP^7 &6&2\\
 4&3&\operatorname{Fl}(1,2;3)\subset\PP^7 &6&2\\
 4&4&\PP^2\times\PP^2\subset\PP^8 &6&2\\
 5&10&\operatorname{OGr}_{+}(5,10)\subset\PP^{15}&12&3
\end{array}
\]
The products have their Segre embeddings.  The flag variety is
the incidence divisor in $\PP^2\times(\PP^2)^*$ embedded by
$\OO(1,1)$ in its span.  The spinor tenfold has its half-spin
embedding.  All carry their invariant metrics.  If $g$ is complete,
$\varphi$ is a biholomorphic isometry onto $Z$.  In particular,
the source is then compact and homogeneous.
\end{theorem}

At degree at most $n+2$ the two degree-six threefolds and the
rational normal quartic drop out.  At degree at most $n+1$
only linear spaces, quadrics and $\Gr(2,5)$ remain.

The proof is independent of the Barth--Ionescu conjecture.
On a compact source we can impose the degree bound on the
polarization of the common root.  Write $H=qB$ and $-K_Y=pB$ with
$p,q$ coprime.  The bound $B^n\le n+3$ already implies homogeneity
(\Cref{thm:root-degree}), even though the image has degree $q^nB^n$.
The main point is to show that in the cases requiring
\Cref{thm:line-bound} the root itself induces a projective
immersion.  For a germ we also have to rule out Zariski closures
of larger dimension.  Here we use the degree to control the
denominator of $k$ and then compare Hilbert functions.

The degree-six examples also occur in the next codimension.
For a full immersion in $\PP^{n+4}$ with $n\ge4$, the only
possibilities left by \Cref{prop:codimension-four-reduction} are
the Segre fourfold and Fano manifolds of coindex three in dimensions
four and five.  The key to excluding dimension six is a restriction
on symmetry.  When $k>1$, no unitary reflection preserves the
compact image.  For a Gushel--Mukai sixfold the covering involution
would give just such a reflection.

\subsection*{Anticanonical obstructions in arbitrary codimension}

For a compact connected manifold $(Y^n,g)$ with a projectively
induced K\"ahler--Einstein metric, the polarization cancels in
the quotient
\[
 R=F^{n+1}/G.
\]
The common root shows that $R$ extends across the zeros of $G$ to
a Hermitian kernel on $-K_Y$.  The logarithm of its positive diagonal
induces the normalized metric $g_R=(\lambda/2)g$, which determines
$R$ up to scale.  Its support, the smallest space of sections needed
to express $R$, embeds $Y$, and $R$ satisfies strict Cauchy--Schwarz
off the diagonal (\Cref{lem:anticanonical-kernel}).  Thus $-K_Y$
is very ample.
A rank comparison and Zak's projection theorem give
\[
 4h^0(Y,-K_Y)\ge7n+10\qquad(n\ge2)
 \qquad\text{(\Cref{prop:small-anticanonical-system}).}
\]
Neither conclusion requires a definite coefficient form.

Conversely, suppose $\Ric(g_0)=2g_0$ on a compact connected
K\"ahler manifold $Y$.  By Catlin and D'Angelo~\cite{CatlinDAngelo1999},
a kernel on $-K_Y$ with positive diagonal inducing $g_0$ and
satisfying strict Cauchy--Schwarz off the diagonal gives embeddings
by $|-\ell K_Y|$ inducing $\ell g_0$ for all large $\ell$.
Thus such a kernel exists exactly when some positive multiple of
$g_0$ is projectively induced (\Cref{thm:anticanonical-characterization}).

On $V_5$ the line calculation excludes Einstein metrics from
positive-diagonal kernels on every $mH$, even with indefinite
coefficient form (\Cref{prop:V5-not-Einstein,cor:V5-all-polarizations}).
Among smooth del Pezzo manifolds of
degree five and dimension at least three, only $\Gr(2,5)$ occurs,
with positive integral multiples of its Pl\"ucker metric
(\Cref{cor:quintic-all-polarizations}).  The obstruction also rules
out regular quantization on $V_5$ (\Cref{cor:V5-csck-quantization}).

On a smooth anticanonically embedded complete intersection of
dimension at least two the tangent spaces cover the span.  This
forces the coefficient form to be positive definite, so the metric
would come from the hyperplane embedding in suitable coordinates.
The Gauss map comparison excludes this possibility (\Cref{prop:ci-fundamental-kernel,thm:index-one-ci-all-polarizations}).

Suppose a finite-order automorphism of $Y^n$, $n\ge2$, fixes
a smooth connected divisor $D$ pointwise and acts nontrivially
on its normal line.  After arranging invariance we obtain from
the mixed normal derivative of $R$ a kernel $Q$ on $-K_D$.
We show that $-K_D$ is globally generated and
nontrivial, and that $Q$ divides its signed Gram kernel $W_Q$.
For $n\ge3$ this rules out a smooth degree-$n$ hypersurface in
$\PP^n$ as $D$ (\Cref{thm:fixed-obstruction}).

For cyclic covers of Fano manifolds this gives an index bound
(\Cref{cor:cyclic-cover-index-range}).  On a cyclic cover of $\PP^n$
obtained by taking the $\ell$th root ($\ell\ge2$)
of a form of degree $\ell d$ with smooth zero divisor, the reduced
ramification divisor is isomorphic to the branch hypersurface.
If $\ell d\ge\max(3,n)$, we exclude every polarization
(\Cref{cor:projective-cyclic-covers}).  Examples include quartic
double solids, double covers of $\PP^4$ branched over smooth quartics
and cyclic hypersurfaces of degree $n$ in $\PP^{n+1}$ for $n\ge3$.

A fixed curve gives a different obstruction.  We show that every
one-dimensional component of the common fixed locus of a finite
group is rational (\Cref{thm:fixed-curve}).  The mixed logarithmic
Hessian of $R$ pairs the invariant tangent lines perfectly off
the zero divisor.  Fixing one argument gives a meromorphic
differential on the curve with poles and no zeros.

For instance, diagonalize the equations of a smooth intersection
of two quadrics of dimension $n\ge2$.  Changing the signs of $n-1$
coordinates independently fixes a curve of genus one, the
intersection of two quadrics in $\PP^3$.  Thus none of the
K\"ahler--Einstein metrics on these manifolds can be projectively
induced, even after rescaling.  Existence is known by
\cite[Proposition~3.2]{AGP2006}.  More generally we treat complete
intersections in whose equations each of $n-1$ coordinates occurs
only through a power of order at least two
(\Cref{prop:two-quadrics-all-polarizations,cor:diagonal-examples}).

\subsection*{Organization of the paper}

Part~I proves the bounds and compact continuation
(\cref{sec:local,sec:preliminaries,sec:denominator,sec:endpoint})
and the codimension-three classification
(\cref{sec:compact-reduction,sec:completion}).
The line bound in \cref{sec:lines} enters the classification in
small degree in \cref{sec:degree}.  The same analysis of the common
root and a reflection argument give the codimension-four reduction
in \cref{sec:codimension-four}.

Part~II constructs $R$ in \cref{sec:further} from the common root
of \cref{sec:denominator}.  The applications in
\cref{sec:examples,sec:cyclic,sec:powers} use results from
\cref{sec:endpoint,sec:compact-reduction} but are independent of
the section counts in \cref{subsec:section-counts}.
Finally, \cref{sec:recovery} gives an explicit range of projectively
induced multiples.  The characterization in \Cref{thm:anticanonical-characterization}
reformulates the compact case of Loi and Zedda's conjecture.

\part*{Part I. Classification by codimension and degree}

\section{A local positivity obstruction}\label{sec:local}

To obtain a compact continuation of the image, we first determine the
sign of the Einstein constant from a single germ.  When $N\le2n$,
Hulin's rank estimate
\cite[Proposition~7.3 and Lemma~7.4]{Hulin1996} excludes $\lambda<0$.
For $\lambda=0$ and $N=2n$ the two binomial coefficients agree.
Keeping one more degree in the expansion reveals the contribution
of the normal components of the immersion and treats both cases at
once.  Our convention for a K\"ahler potential $D$ is
$\omega=(i/2)\partial\bar\partial D$.

\begin{proposition}\label{prop:local-sign}
Suppose that a K\"ahler--Einstein manifold $(X^n,g)$, $n\ge1$, with
$\Ric(g)=\lambda g$ admits a holomorphic isometric immersion into
$(\PP^N,g_{\FS})$.  If $N\le2n$, then $\lambda>0$.
\end{proposition}

\begin{proof}
Choose projective-unitary coordinates adapted to the image point
and its tangent space.  Taking the first $n$ affine coordinates as
local parameters, we obtain a lift
\[
 F(z)=(1,z_1,\ldots,z_n,f_1(z),\ldots,f_{N-n}(z)),
 \qquad f_\mu(z)=O(|z|^2).
\]
Put $P=\|F\|^2=1+|z|^2+\sum_\mu|f_\mu|^2$.
In these Bochner coordinates the diastasis is $D=\log P$.
Every term of $D-|z|^2$ has degree at least two in each of $z$ and
$\bar z$.  Thus every term of $\log\det(D_{i\bar j})$ contains
both $z$ and $\bar z$, since $D_{i\bar j}(0)=\delta_{ij}$.
By the Einstein equation, $\log\det(D_{i\bar j})+(\lambda/2)D$
is pluriharmonic.  It has only mixed terms and hence vanishes.
For the holomorphic Gauss lift
\[
 W=F\wedge\partial_1F\wedge\cdots\wedge\partial_nF,
\]
the Gram matrix of $F,\partial_1F,\ldots,\partial_nF$ has first
diagonal entry $P$ and corresponding Schur complement
$P(D_{i\bar j})$.  Taking its determinant gives
\begin{equation}\label{eq:local-power}
 \|W\|^2=P^{n+1}\det(D_{i\bar j})=P^k,
 \qquad k=n+1-\frac{\lambda}{2}.
\end{equation}
The matrix of coefficients of $z^\alpha\bar z^\beta$ in $P^k$ is
therefore the Gram matrix of the Taylor coefficients of $W$.
Its rank is at most the number $M:=\binom{N+1}{n+1}$ of Pl\"ucker
coordinates.

Suppose $\lambda\le0$, so $k\ge n+1$.  Comparing the coefficients of
$|z_1|^2$ in \eqref{eq:local-power} gives
$\|\partial_1 W(0)\|^2=k>0$.  Differentiating the first factor of
$W$ gives a repeated vector, so a nonzero term must involve a second
derivative of a normal component.  Thus some $f_\mu$ has a
nonzero quadratic term.

Consider the coefficient matrix of $P^k$ restricted to monomials
of total degree at most $n+2$ in $z$ and at most $n+2$ in $\bar z$.  Put
$T=|z|^2+\sum_\mu|f_\mu|^2$.  Only the terms
\[
 \sum_{j=0}^{n+2}\binom{k}{j}T^j
\]
contribute to this matrix.  The binomial coefficients are
nonnegative and are positive through $j=n+1$.  Expanding the
powers of $T$ gives a sum of outer products of coefficient
vectors with nonnegative weights.  The vectors correspond to
products of the $z_i$ and $f_\mu$ truncated at degree $n+2$.

All monomials of degree at most $n+1$ occur with positive weight.
For the component chosen above, $|z_1^n f_\mu|^2$ occurs in
$T^{n+1}$ and thus has positive weight even when $k=n+1$.
The truncation of $z_1^n f_\mu$ is nonzero and homogeneous of
degree $n+2$, so it supplies one more independent vector.  Hence
\[
 M\ge\binom{2n+1}{n}+1
   >\binom{2n+1}{n+1}\ge M,
\]
a contradiction.
\end{proof}

In particular, for an immersion into $\PP^{n+3}$ we have $\lambda>0$
as soon as $n\ge3$, since then $n+3\le2n$.

\Needspace{3\baselineskip}
\begin{remark}
Nonpositive Einstein constant therefore forces $N\ge2n+1$, or complex
codimension at least $n+1$, even for a local immersion.
For $n\ge2$ we will also exclude $N=2n+1$ and $N=2n+2$
(\Cref{prop:extra-positivity,prop:jet-bound}).
\end{remark}

\section{Compact continuation, polarization and symmetry}
\label{sec:preliminaries}

When the Einstein constant is positive, Hulin's complete continuation
is compact by Bonnet--Myers, even if the original source is incomplete.
We use the Einstein equation both to compute the pullback metric
under the Gauss map and to relate the hyperplane class to the
first Chern class of the continuation.

Let $\varphi:(X^n,g)\to(\PP^N,g_{\FS})$ be a holomorphic isometric
immersion from a connected K\"ahler--Einstein manifold with
$\Ric(g)=\lambda g$.
The exponent $k=n+1-\lambda/2$ in \eqref{eq:local-power} is the
\emph{Gauss factor} of the immersion.  For the projective Gauss map
$\Gamma$ in Pl\"ucker coordinates, the identity attributed to
Nishikawa by Hulin \cite[Proposition~3.1]{Hulin1996} gives
\[
  \Gamma^*g_{\FS}
   =\left(n+1-\frac{\lambda}{2}\right)g
   =k g.
\]
In particular $k\ge0$.  If $Y$ is a compact continuation and
$H=\OO_Y(1)$, then $[\omega]=\pi c_1(H)$ in our normalization.  The
Einstein equation therefore gives
\begin{equation}\label{eq:c1-relation}
   c_1(Y)=\frac{\lambda}{2}\,c_1(H).
\end{equation}

We recall Hulin's continuation theorem, including the
uniqueness of its geometric image \cite[main theorem, Proposition~4.5
and Sections~5--6, especially p.~288]{Hulin1996}.

\begin{theorem}\label{thm:hulin-package}
Let $n\ge2$, let $(X^n,g)$ be connected and K\"ahler--Einstein, and
let $\varphi:X\to\PP^N$ be a holomorphic isometric immersion.
Every locally embedded image germ has a complete real-analytic
K\"ahler--Einstein continuation immersed holomorphically and isometrically
in the same projective space.  The geometric image of the continuation
is unique, independently of any covering, and has no distinct local
branches through the same point.  The Einstein constant is rational.
\end{theorem}

For $n\ge2$ this rules out Ricci-flat germs in arbitrary finite
codimension.  Indeed, if $\lambda=0$, the complete continuation
must be compact by Arezzo, Li and Loi
\cite[Corollary~1.7 and the following paragraph]{ArezzoLiLoi2025}.
This contradicts Hulin's compact positivity theorem \cite{Hulin2000}
in its immersion form \cite[Theorem~4.2, p.~52]{LoiZedda2018}.

For $\lambda>0$ we need a compact \emph{embedded} continuation.

\begin{lemma}\label{lem:positive-continuation}
Let $(X^n,g)$, $n\ge2$, be connected and K\"ahler--Einstein, and let
$\varphi:X\to\PP^N$ be a holomorphic isometric immersion.
If $\lambda>0$, then $\varphi(X)$ is open in a compact connected
projective submanifold $Y\subset\PP^N$ with the same span and
the same induced Einstein constant.
The map $\varphi:X\to Y$ is a local biholomorphic isometry.
\end{lemma}

\begin{proof}
Choose a connected open set $D\subset X$ on which $\varphi$ is an
embedding.  \Cref{thm:hulin-package} continues $\varphi(D)$ to a connected
complete K\"ahler--Einstein manifold $M$ with a holomorphic isometric
immersion $\iota:M\to\PP^N$ whose local image branches coincide
whenever they meet.  By Bonnet--Myers, $M$ is compact.

Set $Y=\iota(M)$.  Each fiber of $\iota$ is compact and discrete,
hence finite.  By properness, the germ of $Y$ at any point is the
union of the image germs at the points of its fiber.  These germs
coincide, so $Y$ is an embedded compact complex submanifold with the
induced Einstein metric.  It is projective by Chow's theorem.

The analytic subset $\varphi^{-1}(Y)$ of connected $X$ contains $D$,
so it is all of $X$.  Since $\dim X=\dim Y$ and $\varphi$ is an
immersion, $\varphi:X\to Y$ is a local biholomorphic isometry with
connected open image.  A hyperplane containing this image contains an
open subset of connected $Y$, hence contains all of $Y$.  The spans agree.
\end{proof}

Combining this continuation with the local positivity result gives the
compact image needed for the codimension-three classification.

\begin{corollary}
\label{cor:compact-cont-codim3}
Let $n\ge3$ and let
\[
   \varphi:(X^n,g)\longrightarrow(\PP^{n+3},g_{\FS})
\]
be a holomorphic isometric immersion from a connected
K\"ahler--Einstein manifold.  Then $\lambda>0$, and $\varphi(X)$
is open in a compact connected projective submanifold
$Y\subset\PP^{n+3}$ with the same span and the same induced Einstein
constant.  The map $\varphi:X\to Y$ is a local biholomorphic isometry.
\end{corollary}

\begin{proof}
Since $n+3\le2n$, \Cref{prop:local-sign} gives $\lambda>0$.
Apply \Cref{lem:positive-continuation}.
\end{proof}

For a positive rational Gauss factor we can compose the immersion
and its Gauss map with Veronese embeddings so that the resulting
maps induce the same metric.  In \Cref{sec:endpoint} we will use
Calabi's rigidity theorem to compare their spans.

\begin{theorem}\label{thm:calabi}
Let $\varphi_i:(X,g)\to(\PP^{N_i},g_{\FS})$, $i=1,2$, be linearly
full holomorphic isometric immersions of a connected K\"ahler manifold
with the same Fubini--Study normalization on both targets.
Then $N_1=N_2$ and the two maps differ by a projective-unitary
transformation.
\end{theorem}

\begin{proof}
On a small open set where both maps are embeddings, their images
still span the targets by analytic continuation.  Calabi's local
rigidity theorem \cite[Theorem~9]{Calabi1953} gives the assertion
on this open set, and the same transformation then identifies the
two maps on the whole manifold.
\end{proof}

In particular, by restricting the targets to the image spans, we see
that these spans have the same dimension even without linear fullness.

We return to the relation \eqref{eq:c1-relation} between the
polarization and the anticanonical bundle.  We write line bundles
additively.  Recall that the \emph{Fano index} $r$ of a Fano
manifold $Y^n$ is the largest integer dividing $-K_Y$ in $\Pic(Y)$.
Its \emph{coindex} is $\operatorname{coind}(Y)=n+1-r$.

For $\lambda>0$ we will see that $H$ and $-K_Y$ lie on the same
ray in the Picard lattice.  We distinguish two generators on this
ray.  The primitive ample class $A$ generates the saturation
$\Pic(Y)\cap(\QQ\cdot H)$ in $\Pic(Y)\otimes_{\mathbb Z}\QQ$.
To study the denominator of $\lambda/2$ in \Cref{sec:denominator}
we also need the ample generator $B$ of the possibly smaller subgroup
$\mathbb Z H+\mathbb Z(-K_Y)$.

\Needspace{14\baselineskip}
\begin{proposition}\label{prop:polarization-decomposition}
Let $(Y^n,g)$ be compact, connected and K\"ahler--Einstein with
$\lambda>0$.  Let $\varphi:Y\to\PP^N$ be a holomorphic isometric
immersion and put $H=\varphi^*\OO_{\PP^N}(1)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The manifold $Y$ is Fano and simply connected.  The Picard group
$\Pic(Y)$ is torsion-free and $\varphi$ is an embedding.
\item For the primitive ample class $A$ on the ray of $H$ and the
Fano index $r$, we have
\[
 -K_Y=rA,\qquad H=sA,\qquad \frac{\lambda}{2}=\frac rs
\]
for a unique integer $s>0$.  In particular,
$\operatorname{coind}(Y)\le k=n+1-\lambda/2$, with equality if and only if
$s=1$, equivalently $H=A$.
\item If $\lambda/2=p/q$ in lowest terms with $p,q>0$, the subgroup generated by
$H$ and $-K_Y$ has ample generator $B=\gcd(r,s)A$, and
\[
 -K_Y=pB,\qquad H=qB.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
Since $\lambda>0$, the anticanonical bundle is ample.  Kodaira vanishing gives
$H^j(Y,\OO_Y)=0$ for $j>0$.  Positive Ricci curvature makes the universal
cover finite by Myers.  If its degree is $d_0$, the cover is again Fano.
Kodaira vanishing gives holomorphic Euler characteristic one on both
spaces.  For the finite \'{e}tale cover $\pi:\widetilde Y\to Y$,
Hirzebruch--Riemann--Roch and $T\widetilde Y\simeq\pi^*TY$ give
\[
 \chi(\widetilde Y,\OO_{\widetilde Y})=d_0\chi(Y,\OO_Y).
\]
Thus $d_0=1$, and $Y$ is simply connected.  The vanishing of
$H^1(Y,\OO_Y)$ and $H^2(Y,\OO_Y)$ identifies $\Pic(Y)$ with
$H^2(Y,\mathbb Z)$ by the exponential sequence.  The universal
coefficient theorem and simple connectedness then show that
$\Pic(Y)$ is torsion-free.

For $n\ge2$, \Cref{lem:positive-continuation} makes $\varphi$ a local
biholomorphism onto an open subset of a compact connected
K\"ahler--Einstein submanifold of $\PP^N$.  The image is also closed,
so $\varphi$ is a covering of that submanifold.  The preceding
argument applies to the submanifold as well, so the covering has
one sheet.  For $n=1$, the simply connected compact curve of
constant positive curvature is $\PP^1$ with a multiple of $g_{\FS}$.
In its span the immersion is a Veronese embedding by Calabi's
theorems \cite[Theorems~9 and~13]{Calabi1953}.

For the pullback bundle $H$, intersecting \eqref{eq:c1-relation}
with $c_1(H)^{n-1}$ gives
$\lambda/2=(-K_Y\cdot H^{n-1})/H^n\in\QQ$.  Hence $-K_Y$ and $H$
lie on the same positive rational ray in the Picard lattice.
The primitive generator $A$ of this ray is ample since $H$ is ample.
Thus $-K_Y=rA$ and $H=sA$ for unique positive integers $r,s$.
Every root of $-K_Y$ lies on this ray, so $r$ is the Fano index.
Now $\lambda/2=r/s$, whence
\[
   k-\operatorname{coind}(Y)
   =\left(n+1-\frac rs\right)-(n+1-r)
   =r\left(1-\frac1s\right)\ge0,
\]
with equality exactly for $s=1$.

Finally, $H$ and $-K_Y$ generate $\mathbb Z B$ for $B=\delta A$,
where $\delta=\gcd(r,s)$.  Reducing $r/s$ gives $p=r/\delta$
and $q=s/\delta$, as asserted.
\end{proof}

For the quintic del Pezzo threefold, and later for reflections and
fixed loci, we will need the metric to be invariant under a prescribed compact
group of automorphisms.  We can arrange this by changing coordinates
on the source.

\begin{lemma}\label{lem:compact-group-normalization}
Let $Y$ be Fano, let $g$ be K\"ahler--Einstein, and let
$\Delta\subset\Aut(Y)$ be compact, possibly disconnected.  After pulling
$g$ back by an element of $\Aut^0(Y)$, the group $\Delta$ acts by
isometries.  If $g$ is projectively induced, its pullback is projectively
induced as well.
\end{lemma}

\begin{proof}
Normalize the K\"ahler class of $g$ to $2\pi c_1(Y)$.
Theorem~C of Bando--Mabuchi supplies a $\Delta$-invariant Einstein
K\"ahler form in this class, and their Theorem~A(ii) makes it a pullback
of the rescaled form by an element of $\Aut^0(Y)$
\cite[p.~12]{BandoMabuchi1987}.  Rescaling back proves the first assertion.
Composition of the original projective immersion with this automorphism
proves the last assertion.
\end{proof}

Once the metric is fixed, its isometries constrain the linear
system that induces it.  Calabi rigidity gives invariance under the
connected isometry group, and Matsushima's theorem extends this
invariance to the connected automorphism group.

\Needspace{3\baselineskip}
\begin{lemma}\label{lem:symmetry-complete}
Let $Y$ be compact and connected, let $L$ be ample and let
$V\subset H^0(Y,L)$ be base-point-free.  Fix a positive definite
Hermitian form on $V^*$ and give $\PP(V^*)$ the corresponding
Fubini--Study metric.  Suppose the associated map
$\Phi_V:Y\to\PP(V^*)$ is a linearly full immersion and induces a
K\"ahler--Einstein metric $g$.  Then the natural projective action
of $\Aut^0(Y)$ on sections preserves $V$.  In particular, if the
section representation of a connected covering group lifting this
action is irreducible, then $V=H^0(Y,L)$.
\end{lemma}

\begin{proof}
Hulin's compact positivity theorem \cite{Hulin2000} makes $Y$ Fano.
Kodaira vanishing gives $\Pic^0(Y)=0$, so every element of $\Aut^0(Y)$
preserves the isomorphism class of $L$.  An isomorphism $\gamma^*L\simeq L$
is unique up to scalar.  Thus preservation of $V$ is well defined even
without a choice of linear action of $\Aut^0(Y)$.
Let $K$ be the identity component of the holomorphic isometry group.
For $\gamma\in K$, \Cref{thm:calabi} gives a projective-unitary
$U_\gamma$ with $\Phi_V\circ\gamma=U_\gamma\circ\Phi_V$.
Pulling back hyperplanes shows that $\gamma^*V=V$.
By Matsushima's theorem \cite[Theorem~1, pp.~145--146]{Matsushima1957},
the complex span of $\operatorname{Lie}(K)$ is
$\operatorname{Lie}\Aut^0(Y)$.
The stabilizer of $V$ for the projective section action is a closed complex
Lie subgroup containing $K$.  Its Lie algebra is therefore the full
Lie algebra of $\Aut^0(Y)$.  Connectedness gives invariance under all of
$\Aut^0(Y)$.  Irreducibility of a lifted section representation now
forces the nonzero invariant subspace $V$ to be the full section space.
\end{proof}

On a rational homogeneous variety, Borel--Weil gives the required
irreducibility.  This will allow us to compute the dimension of the
span from the polarization alone.

\Needspace{3\baselineskip}
\begin{corollary}
\label{cor:homogeneous-complete}
Let $Y=G/P$ be a connected rational homogeneous variety, with $G$
semisimple and simply connected, and let $L$ be ample.  Every linearly full
projectively induced K\"ahler--Einstein immersion associated with a
base-point-free subspace of $H^0(Y,L)$ uses the complete system $|L|$.
\end{corollary}

\begin{proof}
The ample bundle $L$ is $G$-linearized, and Borel--Weil makes
$H^0(Y,L)$ an irreducible $G$-module.  The projective invariance in
\Cref{lem:symmetry-complete} implies $G$-invariance of the subsystem,
so it equals $H^0(Y,L)$.
\end{proof}

For the complete systems used below, with integer $q\ge1$, the span of
$\PP^n$ with $\OO(q)$ has dimension
\[
  \dim\langle \nu_q(\PP^n)\rangle=\binom{n+q}{n}-1.
\]
For a smooth quadric $Q^n\subset\PP^{n+1}$ with $\OO_{Q^n}(q)$,
the defining quadratic equation gives
\[
 \dim\langle Q^n\text{ under }|\OO(q)|\rangle
 =\binom{n+q+1}{n+1}-\binom{n+q-1}{n+1}-1.
\]

\section{Integrality of the Einstein ratio}
\label{sec:denominator}

Suppose $n\ge2$ and $N\le2n$.  We will show that the denominator
$q$ of $\lambda/2=p/q$ in lowest terms is one.  On the compact
continuation we have $H=qB$.  This divisibility alone does not express the
coordinates of the embedding as polynomials of degree $q$ in
sections of $B$.  The Einstein equation supplies the missing
factorization.  For $q>1$ the embedding would then be a
projection of a Veronese embedding, and secant lines would constrain
the dimension of its target.

We first work in arbitrary codimension.  For a holomorphic immersion
$\varphi:Y\to\PP^N$, choose orthonormal coordinates on $\CC^{N+1}$ and let
$s_0,\ldots,s_N$ be the corresponding sections of
$H=\varphi^*\OO_{\PP^N}(1)$.  The \emph{projective kernel}
\[
 F(x,\bar y)=\sum_{j=0}^N s_j(x)\overline{s_j(y)}
\]
is a section of $H\boxtimes\bar H$ on $Y\times\bar Y$.
In a local frame, $\log F(x,\bar x)$ is a potential for the induced
metric.  The corresponding Pl\"ucker coordinates of the Gauss map
give the
\emph{Gauss kernel} $G$ in the same way.

More generally, a \emph{Hermitian kernel} on a holomorphic line
bundle $L$ over $Y$ is a holomorphic section of $L\boxtimes\bar L$
fixed by conjugation and interchange of the factors.  For a kernel
$F$ with positive diagonal we write $g_F$ for the tensor with local
potential $\log F(x,\bar x)$.  The uniqueness argument of
\cite[Lemma~2.1]{CaibarLoiSurfaces} applies even when this tensor
is degenerate.

\begin{lemma}\label{lem:kernel-uniqueness}
Let $F_1,F_2$ be Hermitian kernels with positive diagonal on the same
holomorphic line bundle $L$ over a compact connected complex manifold
$Y$.  If $g_{F_1}=g_{F_2}$, then $F_1=cF_2$ for some $c>0$.
If a compact group acts continuously on $L$ by holomorphic bundle
automorphisms and its action on $Y$ preserves $g_{F_1}$, then it
preserves $F_1$.
\end{lemma}

\begin{proof}
If $g_{F_1}=g_{F_2}$, the logarithm of $F_1(x,\bar x)/F_2(x,\bar x)$
is a global pluriharmonic function on $Y$, hence constant.
Polarization gives
$F_1=cF_2$ on $Y\times\bar Y$, since the diagonal is maximal totally
real.  In the group case we have $\gamma^*F_1=c_\gamma F_1$
for every group element $\gamma$.  Evaluating the ratio at
any one point of the diagonal shows that $c_\gamma$ depends
continuously on $\gamma$.
The constants thus form a compact subgroup of $\mathbb R_{>0}$
and are all one.
\end{proof}

For compact $Y$, the K\"unneth formula identifies a Hermitian kernel
$F$ on $L$ with a tensor in $H^0(Y,L)\otimes\overline{H^0(Y,L)}$.
Its \emph{minimal support} is the smallest subspace $U\subset H^0(Y,L)$
such that $F\in U\otimes\bar U$.  Equivalently, $U$ is the image
of contraction in the second factor.  The Hermitian form on
$H^0(Y,L)^*$ defined by this tensor is the \emph{coefficient form}
of $F$.  Its radical is the annihilator of $U$, so it descends to a
nondegenerate form on $U^*$.  We write $\rank F$ for its rank,
equivalently $\dim U$.

A positive diagonal makes $U$ base-point-free.  It implies neither
positivity of $g_F$ nor positive semidefiniteness of the coefficient
form.

The coprime root construction of \cite[Lemma~2.2]{CaibarLoiSurfaces}
was applied to del Pezzo surfaces of index one in the proof of
\cite[Proposition~2.4]{CaibarLoiSurfaces}.  We give a direct
B\'ezout formula for the root on $B$ and show that its support
embeds $Y$.

\begin{lemma}\label{lem:common-root}
Let $(Y^n,g)$ be compact, connected and K\"ahler--Einstein with positive
Einstein constant and let $\varphi:Y\to\PP^N$ be a holomorphic
isometric immersion.  Write $\lambda/2=p/q$ in lowest terms and
\[
 H=\varphi^*\OO_{\PP^N}(1)=qB,\qquad -K_Y=pB
\]
as in \Cref{prop:polarization-decomposition}.  Put
$d=(n+1)q-p=qk\ge0$.  The projective kernel $F$ and the Gauss
kernel $G$ have the form
\[
 F=aS^q,\qquad G=bS^d,
\]
where $a,b>0$ and $S$ is a Hermitian kernel on $B$ with positive
diagonal and $g_S=g/q$.  Its minimal support $U$ defines a linearly
full embedding $\psi_U:Y\to\PP(U^*)$.  In particular, $B$ is very ample.  The
original map $\varphi$ is given by a subsystem of the restricted
degree-$q$ polynomials in the coordinates of $\psi_U$.
\end{lemma}

\begin{proof}
Let $s_0,\ldots,s_N$ denote the coordinate sections of $\varphi$.
The Pl\"ucker coordinates are the maximal minors of the matrix whose
rows are a local lift and its first derivatives.  Multiplying the lift
by a function multiplies each minor by the $(n+1)$st power of that function,
since terms involving its derivatives have two proportional rows.
The coordinate change on $Y$ contributes a Jacobian determinant.
Thus the Pl\"ucker line bundle is $K_Y+(n+1)H=dB$, and $F$ and $G$
are sections of $L^q$ and $L^d$,
where $L=B\boxtimes\bar B$ on $Z=Y\times\bar Y$.
By the Gauss map identity,
\[
  g_{G^q}=q\Gamma^*g_{\FS}=d g=g_{F^d}.
\]
Both kernels are on $qdB$, so \Cref{lem:kernel-uniqueness} gives
\begin{equation}\label{eq:common-power}
 G^q=cF^d\qquad(c>0).
\end{equation}

Since $\gcd(q,d)=\gcd(q,p)=1$, choose integers $u,v$ with
$uq+vd=1$.  Then $S=F^uG^v$ is a meromorphic section of $L$ and
\[
 S^q=F^{uq}(G^q)^v=c^v F,\qquad
 S^d=(F^d)^uG^{vd}=c^{-u}G.
\]
The first identity makes $S$ holomorphic even if one exponent is
negative, since the local rings of the smooth variety $Z$ are
integrally closed.
Both factors are Hermitian and positive on the diagonal, so the same
holds for $S$.  Hence $F=c^{-v}S^q$ and $G=c^uS^d$.  The first
equality gives $g=qg_S$.  This includes $d=0$, when $q=1$ and
$G$ is constant.

The minimal support $U$ of $S$ is base-point-free and therefore
defines a linearly full map $\psi_U:Y\to\PP(U^*)$.  Set
\[
 E=\operatorname{Im}\bigl(\Sym^qU\longrightarrow H^0(Y,H)\bigr).
\]
Since $F=aS^q$, one has $F\in E\otimes\bar E$.
For every linear functional $\ell$ on $H^0(Y,H)$ vanishing on $E$,
\[
 0=(\ell\otimes\bar\ell)(F)=\sum_{j=0}^N|\ell(s_j)|^2.
\]
Thus each coordinate section $s_j$ belongs to $E$.
The original immersion consequently factors through $\psi_U$ and
a degree-$q$ polynomial map defined along $\psi_U(Y)$.
Since $\varphi$ is an embedding by
\Cref{prop:polarization-decomposition}, $\psi_U$ separates points
and tangent vectors.  Compactness makes it an embedding.
The sum of squares used above comes from $F$, so the argument does
not require the coefficient form of $S$ to be positive semidefinite.
\end{proof}

For a projection to be an embedding, its center must avoid the
secant and tangent lines.  For the Veronese image we show that their
union has dimension $2n+1$ with one possible exception.

\begin{lemma}\label{lem:veronese-secant}
Let $Y^n\subset\PP(W)$, $n\ge1$, be a smooth, connected, linearly full
projective variety, and let $q\ge2$ be an integer.  If a base-point-free
subsystem of the restricted degree-$q$ forms embeds $Y$ in
$\PP^N$ with $N\le2n$, then $q=2$ and $Y=\PP(W)\simeq\PP^n$.
\end{lemma}

\begin{proof}
Write $\widehat T_uY$ for the tangent space to the affine cone at
a nonzero vector $u$ over $Y$.  Differentiating $u\mapsto u^q$ gives
\[
 \widehat T_{u^q}\nu_q(Y)=u^{q-1}\widehat T_uY.
\]
For independent $u,v\in W$, unique factorization in $\Sym W$ gives
\[
 u^{q-1}W\cap v^{q-1}W=0\quad(q\ge3),
 \qquad uW\cap vW=\CC uv.
\]
Terracini's lemma identifies the general affine tangent space of the
secant variety with the sum of two general affine tangent spaces of
$\nu_q(Y)$.  For $q\ge3$ this sum has dimension $2(n+1)$, so
$\dim\Sec(\nu_q(Y))=2n+1$.
For $q=2$, the same conclusion holds unless the two general affine
tangent spaces have a nonzero intersection.  Such an intersection
must contain $uv$, so $v\in\widehat T_uY$ for
a general pair $u,v$.  Fixing general $u$ and taking the closure gives
$Y\subset\PP(\widehat T_uY)\simeq\PP^n$.
Fullness and dimension then give $Y=\PP^n$.

It remains to exclude the case $\dim\Sec(\nu_q(Y))=2n+1$.
We may replace $\PP^N$ by the span of the projected image.  In the
span $\PP^M$ of $\nu_q(Y)$, the subsystem defines a linear projection
to $\PP^N$, with $M\ge2n+1>N$.  The center has dimension $M-N-1$.
Since $(M-N-1)+(2n+1)\ge M$, it meets the secant variety.

On smooth $Y$, length-two subschemes are pairs of distinct points
or limits of such pairs along tangent directions.  Their spans in the
Veronese embedding form a $\PP^1$-bundle over $\operatorname{Hilb}^2(Y)$.
By properness its image is the whole secant variety.  Thus the center
meets a line spanned by a length-two subscheme, whereas an embedding
must separate every such subscheme.
\end{proof}

In the exceptional case of the quadratic Veronese embedding, the
identity $F=aS^2$ forces the complete system of quadrics.

\Needspace{3\baselineskip}
\begin{theorem}\label{thm:einstein-integrality}
Let $(X^n,g)$, $n\ge2$, be connected and K\"ahler--Einstein, and let
\[
 \varphi:(X^n,g)\longrightarrow(\PP^N,g_{\FS})
\]
be a holomorphic isometric immersion with $N\le2n$.  Then
$\lambda/2$ is a positive integer.  Moreover, the image is open in a
compact connected projective submanifold with the same span and
induced Einstein constant.
\end{theorem}

\begin{proof}
By \Cref{prop:local-sign}, the Einstein constant is positive, and
\Cref{lem:positive-continuation} gives the asserted compact continuation $Y$.
Write $\lambda/2=p/q$ in lowest terms and suppose $q>1$.
By \Cref{lem:common-root}, the inclusion of $Y$ in $\PP^N$ is
given by degree-$q$ polynomials in the coordinates of the support
embedding $\psi_U$ of $S$.  Thus \Cref{lem:veronese-secant} gives
$q=2$ and $\psi_U(Y)=\PP(U^*)\simeq\PP^n$, with $B=\OO_{\PP^n}(1)$.

Since every point of $\PP(U^*)$ occurs, positivity on the diagonal
makes the coefficient form of $S$ positive definite on $U^*$.
Hence its symmetric square is positive definite as well.
Since multiplication identifies $\Sym^2 U$ with $H^0(\PP^n,\OO(2))$
and $F=aS^2$, we obtain
\[
 N+1\ge\rank F=\rank S^2=\binom{n+2}{2}>2n+1
 \qquad(n\ge2).
\]
This contradicts $N\le2n$.  Hence $q=1$.
\end{proof}

\begin{remark}
The bound $N\le2n$ in \Cref{thm:einstein-integrality} cannot be
replaced by $N\le2n+1$ for all $n\ge2$.  The quadratic Veronese
surface in $\PP^5$ has $H=\OO_{\PP^2}(2)$ and $-K_{\PP^2}=\OO_{\PP^2}(3)$,
so $\lambda/2=3/2$.  Here $B=\OO_{\PP^2}(1)$, $q=2$ and $d=3$.

In homogeneous coordinates on $\PP^2$, put
$S(x,\bar y)=\sum_{i=0}^2 x_i\overline{y_i}$.  The coordinates $x_i^2$
and $\sqrt{2}\,x_i x_j$ for $i<j$ give $F=S^2$.  Since $g_G=(3/2)g_F=3g_S$,
\Cref{lem:kernel-uniqueness} gives $G=bS^3$ for some $b>0$.
The identity $3-2=1$ gives the common root up to scale as $G/F=bS$.
The anticanonical kernel of \Cref{sec:further} is
$R=F^3/G=b^{-1}S^3$.
\end{remark}

\section{The Gauss factor and the codimension}
\label{sec:endpoint}

Suppose first that the Gauss factor $k$ is a positive integer.  The Gauss map and the $k$-uple Veronese of
the immersion both induce $kg$, so their spans have the same dimension
by Calabi rigidity.  The number of Pl\"ucker coordinates is fixed,
whereas the Hilbert function of the image increases with $k$.
We will show that if the codimension $e$ in the span is at least
two, the Hilbert function already exceeds this number at $k=e$.

Let $\varphi:Y^n\to\PP^N$ be a linearly full holomorphic immersion,
where $Y$ is connected and $n\ge1$, and put $H=\varphi^*\OO_{\PP^N}(1)$.
Let $Z$ be the Zariski closure of the image.  It is irreducible,
since a connected complex manifold is not a finite union of proper
analytic subsets.  Its dimension $t$ is at least $n$ and may be
larger if the source is noncompact.
For $m\ge1$, define
\[
 h_\varphi(m):=
 \dim\operatorname{Im}\!\left(
 H^0(\PP^N,\OO_{\PP^N}(m))
 \longrightarrow H^0(Y,H^{\otimes m})
 \right).
\]
Then $h_\varphi(m)-1$ is the projective dimension of the span of
$(\nu_m\circ\varphi)(Y)$.  The kernel of the restriction map consists
of the degree-$m$ equations of $Z$.  Hence $h_\varphi$ is the Hilbert
function $h_Z$ of the homogeneous coordinate ring of $Z$.  This
applies even to a germ and makes no completeness assumption on
the linear system.  For $e=N-n$ we claim that
\begin{equation}\label{eq:hilbert-lower}
 h_Z(m)\ge\binom{n+m}{n}+e\binom{n+m-1}{n},\qquad m\ge1.
\end{equation}
To reduce to $t=n$, fix $m,N$ and consider the
bound in dimension $t$,
\[
 L_t=\binom{t+m}{m}+(N-t)\binom{t+m-1}{m-1}.
\]
For $m=1$ this is $N+1$, and for $m\ge2$ Pascal's identity gives
\[
 L_{t+1}-L_t=(N-t)\binom{t+m-1}{m-2}\ge0
 \qquad(t<N).
\]
Thus $h_Z(m)\ge L_t$ implies $h_Z(m)\ge L_n$.

Assume now that $\dim Z=n$.  For $e,m\ge2$ the bound is due to
Park \cite[Theorem~1.3(1)]{Park2015}.  The following proof also
covers the smaller values of $e$ and $m$.
Take successive general hyperplane sections
$Z_j\subset\PP^{j+e}$ of dimension $j$, with $Z_n=Z$.
By Bertini they are integral for $j\ge1$, and $Z_0$ is a reduced finite set.
Nondegeneracy passes from $Z_j$ to $Z_{j-1}$.  Indeed, the sequence
\[
 0\longrightarrow\OO_{Z_j}\xrightarrow{\cdot\ell_j}\OO_{Z_j}(1)
 \longrightarrow\OO_{Z_{j-1}}(1)\longrightarrow0
\]
and $H^0(Z_j,\OO_{Z_j})=\CC$ show that a linear form vanishing on
$Z_{j-1}$ restricts on $Z_j$ to a multiple of the slicing form
$\ell_j$.  Since $Z_j$ is nondegenerate, the same equality holds
in $\PP^{j+e}$.

Write $R_j$ for the homogeneous coordinate ring of $Z_j$ and $h_j$
for its Hilbert function.  Multiplication by $\ell_j$ on $R_j$
is injective, and $R_j/(\ell_j)$ surjects onto $R_{j-1}$.  Hence
\[
 h_j(m)-h_j(m-1)\ge h_{j-1}(m).
\]
Since $Z_0$ spans $\PP^e$, one has $h_0(1)=e+1$.
Multiplication by a linear form nonvanishing on $Z_0$ gives
$h_0(m)\ge e+1$ for every $m\ge1$.  Since $h_j(0)=1$ for all $j$,
successive summation and Pascal's identity give
\eqref{eq:hilbert-lower}.

For the upper bound we follow Hulin \cite[Section~6.2]{Hulin1996}.
Taking the $b$-uple Veronese of the Gauss map allows a positive
rational Gauss factor $k=a/b$.

\begin{proposition}\label{prop:gv}
Let $\varphi:(Y^n,g)\to(\PP^N,g_{\FS})$ be a linearly full holomorphic
isometric immersion, with $(Y,g)$ connected and K\"ahler--Einstein.
Put $M=\binom{N+1}{n+1}$ and assume that the Gauss factor is
\[
   k=\frac ab,\qquad a,b\in\mathbb Z_{>0},\quad \gcd(a,b)=1.
\]
Then
\[
   h_\varphi(a)
   =\dim\langle(\nu_b\circ\Gamma)(Y)\rangle+1
   \le\binom{M+b-1}{b}.
\]
In particular, if $k=m\in\mathbb Z_{>0}$, then
\[
   h_\varphi(m)\le \binom{N+1}{n+1},
\]
and, with $e=N-n$,
\[
   e\binom{m+n-1}{m-1}+\binom{m+n}{m}
   \le \binom{n+e+1}{e}.
\]
\end{proposition}

\begin{proof}
By the Gauss map identity,
\[
  (\nu_b\circ\Gamma)^*g_{\FS}
    =b\,\Gamma^*g_{\FS}=bk g=ag=(\nu_a\circ\varphi)^*g_{\FS}.
\]
Restricting both targets to the image spans and applying
\Cref{thm:calabi}, we find that both spans have projective
dimension $h_\varphi(a)-1$.
The coordinates of $\nu_b\circ\Gamma$ are the $\binom{M+b-1}{b}$
monomials of degree $b$ in the $M$ Pl\"ucker coordinates, up to
constant factors.  This proves the upper bound for $h_\varphi(a)$.
For integral $k=m$, take $b=1$ and combine the resulting
upper bound with \eqref{eq:hilbert-lower}.
\end{proof}

For positive integral $k$, the upper bound is independent of $k$.
To exclude $k\ge e$, it therefore suffices to compare the bounds
at $k=e$.  This obstruction is local and requires no restriction
on $e$ relative to $n$.

\Needspace{3\baselineskip}
\begin{theorem}\label{thm:endpoint}
Let $e\ge2$ and $n\ge1$.  Let $(Y^n,g)$ be connected and
K\"ahler--Einstein, and let
\[
   \varphi:(Y^n,g)\longrightarrow(\PP^{n+e},g_{\FS})
\]
be a linearly full holomorphic isometric immersion.  If the Gauss
factor $k$ is an integer, then $k\le e-1$.
\end{theorem}

\begin{proof}
Suppose $k=m$ is an integer with $m\ge e$.  Evaluating the increasing
lower bound in \eqref{eq:hilbert-lower} at $e$ gives
\[
 \begin{aligned}
 h_\varphi(m)&\ge\binom{n+e}{e}+e\binom{n+e-1}{e-1}\\
 &=\binom{n+e+1}{e}+n\binom{n+e-1}{e-2}.
 \end{aligned}
\]
The last equality follows from Pascal's identity and
$(e-1)\binom{n+e-1}{e-1}=(n+1)\binom{n+e-1}{e-2}$.
Thus $h_\varphi(m)$ exceeds the upper bound in \Cref{prop:gv},
since $n\ge1$ and $e\ge2$.
\end{proof}

In the range $2\le e\le n$, \Cref{thm:einstein-integrality}
guarantees integrality.

\begin{theorem}\label{thm:strict}
Let $n\ge e\ge2$, and let
\[
 \varphi:(X^n,g)\longrightarrow(\PP^{n+e},g_{\FS})
\]
be a linearly full holomorphic isometric immersion from a connected
K\"ahler--Einstein manifold.  Its image is open in a compact connected
projective submanifold with the same span and induced Einstein constant.
Moreover,
\[
 k\in\{0,1,\ldots,e-1\},\qquad
 \lambda\ge2(n+2-e).
\]
\end{theorem}

\begin{proof}
Since $n+e\le2n$, \Cref{thm:einstein-integrality} gives the compact
continuation and $\lambda/2\in\mathbb Z_{>0}$.  Thus
$k=n+1-\lambda/2$ is integral, and $k\ge0$ by the Gauss map identity.
Hence \Cref{thm:endpoint} gives $k\le e-1$.  The bound for $\lambda$ follows.
\end{proof}

In codimension three this gives, for every $n\ge3$,
\[
 k\in\{0,1,2\},\qquad \frac\lambda2\ge n-1.
\]

For $e>n$ the Gauss factor need no longer be integral.  We use the
same comparison as in \Cref{prop:gv} to extend the Gauss map to
the Zariski closure of the image.  This will let us apply Hulin's
rank estimate in the dimension of the closure, which may exceed $n$.

\begin{lemma}\label{lem:gauss-extension}
Let $\varphi:(X^n,g)\to(\PP^N,g_{\FS})$ be a holomorphic isometric
immersion of a connected K\"ahler--Einstein manifold with positive
rational Gauss factor $k$.  Let $Z$ be the reduced Zariski closure
of $\varphi(X)$.  There is a morphism
$\gamma:Z\to\Gr(n+1,N+1)$ such that
\[
 \gamma\circ\varphi=\Gamma,\qquad
 \gamma^*g_{\FS}=k\,g_{\FS}|_{Z_{\mathrm{reg}}}
 \quad\text{on }Z_{\mathrm{reg}},
\]
where the Grassmannian has its Pl\"ucker metric.
If $\dim Z=n$, then $Z$ is smooth, $\gamma$ is its Gauss map and
the induced metric on $Z$ is Einstein with the same constant as $g$.
\end{lemma}

\begin{proof}
Write $k=a/b$ with $a,b$ positive integers.
The maps $\nu_a\circ\varphi$ and $\nu_b\circ\Gamma$ both induce $ag$.
As in \cite[Section~6.2]{Hulin1996}, Calabi rigidity gives a
projective-unitary isomorphism $U$ between their spans such that
\[
 \nu_b\circ\Gamma=U\circ\nu_a\circ\varphi.
\]
Taking Zariski closures, we see that $\nu_a(Z)$ lies in the
domain of $U$ and that $U(\nu_a(Z))\subset\nu_b(\Gr(n+1,N+1))$.
Thus
\[
 \gamma=\nu_b^{-1}\circ U\circ\nu_a|_Z:
 Z\longrightarrow\Gr(n+1,N+1)
\]
is a morphism with $\gamma\circ\varphi=\Gamma$.  On the smooth
locus $Z_{\mathrm{reg}}$, pulling back the Fubini--Study metric
along $\nu_b\circ\gamma=U\circ\nu_a|_Z$ gives
$b\,\gamma^*g_{\FS}=a\,g_{\FS}|_{Z_{\mathrm{reg}}}$.

Suppose $\dim Z=n$.  By Zariski density, $\varphi(X)$ meets
$Z_{\mathrm{reg}}$.  Their intersection is open in $Z_{\mathrm{reg}}$
in the analytic topology by equality of dimensions.  There $\gamma$
agrees with the Gauss map of $Z_{\mathrm{reg}}$.
Since $Z$ is irreducible, the two maps agree throughout
$Z_{\mathrm{reg}}$.  The Nash blow-up of $Z$ is the closure of the
graph of this Gauss map.  Indeed, in an affine chart the projective
tangent plane at a point determines its tangent directions and
conversely.  This closure is the graph of $\gamma$, so its
projection to $Z$ is an isomorphism.  Nobile's theorem
\cite[Theorem~2]{Nobile1975} states that a reduced irreducible
complex algebraic variety whose Nash blow-up is an isomorphism is
smooth.  Hence $Z$ is smooth.

The induced metric on $Z$ is Einstein with constant $\lambda$
by real analyticity, since this holds on a nonempty open subset.
\end{proof}

We recall Hulin's estimate \cite[Lemma~7.4]{Hulin1996}.  Suppose a
real-analytic K\"ahler manifold of dimension $t$ admits holomorphic
isometric immersions for both $g$ and $\alpha g$ into projective spaces,
with the second target $\PP^{M-1}$.  If $h-1<\alpha\le h$ for an
integer $h\ge2$, then $M\ge\binom{t+h}{t}$.
Indeed, for centered affine lifts $(1,u)$ and $(1,v)$, polarization
of the diastases gives
$1+\langle v(z),v(w)\rangle=(1+\langle u(z),u(w)\rangle)^\alpha$.
As in \cref{sec:local}, truncation through degree $h$ in each
variable leaves positive weights on the products $u^\beta$,
$|\beta|\le h$.  Taking $t$ components of $u$ as coordinates
already gives $\binom{t+h}{t}$ independent jets.
\begin{proposition}\label{prop:extra-positivity}
Let $(X^n,g)$, $n\ge2$, be connected and K\"ahler--Einstein, and let
$\varphi:(X,g)\to(\PP^N,g_{\FS})$ be a holomorphic isometric immersion.
If $\varphi$ is linearly full and $e=N-n\ge2$, then
\[
 0\le k=n+1-\frac{\lambda}{2}<e.
\]
For $N\le2n+1$, even without linear fullness, $\lambda>0$ and the
image is open in a compact connected projective submanifold with
the same span and induced Einstein constant.
\end{proposition}

\begin{proof}
Assume first that $\varphi$ is linearly full and $e\ge2$.
For $e\le n$ the bound follows from \Cref{thm:strict}.  Suppose
$k\ge e\ge n+1$.  By \Cref{thm:hulin-package}, $k$ is rational, and
\Cref{thm:endpoint} excludes integral $k$.  Thus $h=\lceil k\rceil\ge e+1$.

Let $Z$ and $\gamma$ be as in \Cref{lem:gauss-extension}, and put
$t=\dim Z\ge n$ and $M=\binom{N+1}{n+1}$.  The inclusion of
$Z_{\mathrm{reg}}$ in $\PP^N$ and the map $\gamma$ in Pl\"ucker
coordinates induce metrics in the ratio $k$.  If $t\ge n+1$,
Hulin's estimate gives
\[
 M\ge\binom{t+h}{t}
 \ge\binom{n+e+2}{n+1}
 >\binom{n+e+1}{n+1}=M.
\]
Thus $t=n$.  By \Cref{lem:gauss-extension}, $Z$ is a smooth compact
K\"ahler--Einstein submanifold with Einstein constant $\lambda$.
Hulin's compact positivity theorem \cite{Hulin2000} gives
$\lambda>0$, contrary to $k\ge e\ge n+1$.

Finally, if $N\le2n+1$, pass to the span of the image.  For span
dimension at most $2n$ use \Cref{prop:local-sign}.  Otherwise
$e=n+1$ and $k<e$ again gives $\lambda>0$.
Now \Cref{lem:positive-continuation} gives the compact continuation.
\end{proof}

For a linearly full surface in $\PP^5$, the case $\lambda=0$
would give $k=e=3$, excluded by \Cref{thm:endpoint}.  For
$\lambda<0$ we have $h=\lceil k\rceil\ge4$, and a closure of dimension at least
three would require at least $\binom{3+4}{3}=35$ Pl\"ucker
coordinates.  Only $\binom{6}{3}=20$ are available.  Thus the
argument above gives compact continuation also in the surface case.

\subsection{The equality case in the rank estimate}

At $N=2n+2$ the rank estimate can give equality.  We will use the
fact that equality must then hold at every point of the closure,
including any singular points.

\begin{proposition}\label{prop:jet-bound}
Under the hypotheses of \Cref{prop:extra-positivity}, if the immersion
is linearly full and $e=N-n\ge n+2$, then $k<e-1$.
Consequently, for $N\le2n+2$, with no fullness assumption, $\lambda>0$
and the image is open in a compact connected projective submanifold
with the same span and induced Einstein metric.
\end{proposition}

\begin{proof}
Suppose the immersion is full and $k\ge e-1$.  Put
$r=n+1$, $M=\binom{r+e}{r}$ and let $Z$ be the reduced Zariski
closure of the image.  By \Cref{thm:hulin-package}, $k$ is
rational.  Since $k\ge e-1\ge r$, we have $\lambda\le0$.
Thus $t=\dim Z\ge r$, for otherwise \Cref{lem:gauss-extension}
would give a compact Einstein submanifold with nonpositive
Einstein constant, contrary to Hulin's theorem \cite{Hulin2000}.

If $k$ is integral, \Cref{prop:gv} gives $h_Z(k)\le M$.
On the other hand, the lower bound \eqref{eq:hilbert-lower} in
dimension at least $r$ gives
\[
 h_Z(k)\ge h_Z(e-1)\ge
 \binom{r+e-1}{r}+(e-1)\binom{r+e-2}{r}>M.
\]
Indeed, the Hilbert function is nondecreasing by multiplication
by a nonzero linear form, and the last inequality follows from
Pascal's identity since
\[
 \frac{\binom{r+e-1}{r-1}}{\binom{r+e-2}{r}}
 =\frac{r(r+e-1)}{e(e-1)}<2\le e-1.
\]

Otherwise write $k=a/b$ in lowest terms and put $h=\lceil k\rceil\ge e$.
Let $\gamma$ be the morphism of \Cref{lem:gauss-extension} and
$L=\gamma^*\OO(1)$, with $\OO(1)$ the Pl\"ucker bundle.
We claim that at every closed point $z\in Z$ the $M$ Pl\"ucker
sections of $L$ span the space of $h$-jets.  In a local frame
this space is
\[
              A=\OO_{Z,z}/\mathfrak m_z^{h+1}.
\]

Choose unitary coordinates centered at $z$ and $\gamma(z)$, and
write $(1,x)$ and $(1,y)$ for the respective affine lifts on $Z$.
In $A\otimes_{\CC}\bar A$ we have
\[
 1+\sum_i y_i\otimes\bar y_i
     =\left(1+\sum_j x_j\otimes\bar x_j\right)^k.
\]
Indeed, lift the unitary identification of Veronese spans in
\Cref{lem:gauss-extension} so that it matches the two central
vectors.  The corresponding pure powers of the lifts agree under
this identification, since they are proportional and both pair
to one with their central vector.  Pairing at two independent
points gives equality of the $b$th power of the left side and the
$a$th power of the kernel in parentheses.  The identity holds on
the reduced product of the two charts, hence also on the truncated
local rings.  There the $b$th root with constant term one is unique.

The monomials in $x$ of degree at most $h$ span $A$ and all their
weights on the right are positive, since $h-1<k<h$.  Higher
degrees vanish.  A sum of Hermitian squares with positive weights
has rank equal to the dimension of the span of its vectors, even
when these are dependent.  Thus $1,y_1,\ldots,y_{M-1}$ span $A$,
as claimed.

The associated graded ring of $\OO_{Z,z}$ is standard graded of
dimension $t$.  By graded Noether normalization it contains a
polynomial ring on $t$ linear forms.  Summing dimensions through
degree $h$ gives
\[
  M\ge\dim_{\CC} A\ge\binom{t+h}{t}
      \ge\binom{r+e}{r}=M.
\]
At a singular point the degree-one piece alone would have dimension
greater than $t$, making the second inequality strict.  Thus $Z$
is smooth, $t=r$ and $h=e$.  The map from $\OO_Z^M$ to the jet
bundle $J^e L$ given by the sections is surjective on every fiber
and the ranks agree.  Hence $J^e L$ is trivial.

Trivial jet bundles were studied by Sommese \cite{Sommese1978}.
Here the determinant suffices.  Write $H=c_1(\OO_Z(1))$, so that
$c_1(L)=kH$ by the Veronese comparison.  The successive quotients
of the jet filtration are $\Sym^i\Omega_Z^1\otimes L$ for
$0\le i\le e$.  With $r_i=\binom{t+i-1}{t-1}$ their first Chern
classes are $r_i(kH+iK_Z/t)$ by symmetry of the Chern roots.
Since $\sum_i i r_i=tMe/(t+1)$, we get
\[
       0=c_1(J^e L)=M\left(kH+\frac{e}{t+1}K_Z\right)
\]
(see also \cite[Section~1]{DiRoccoSommese2001}).
Now $(t+1)k/e>t$ since $k>e-1$ and $e\ge t+1$.
Adjunction on a general smooth irreducible curve section gives
$2g-2<-\deg Z$.  Thus $\deg Z=1$, impossible since $Z$ spans
$\PP^N$ and $t=n+1<N$.

Finally, if the span has dimension $2n+2$, the new bound gives
$k<n+1$.  Apply \Cref{lem:positive-continuation} in this case
and \Cref{prop:extra-positivity} in smaller spans.
\end{proof}
\section{The compact codimension-three reduction}
\label{sec:compact-reduction}

Let $Y^n\subset\PP^{n+3}$ be the compact continuation of a linearly
full K\"ahler--Einstein immersion, with $n\ge3$.  Write
$-K_Y=rA$ and $H=\OO_Y(1)=sA$ as in
\Cref{prop:polarization-decomposition}.  Since $r/s=\lambda/2\ge n-1$,
it suffices to prove $r\le n-1$ to determine both $r$ and $s$.
The resulting equality $-K_Y=(n-1)H$ will allow us to apply the
classification of del Pezzo manifolds to the given polarization.

\subsection{The Fano index}

We use the index characterization of projective space and the quadric
\cite{KobayashiOchiai1973}.

\begin{theorem}[Kobayashi--Ochiai]\label{thm:KO}
Let $Y^n$ be a smooth connected Fano manifold, $n\ge3$, and write
$-K_Y=rA$ with $A$ primitive ample and $r$ the Fano index.
Then $r\le n+1$.  If $r=n+1$, then
$(Y,A)\simeq(\PP^n,\OO_{\PP^n}(1))$.  If $r=n$, then
$(Y,A)\simeq(Q^n,\OO_{Q^n}(1))$.
\end{theorem}

For either homogeneous variety, the Einstein condition determines
the dimension of the span once $s$ is fixed.  As $s$ increases from
one to two, that dimension passes from below $n+3$ to above $n+3$.

\begin{proposition}\label{prop:coindex-low}
Let $n\ge3$ and let $Y^n\subset\PP^{n+3}$ be a smooth, compact,
connected, linearly full submanifold with induced K\"ahler--Einstein metric.
In the primitive decomposition $-K_Y=rA$, $H:=\OO_Y(1)=sA$ of
\Cref{prop:polarization-decomposition}, one has $r\le n-1$.
Equivalently, $\operatorname{coind}(Y)\ge2$.
\end{proposition}

\begin{proof}
By \Cref{thm:KO}, the cases $r=n+1$ and $r=n$ give $\PP^n$ and
$Q^n$, respectively, with $H=\OO(s)$.  In both cases
\Cref{cor:homogeneous-complete} forces the embedding to use the complete
linear system.  At $s=1$ the two spans have dimensions $n$ and $n+1$.
At $s=2$ their dimensions are, respectively,
\[
   \binom{n+2}{2}-1,\qquad \binom{n+3}{2}-2.
\]
Both exceed $n+3$ for $n\ge3$, and the dimensions increase with $s$.
Thus neither variety admits a linearly full Einstein realization in
$\PP^{n+3}$.
\end{proof}

The index bound and the Gauss factor bound now force equality in
$\operatorname{coind}(Y)\le k$.

\begin{proposition}\label{prop:fundamental-delpezzo}
Let $n\ge3$ and let $Y^n\subset\PP^{n+3}$ be smooth, compact,
connected and linearly full, with induced K\"ahler--Einstein metric.
Then
\[
   -K_Y=(n-1)H,
   \qquad H=\OO_Y(1)\ \text{is primitive},
   \qquad k=2.
\]
\end{proposition}

\begin{proof}
By \Cref{prop:coindex-low} and \Cref{thm:strict} with $e=3$, the
inequality of \Cref{prop:polarization-decomposition} gives
\[
   2\le\operatorname{coind}(Y)\le k\le2.
\]
Thus $r=n-1$ and $k=2$.  Equality in the middle forces $s=1$,
so $H=A$.
\end{proof}

\subsection{The degree of the del Pezzo manifold}

We call a smooth polarized $n$-fold $(Y,H)$ with $n\ge2$ and $-K_Y=(n-1)H$
a \emph{del Pezzo manifold}.  This definition allows $H$ to be
divisible.  In our case $H$ is primitive, but the $n+4$ independent
sections giving the embedding might still span a proper subspace
of $H^0(Y,H)$.

\begin{lemma}
\label{lem:section-count}
Let $Y^n$ be a smooth connected projective variety, $n\ge2$, and let $H$
be a very ample line bundle such that
\[
   -K_Y=(n-1)H.
\]
Put $d=H^n$.  Then
\begin{equation}\label{eq:delpezzo-sections}
   h^0(Y,H)=n+d-1.
\end{equation}
\end{lemma}

\begin{proof}
By Bertini, successive general members of the very ample system
$|H|$ cut out smooth irreducible sections
$Y=Y_n\supset Y_{n-1}\supset\cdots\supset Y_1=C$ with $\dim Y_j=j$.
Write $H_j=H|_{Y_j}$.  Adjunction gives $-K_{Y_j}=(j-1)H_j$.
In particular $C$ has genus one, so $h^0(C,H_1)=\deg H_1=d$ by
Riemann--Roch.  For $j\ge2$, $Y_j$ is Fano.  Kodaira vanishing gives
$H^1(Y_j,\OO_{Y_j})=0$, and the sequence
\[
  0\longrightarrow\OO_{Y_j}\longrightarrow H_j
  \longrightarrow H_{j-1}\longrightarrow0
\]
increases the section count by one at each step from $C$ back to $Y$.
There are $n-1$ such steps.
\end{proof}

For our embedding in $\PP^{n+3}$ we obtain $n+4\le n+d-1$, or
$d\ge5$.  In Fujita's terminology,
\eqref{eq:delpezzo-sections} says that $(Y,H)$ has total deficiency
$n+d-h^0(Y,H)=1$.  His classification in this range is as follows
\cite[Introduction, (3.5), (5.1), (5.6)--(5.9), (5.16)--(5.18)]{Fujita1980},
\cite[Introduction and (12.16)--(12.18)]{Fujita1981}.

\begin{theorem}[Fujita]\label{thm:fujita-high-degree}
Let $(Y^n,H)$ be a smooth polarized del Pezzo manifold, $n\ge3$, with $H$
very ample and $d=H^n\ge5$.  Then one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $d=5$ and
\[
   Y=V_5^n=\Gr(2,5)\cap\PP^{n+3},\qquad 3\le n\le6,
\]
a smooth linear section in the Pl\"ucker embedding.
\item $d=6$ and $Y$ is $(\PP^1)^3$ or $\operatorname{Fl}(1,2;3)$ when
      $n=3$, or $\PP^2\times\PP^2$ when $n=4$, with their fundamental
      polarizations.
\item $d=7$, $n=3$, and
\[
   (Y,H)\simeq(\operatorname{Bl}_p\PP^3,2L-E),
\]
where $L$ is the pullback of the hyperplane class and $E$ is the
exceptional divisor.
\item $d=8$, $n=3$, and
\[
   (Y,H)\simeq(\PP^3,\OO_{\PP^3}(2)).
\]
\end{enumerate}
\end{theorem}

In degree six the complete linear system has one section too many.
Here homogeneity will exclude an Einstein metric induced by a
proper subsystem.

\begin{proposition}
\label{prop:degree-ge-six}
Under the hypotheses of \Cref{prop:fundamental-delpezzo}, $H^n=5$.
\end{proposition}

\begin{proof}
Since $d\ge5$, it suffices to exclude the last three
entries in \Cref{thm:fujita-high-degree}.

In degree six the varieties are rational homogeneous, so
\Cref{cor:homogeneous-complete} forces the complete system $|H|$.
It has $n+5$ sections by \Cref{lem:section-count}, one more than a
full embedding in $\PP^{n+3}$ uses.

In degree seven the connected automorphism group of
$\operatorname{Bl}_p\PP^3$ is the stabilizer of $p$ in
$\operatorname{PGL}_4(\CC)$.  Indeed, the connected group fixes the
class of $L$, so it descends under the blowdown defined by $|L|$
and fixes $p$.  Conversely, every projective automorphism fixing
$p$ lifts to the blowup.  This parabolic subgroup has nontrivial
unipotent radical, so Matsushima's theorem \cite{Matsushima1957}
excludes a K\"ahler--Einstein metric.

In degree eight the hyperplane class is twice the generator of
$\Pic(\PP^3)$, contrary to the primitivity in
\Cref{prop:fundamental-delpezzo}.
\end{proof}

\subsection{The quintic linear sections}

By \Cref{prop:degree-ge-six,thm:fujita-high-degree}, we are left with
\[
   V_5^n=\Gr(2,5)\cap\PP^{n+3},\qquad 3\le n\le6.
\]
Since $h^0(Y,H)=n+4$, the embedding now uses the complete linear
system.  Its induced metric still depends on the Hermitian form on
the ambient vector space.  In dimensions four and five, however,
the automorphism group rules out any K\"ahler--Einstein metric.
K.~Fujita proved the stronger assertion of K-instability in
both dimensions \cite{KFujita2017}.  We give the short argument
by reductivity.

\begin{proposition}
\label{prop:V5-45}
The quintic del Pezzo fourfold $V_5^4$ and fivefold $V_5^5$ admit no
K\"ahler--Einstein metric.
\end{proposition}

\begin{proof}
For each of the linear sections $V_5^5$ and $V_5^4$, the
automorphism group has a normal subgroup
$U\simeq\mathbb G_a^4\rtimes\mathbb G_m$
\cite[Corollaries~3.10 and~3.14]{DuboulozKishimotoMontero2024}.
Its unipotent radical $\mathbb G_a^4$ is characteristic in $U$,
hence normal in the full group.  Since it is connected, it lies
in $\Aut^0(V_5^n)$.  Thus $\Aut^0(V_5^n)$ is not reductive,
and Matsushima's theorem \cite{Matsushima1957} excludes a
K\"ahler--Einstein metric in both dimensions.
\end{proof}

The threefold $V_5=V_5^3$ does carry a K\"ahler--Einstein metric
\cite[Theorems~1.10 and~1.17]{CheltsovShramov2009}.
For the classification we need to
exclude the fundamental polarization $H$.  The same argument
works on every $mH$ and allows indefinite coefficient forms.
We restrict the Einstein equation to a line and compare orders
of vanishing.  Manno and Salis use a related restriction to a
coordinate axis in the rotation-invariant case
\cite[Lemma~2.8, (14)]{MannoSalis2022}.

\begin{proposition}\label{prop:V5-not-Einstein}
Let $H$ be the fundamental polarization of the quintic del Pezzo
threefold $V_5$.  For every integer $m\ge1$, no Hermitian kernel on
$mH$ with positive diagonal induces a positive K\"ahler--Einstein
metric.  In particular, the fundamental embedding is never Einstein.
\end{proposition}

\begin{proof}
We use the binary sextic model recalled by Chi, Xie and Xu
\cite[Theorems~3.1--3.3]{ChiXieXu2024}, who attribute the orbit
description to Mukai and Umemura.  We have
\[
 V_5=\overline{\operatorname{PSL}_2(\CC)\cdot[u^5v-uv^5]}
 \subset\PP(\Sym^6\CC^2),
 \qquad\Aut^0(V_5)=\operatorname{PGL}_2(\CC).
\]
We identify $\operatorname{PSL}_2(\CC)$ with
$\operatorname{PGL}_2(\CC)$ via the natural map.
Here $H=\OO_{V_5}(1)$ and $-K_{V_5}=2H$.

Suppose that a kernel on $mH$ induces a K\"ahler--Einstein metric $g$.
Its K\"ahler class is $m\pi c_1(H)$, so $\lambda=4/m$.
By \Cref{lem:compact-group-normalization}, after an automorphism in
$\Aut^0(V_5)$ we may assume that $g$ is invariant under
$\operatorname{SU}(2)$.  The automorphism preserves $H$ by the sextic
model.  With the resulting linearization of $mH$, the kernel is
invariant by \Cref{lem:kernel-uniqueness}.
Write $\langle\cdot,\cdot\rangle$ for its Hermitian form
on $H^0(V_5,mH)^*$.  This form may be indefinite or degenerate.

The diagonal subgroup gives the points $[f_\tau]$ with
\[
 f_\tau=\tau u^5v-uv^5,\qquad \tau\in\CC^*.
\]
Their closure is a line in $V_5$.  Put
\[
 A=u\partial_u-v\partial_v,\qquad E=v\partial_u,\qquad F_0=u\partial_v.
\]
Along the affine part of the line the derivative in $\tau$ and the
vector fields induced by $E,F_0$ form a holomorphic tangent frame.
Indeed, the vectors
\[
 u^5v,\qquad 5\tau u^4v^2-v^6,\qquad \tau u^6-5u^2v^4
\]
are independent modulo $f_\tau$ even at $\tau=0$.

Evaluate sections at $[f_\tau]$ on the lift $f_\tau^{\otimes m}$.
Since $mH$ restricts to $\OO_{\PP^1}(m)$, the evaluation vector is
\[
 w(\tau)=\sum_{j=0}^m\tau^j w_j\in H^0(V_5,mH)^*.
\]
We use $A,E,F_0$ also for the induced operators on this space.
As $\exp(tA)f_\tau=e^{-4t}f_{e^{8t}\tau}$, the vector $w_j$ has
weight $8j-4m$.  Distinct weights are orthogonal by circle invariance.
The operators $E$ and $F_0$ shift weights by $-2$ and $2$, respectively.
Thus $Ew$ and $F_0w$ are orthogonal to one another and to both $w$
and $dw/d\tau$.

Put $z=|\tau|^2$.  The three functions
\[
 h=\langle w,w\rangle,\qquad P=\langle Ew,Ew\rangle,\qquad
 Q=\langle F_0w,F_0w\rangle
\]
are polynomials in $z$ of degree at most $m$.  Positivity at
$\tau=0$ and $\tau=\infty$ gives $h(0)>0$ and $\deg h=m$.
Invariance under $\operatorname{SU}(2)$ gives
$\langle E\xi,\eta\rangle=\langle\xi,F_0\eta\rangle$, by differentiating
along $E-F_0$ and $i(E+F_0)$.  Since $[F_0,E]=A$, we obtain
\[
 P-Q=\langle w,Aw\rangle=8zh'-4mh,
\]
where primes denote derivatives in $z$.

By equivariance, $Ew$ and $F_0w$ lift the two transverse fields.
The Gram determinant of $w,dw/d\tau,Ew,F_0w$ is $DPQ$, where the
first two vectors contribute the factor
\[
 D=h(h'+zh'')-z(h')^2=h^2(zh'/h)'.
\]
The Schur complement of $h$ is unchanged if we add multiples
of $w$ to the derivative lifts.  It is $h$ times the metric
matrix in our frame, so $DPQ=h^4\det g$.  Along the line the
determinant differs locally from that in a coordinate frame by
the squared modulus of a nowhere vanishing holomorphic function.
Thus the logarithms differ by a harmonic function.  Since
$\lambda=4/m$, the Einstein equation makes
\[
 m\log\det g+2\log h=\log\frac{(DPQ)^m}{h^{4m-2}}
\]
harmonic on the entire $\tau$-plane.  It is radial, hence constant
by the mean value property.  We have proved the polynomial identity
\begin{equation}\label{eq:V5-line}
 (DPQ)^m=C h^{4m-2},\qquad C>0.
\end{equation}

Let $\zeta_1,\ldots,\zeta_r$ be the distinct roots of $h$, with
multiplicities $a_1,\ldots,a_r$.  Since $\zeta_i\ne0$, the function
$(zh'/h)'$ has a double pole at $\zeta_i$.  Thus $D$ has order $2a_i-2$
there, and \eqref{eq:V5-line} gives
$\operatorname{ord}_{\zeta_i}(PQ)=2a_i+2-2a_i/m$.  Summing, we obtain
\[
 2m\ge\deg(PQ)\ge
 \sum_{i=1}^r(2a_i+2-2a_i/m)=2m+2r-2.
\]
Hence $h$ has a single root of multiplicity $m$, and $PQ$ has
order $2m$ there.  Since $\deg P,\deg Q\le m$, both $P$ and $Q$
vanish to order $m$.  But their difference $8zh'-4mh$ has order
$m-1$, a contradiction.
\end{proof}

\begin{corollary}\label{cor:V5-all-polarizations}
The quintic del Pezzo threefold $V_5$ admits no projectively induced
K\"ahler--Einstein metric in any polarization.
\end{corollary}

\begin{proof}
By weak Lefschetz, $\Pic(V_5)=\mathbb ZH$.  The projective kernel
of any holomorphic immersion into $\PP^N$ is therefore a kernel
on $mH$ for some $m\ge1$.  Now apply \Cref{prop:V5-not-Einstein}.
\end{proof}

\subsection{The Pl\"ucker embedding}

It remains to identify the embedding in dimension six up to
projective-unitary congruence.  The distinction matters here since a
projective change of coordinates can change the induced metric.

\begin{theorem}
\label{thm:compact-codim3-high}
Let $n\ge3$ and let $Y^n\subset\PP^{n+3}$ be smooth, compact,
connected and linearly full.  If the induced metric is K\"ahler--Einstein,
then
\[
   n=6,
   \qquad
   (Y,H)\simeq\bigl(\Gr(2,5),\OO_{\Gr(2,5)}(1)\bigr).
\]
A projective-unitary transformation identifies the embedding with the standard
Pl\"ucker embedding.
\end{theorem}

\begin{proof}
By \Cref{prop:fundamental-delpezzo,prop:degree-ge-six}, $Y$ is a del
Pezzo manifold of degree five in its fundamental polarization, with
$k=2$.  Thus \Cref{thm:fujita-high-degree} gives $Y=V_5^n$ for
$3\le n\le6$.  The dimensions $4$ and $5$ are
excluded by \Cref{prop:V5-45}, and the threefold by
\Cref{prop:V5-not-Einstein}.  Hence $n=6$ and $Y=\Gr(2,5)$.

The standard Pl\"ucker metric is $\operatorname{SU}(5)$-invariant.
The isotropy group $S(U(2)\times U(3))$ acts irreducibly on the
tangent space $\operatorname{Hom}(\CC^2,\CC^3)$ at the standard
$2$-plane.  Thus the invariant Ricci form is a scalar multiple of the
K\"ahler form.  The standard metric is therefore K\"ahler--Einstein,
with $\lambda=10$ and $k=2$ by $-K_{\Gr(2,5)}=5H$ and
\eqref{eq:c1-relation}.

By \Cref{lem:section-count}, $h^0(Y,H)=10=n+4$, so the given map
and the Pl\"ucker embedding use the same complete linear system.
In particular, their metrics lie in the same K\"ahler class.
By Bando--Mabuchi uniqueness \cite{BandoMabuchi1987}, an automorphism
of $\Gr(2,5)$ pulls one metric back to the other.  After this
reparametrization, Calabi rigidity gives the required
projective-unitary congruence.
\end{proof}

\section{Completion of the codimension-three classification}
\label{sec:completion}

We now combine the compact classification with Calabi's description
of curves and our earlier classification of surfaces.

Suppose first that $n=1$ and the image spans $\PP^m$.  Every
image germ has the same span, since a hyperplane containing it
contains the whole image by analytic continuation.  The Gaussian
curvature is constant.  Transfer the germ to the simply connected
space form of that curvature and extend the immersion to the
whole space form by Calabi's extension theorem
\cite[Theorems~10 and~11]{Calabi1953}.  By his classification of space forms
\cite[Theorem~13]{Calabi1953} the simply connected model must be a
projective line with an integral multiple of $g_{\FS}$.  Rigidity
(\Cref{thm:calabi}) identifies the immersion with $\nu_m$
up to projective-unitary congruence, so the multiple is $m$.  The equations of this rational normal
curve then hold on the entire image of the original immersion by
analytic continuation.  Its image is open in the curve.

Completeness has the same consequence in all dimensions.
Once the image lies in one of the stated models, the map to that
model is a local biholomorphic isometry by equality of dimensions.
If the source is complete, this map is a covering of the whole
model.  Each model is simply connected, so the covering has one
sheet.

\begin{proof}[Proof of \Cref{thm:full-main}]
For $n=1$ the span is $\PP^4$, giving the rational normal quartic.
For $n\ge2$ we use \Cref{prop:extra-positivity} when $n=2$ and
\Cref{cor:compact-cont-codim3} when $n\ge3$.  In either case
the image $\varphi(X)$ is open in a compact connected
K\"ahler--Einstein submanifold $Y\subset\PP^{n+3}$ with the same
span.  Thus $Y$ is linearly full.

Suppose $n=2$.  Apply our compact surface classification
\cite[Theorem~1.1]{CaibarLoiSurfaces} to $Y$.  Up to projective-unitary congruence, its embedding
is either the degree-$m$ Veronese of $\PP^2$ or the bidegree-$(m,m)$
Segre--Veronese of $\PP^1\times\PP^1$, for some integer $m\ge1$.
Their respective target dimensions are
\[
 \binom{m+2}{2}-1 \qquad\text{and}\qquad (m+1)^2-1.
\]
Only the first can equal five, and then $m=2$.

For $n\ge3$, \Cref{thm:compact-codim3-high} gives $n=6$ and a projective-unitary
transformation $U$ with $U(Y)=\Gr(2,5)\subset\PP^9$.
The assertion for complete sources follows from the covering
argument above.
\end{proof}

\begin{proof}[Proof of \Cref{thm:main}]
Let $L=\langle\varphi(X)\rangle\simeq\PP^{n+e}$, where $0\le e\le3$.
For $n=1$ the degree is $e+1$.  In particular, $\nu_2(\PP^1)$
is the standard conic up to projective-unitary congruence, and
$\nu_3(\PP^1)$ is the twisted cubic.  For $n\ge2$ and $e=3$ apply
\Cref{thm:full-main}.

It remains to consider $n\ge2$ and $e\le2$.  Regard $L$ as a linear subspace of $\PP^{n+2}$
with the induced metric.  By Hulin's local theorem
\cite[Theorem~8.1]{Hulin1996} (see also \cite{Chern1967,Tsukada1986}),
after a projective-unitary transformation one locally embedded image
germ is open in a linear $\PP^n$ or in the standard quadric
$Q^n\subset\PP^{n+1}$.  Each homogeneous equation of this model
pulls back to a holomorphic section vanishing on a nonempty open
subset of $X$.  Since $X$ is connected, all these equations hold on
$\varphi(X)$.  The image is open in the model by equality of
dimensions, so it has the same span.  Thus $e=0$ for projective
space and $e=1$ for the quadric.  In particular $e=2$ cannot occur.

The Einstein constants in the table follow from
\eqref{eq:c1-relation} on the compact models.  For the degree-$m$
Veronese of $\PP^a$ we have $\lambda/2=(a+1)/m$, for $Q^n$ we
have $-K_{Q^n}=nH$ by adjunction, and for $\Gr(2,5)$ we found
$\lambda/2=5$ in the proof of \Cref{thm:compact-codim3-high}.
In every case the map to the model is a local biholomorphic isometry,
and the completeness assertion follows as above.
\end{proof}

The distinction between surfaces and higher dimensions in this
proof comes from integrality.  For $n\ge3$ we have $n+3\le2n$,
so \Cref{thm:einstein-integrality} applies.  On the quadratic
Veronese surface the hyperplane class is twice the primitive class
and $\lambda/2=3/2$.

\section{Lines and tangent hyperplanes}\label{sec:lines}

We return to arbitrary codimension $e\ge2$.  On the compact
continuation of a linearly full immersion the Gauss factor has a
second interpretation.  For $H=\OO_Y(1)$ set
\[
                E=N_{Y/\PP^{n+e}}(-1).
\]
The normal sequence and \eqref{eq:c1-relation} give
\[
 c_1(E)=(n+1)c_1(H)-c_1(Y)=k\,c_1(H).
\]
Thus $k$ is the coefficient studied by Fedorov in the proof of the
Barth--Ionescu conjecture \cite[Section~1]{FedorovDegree}.  Here
the inequality $k<e$ comes from the Einstein equation, without a
degree hypothesis.

We will use both projections of the conormal variety
\[
 \mathcal C=\PP_Y(E)
 =\{(x,\Lambda)\in Y\times(\PP^{n+e})^*:T_xY\subset\Lambda\},
\]
where $T_xY$ denotes the embedded projective tangent space and
$\PP_Y(E)$ parametrizes one-dimensional quotients.  Write
$p:\mathcal C\to Y$ for the first projection and $A,J$ for the
hyperplane classes from the two factors.  The tautological class
is $J$.

\begin{proof}[Proof of \Cref{thm:line-bound}]
Since $n\ge e$, \Cref{thm:ambient-bounds} gives a smooth compact
continuation $Y$ and an integer $k\le e-1$.  If $n\le2k$, then
$n<2k+e-1$.  Suppose therefore that $n>2k$.  By
\Cref{prop:polarization-decomposition},
\[
             -K_Y=iH,\qquad i=n+1-k>\frac{n+2}{2}.
\]
It follows that $Y$ is covered by lines.  For a covering component
of the scheme of lines, the family through a general point has
dimension
\[
                    a=i-2=n-1-k\ge n-e.
\]
Here we use the index relative to the given embedding, as in
Ionescu--Russo \cite[Definition~1, Lemma~2 and the paragraph following it]{IR2017}.
By Marchesi--Massarenti--Tafazolian \cite[Proposition~3.1]{MMT2011}
we have $2a\le n+e-3$.  Substitution gives $n\le2k+e-1$.

Suppose $n=2k+e-1$.  Then $2a=n+e-3$, so the dual variety
$Y^\vee$ has dimension $n$ by \cite[Proposition~3.3]{MMT2011}.
Its dual defect is therefore $e-1$.  For $n\le2e+2$ we can apply
the classification of Ionescu and Russo
\cite[Proposition~10\textup{(vi)}, p.~142]{IR2017},
since $Y$ is Fano of index $i$ relative to $H$.  Thus $Y$ is
projectively equivalent to $\Gr(2,5)$ or the spinor tenfold.
The standard metrics are Einstein by isotropy irreducibility.
The respective indices are five and eight
(see \cite[Section~2.A, p.~3]{Manivel2019} for the latter).
Bando--Mabuchi uniqueness in the hyperplane class and Calabi
rigidity give projective-unitary congruence as in the proof of
\Cref{thm:compact-codim3-high}.  Both attain equality, with
$(n,e,k)=(6,3,2)$ and $(10,5,3)$, respectively.

It remains to exclude $n>2e+2$.  Since $n\le3e-3$, we have
$e\ge6$ and $n-e\ge6$.  We adapt Fedorov's comparison of the
two projections of the conormal variety
\cite[Proposition~1.3, (1.7)--(1.10), and proof of
Lemma~2.1\textup{(2)}, pp.~20--21]{FedorovDual}.
This comparison determines the second Chern character of $TY$,
which we can also bound using the Einstein metric.  See also
Fedorov's argument over $\CC$ \cite[pp.~82--83]{FedorovDual}.

Let $q:\mathcal C\to Z$ be the second projection factored through
the normalization $Z$ of $Y^\vee$.  By projective biduality the
general fiber is a linear $(e-1)$-plane in $\PP^{n+e}$.  The
resulting rational map from $Z$ to the Grassmannian of these
planes is defined on a smooth open set $U$ whose complement
has codimension at least two, by normality and properness of
the Grassmannian.  Let $G$ be the rank-$e$ subbundle on $U$
whose fibers are the corresponding vector spaces.  Then
$q^{-1}(U)=\PP_U(G^*)$, with relative hyperplane class $A$.
Indeed, $(p,q)$ is a closed immersion by the graph construction
and base change from $Y^\vee$ to $Z$.  The two reduced irreducible
subvarieties of $\PP^{n+e}\times U$ agree over a dense open set.

Cut $Z$ by general very ample divisors to obtain a smooth curve
$\Gamma$ contained in $U$.  We compute $\operatorname{ch}(T\mathcal C)$ on
$q^{-1}(\Gamma)$ using each relative Euler sequence.  Omitting
pullbacks and cancelling the trivial summands gives
\[
 \operatorname{ch}(TY)+\exp(J)\operatorname{ch}(E^*)
 =\operatorname{ch}(TU)+\exp(A)\operatorname{ch}(G).
\]
Since the normalization is finite, $J$ comes from a class of
positive degree on $\Gamma$.  In particular $J^2=0$ here.
Write $h=c_1(H)$.  The normal sequence with $N_{Y/\PP^{n+e}}=E(1)$ gives
\[
 \operatorname{ch}_2(TY)+\operatorname{ch}_2(E)
 =\left(\frac{n+1}{2}-k\right)h^2=\frac e2 h^2.
\]
Thus in degree four the terms in $A^2$ cancel, leaving
$-kAJ=A\,c_1(G)$.  The projective bundle formula gives
$c_1(G)=-kJ$ on the curve.

Since $n-e\ge6$, the Barth--Larsen theorem
\cite[Theorem~2.1]{Park2026} gives
$\operatorname{ch}_2(E)=t h^2$ and
$\operatorname{ch}_3(TY)-\operatorname{ch}_3(E)=u h^3$.
The degree-six comparison now reads
\[
 uA^3+tA^2J=\frac e6 A^3-\frac k2 A^2J.
\]
Since $A^3$ and $A^2J$ are independent by the projective bundle
formula, $t=-k/2$.  Hence $\operatorname{ch}_2(TY)=(e+k)h^2/2
=i h^2/2$.

Since the K\"ahler class is a positive multiple of $h$, the
Chen--Ogiue inequality \cite[Theorem~4.4.16, p.~108]{KobayashiBundles} gives
\[
 0\ge\int_Y\bigl(2(n+1)\operatorname{ch}_2(TY)-c_1(TY)^2\bigr)h^{n-2}
    =ik\int_Y h^n>0,
\]
a contradiction since $i=n+1-k>0$ and $2k=n+1-e>0$.
\end{proof}

For $e\ge4$ and $n\ge3e-3$, the bound and its equality cases
exclude every span of codimension between two and $e$.  In the remaining spans \Cref{thm:main}
gives the linear space and the standard quadric.

\subsection*{A second proof of the inequality}

Suppose $t=n+1-2k>e$.  Then $n>2k$, so lines exist as above.
On a line $L\subset Y$ the rank-$e$ bundle $E|_L$ has degree
$k<e$, so one of its line summands has nonpositive degree.
Thus $E$ is not ample.  We obtain a contradiction by adapting the
first part of the proof of \cite[Lemma~1.3]{FedorovDegree} beyond
the degree range of that lemma.

The Euler and normal sequences make $E$ a quotient of a trivial
bundle, so $J$ is nef.  On $\mathcal C$ the class $A+J$ is ample and the projective
bundle formula gives
\[
                      -K_{\mathcal C}=tA+eJ.
\]
Thus $\mathcal C$
is Fano.  Since $J$ is not ample, it vanishes on an extremal
ray.  A rational curve of minimal anticanonical degree in this ray
has degree at least $t$, since its $A$-degree is positive.
By \cite[Lemma~1.2]{FedorovDegree} there is a subvariety of
dimension at least $t-1$ all of whose curves lie in this ray.
The second projection contracts it to a point.  Its image under
the first projection therefore has the same dimension and lies
in the contact locus of a single hyperplane.  Zak's theorem on
tangencies bounds this dimension by $e-1$
\cite[Theorem~2.1]{MMT2011}, a contradiction.

\subsection*{The range predicted by Hartshorne}

For $n>2e$ the proof of \Cref{thm:line-bound} always gives
$a\ge n-e$.  Marchesi, Massarenti and Tafazolian conjecture that
a smooth nondegenerate variety covered by such a family of lines
satisfies $n\le2e$ \cite[Conjecture~3.5]{MMT2011}.  This would
give the metric conclusion of Hartshorne's conjecture throughout
the remaining range $2e<n\le3e-4$.  The first case left by this
bound is $e=5$, $n=11$, where \Cref{thm:line-bound} forces $k=4$.

For $n>2e$, Fedorov's result that $Y^\vee$ is a hypersurface
\cite[Theorem~A\textup{(2)}]{FedorovDual} also rules out equality
$n=2k+e-1$, since equality gives $\dim Y^\vee=n$.
His complete intersection theorem for smooth nondegenerate Fano
varieties over $\CC$ applies when $n\ge\max\{10^5,4.1e\}$
\cite[Theorem~A]{FedorovHartshorne}.  This range is disjoint
from $2e<n\le3e-4$.

\section{Classification in small degree}\label{sec:degree}

On a compact source we can measure degree before taking the power
that gives the immersion.  By Hulin's theorem the Einstein constant is positive.  In the
notation of \Cref{prop:polarization-decomposition,lem:common-root}, put
\[
 H=qB,\qquad -K_Y=pB,\qquad \gcd(p,q)=1,\qquad
 D=B^n,\qquad \kappa=n+1-p.
\]
The bundle $B$ is very ample.  It need not be primitive in
$\Pic(Y)$, and $\kappa$ need not be the Gauss factor $k$ of the
given immersion.  For example, the degree-$q$ Veronese of $\PP^n$
with $\gcd(q,n+1)=1$ has $D=1$ and image degree $q^n$.

\begin{theorem}\label{thm:root-degree}
Let $(Y^n,g)$, $n\ge2$, be compact, connected and K\"ahler--Einstein
with a holomorphic isometric immersion into projective space.
If $D\le n+3$, then $(Y,g)$ is homogeneous.  The possibilities
for $(Y,B)$, with their standard polarizations, are
\[
\renewcommand{\arraystretch}{1.15}
\begin{array}{@{}lcc@{}}
 Y & n & D\\ \hline
 \PP^n,\ Q^n & \ge2 & 1,\ 2\\
 \Gr(2,5)&6&5\\
 (\PP^1)^3,\ \operatorname{Fl}(1,2;3)&3&6\\
 \PP^2\times\PP^2&4&6\\
 \operatorname{OGr}_{+}(5,10)&10&12
\end{array}
\]
In its span the immersion is given by the complete system $|qB|$
with its invariant metric, up to an automorphism of $Y$ and a
projective-unitary transformation.
\end{theorem}

\subsection{Secants and curve sections}

Use the minimal support $U$ of the common root $S$ to embed $Y$
in $\PP(U^*)=\PP^{n+c}$.  We first give a condition under which
this embedding induces the Einstein metric $g/q$.

\Needspace{3\baselineskip}
\begin{lemma}\label{lem:root-secants}
If $\Sec(Y)=\PP(U^*)$, the coefficient form of $S$ on $U^*$ is
positive definite.  In particular this holds if $n\ge2c-3$.
In suitable coordinates the support embedding then has Gauss
factor $\kappa$.
\end{lemma}

\begin{proof}
The original map is an embedding by
\Cref{prop:polarization-decomposition}, so its projective kernel
$F$ satisfies strict Cauchy--Schwarz at distinct points.  Taking
$q$th roots in $F=aS^q$ gives
\[
          |S(x,\bar y)|^2<S(x,\bar x)S(y,\bar y)\qquad(x\ne y).
\]
Thus the form is positive definite on the span of any two distinct
evaluation lines.  The union of secant lines is constructible and
dense in the secant variety, hence dense also in the usual topology.
If the secants fill the ambient space, the form is therefore
nonnegative everywhere.  It is nondegenerate by minimality of $U$.
For $n\ge2c-3$ the assertion about secants follows from Zak's
projection theorem \cite{Zak1983}, as recalled in
\cite[Section~2.1]{Park2026}.  Finally $g_S=g/q$ has Einstein
constant $q\lambda=2p$.
\end{proof}

The genus of a curve section relates $c$ to the degree $D$.  The
following consequence of Castelnuovo's bound will also be useful
without any upper bound on $D$.  Compare the proof of
\cite[Lemma~1.1]{FedorovDegree}.

\begin{lemma}\label{lem:root-genus}
If $c\ge1$ and $\kappa\ge3$, then $D\ge c(\kappa-1)+2$.
\end{lemma}

\begin{proof}
A general curve section $C\subset\PP^{c+1}$ is smooth, irreducible
and nondegenerate.  Adjunction gives $K_C=(\kappa-2)B|_C$, so
$2g_C-2=(\kappa-2)D$.  Write $D-1=mc+\epsilon$ with
$0\le\epsilon<c$.  Castelnuovo's bound gives
\[
              2g_C\le cm(m-1)+2m\epsilon
                     =m(D-1-c+\epsilon).
\]
If $D-1\le c(\kappa-1)$, then either $m\le\kappa-2$ or
$m=\kappa-1$ and $\epsilon=0$.  In both cases the right side is
at most $(\kappa-2)(D-1)$, contradicting adjunction.
\end{proof}

For $\kappa=3$ the curve section is canonically polarized.
We record the section count also for use in codimension four.

\begin{lemma}\label{lem:mukai-count}
Let $Y^n$ be smooth, connected and projective, $n\ge3$, with $B$ very ample and $-K_Y=(n-2)B$.  Then
\[
                   h^0(Y,B)=n+B^n/2.
\]
If a subsystem of $|B|$ embeds $Y$ with span $\PP^{n+c}$ and
$n\ge2c-1$, then $B^n=2c+2$.  The same holds for $(n,c)=(6,4)$.
\end{lemma}

\begin{proof}
In the flag of smooth sections used in \Cref{lem:section-count},
the curve now has $B|_C=K_C$, so $h^0(C,B|_C)=1+B^n/2$.
Every section of dimension at least two has irregularity zero by
weak Lefschetz, since $Y$ is Fano.  The hyperplane sequences thus
add $n-1$ sections.  For $n\ge2c-1$ the embedding in its span
is linearly normal by Zak's theorem.  For $(n,c)=(6,4)$ failure of linear normality would give an isomorphic projection of a six-dimensional Severi variety, and there is none
\cite[Theorems~2.2 and~2.3]{Park2026}.  In either stated range
$h^0(Y,B)=n+c+1$.
\end{proof}

\subsection{The compact classification}

\begin{proof}[Proof of \Cref{thm:root-degree}]
For surfaces our classification \cite[Theorem~1.1]{CaibarLoiSurfaces}
gives $\PP^2$ or $Q^2$.  Since $B$ divides $-K_Y$, it is either
the standard hyperplane class or three times that class on $\PP^2$,
and either the standard class or twice that class on $Q^2$.
The nonprimitive choices have degrees nine and eight, respectively.

Assume $n\ge3$.  If $c=0$ the support image is projective space
with its hyperplane class.  If $\kappa\le1$, then $p\ge n$ divides
the Fano index.  By \Cref{thm:KO} it equals the index and we obtain
the first row of the table.

Suppose $\kappa=2$.  Then $(Y,B)$ is a del Pezzo manifold and
\Cref{lem:section-count} gives $n+c+1\le n+D-1$.  For $D\le5$
we have $c\le3$, so \Cref{lem:root-secants} makes $g/q$
projectively induced.  In \Cref{thm:main} the only model of Gauss
factor two is $\Gr(2,5)$.  For $D\ge6$,
\Cref{thm:fujita-high-degree} gives precisely the three degree-six
models in the table, since the cases of degrees seven and eight
have dimension three and violate $D\le n+3$.

It remains to consider $\kappa\ge3$ and $c\ge1$.
By \Cref{lem:root-genus},
\[
               n\ge D-3\ge c(\kappa-1)-1\ge2c-1.
\]
Thus \Cref{lem:root-secants} again gives a projectively induced
metric with Gauss factor $\kappa$.  Codimension one is impossible
by \Cref{thm:main}, and \Cref{thm:ambient-bounds} gives
$\kappa<c$, hence $c\ge4$.  If $\kappa\ge4$, we would have
$n\ge3c-1$, contrary to \Cref{thm:line-bound}.

For $\kappa=3$ the line bound gives
\[
                  2c-1\le n\le 2\kappa+c-1=c+5.
\]
Thus $4\le c\le6$.  Since $n\ge c+2$, Barth--Larsen gives
$\Pic(Y)=\mathbb Z B$ \cite[Theorem~2.1]{Park2026}.
By \Cref{lem:mukai-count} we have $D=2c+2$, so the genus is $c+2$.
For genera six, seven and eight the smooth Mukai models have
dimension at most six, ten and eight, respectively
\cite[Theorem~1.1 and Table~(1.1), pp.~112--113]{BKM2026}
(see also \cite[Proposition~2.8(2)]{Park2026}).
Only genus seven is compatible with $n\ge2c-1$.  This leaves the
spinor tenfold and its smooth hyperplane section.  The latter
has nonreductive connected automorphism group
\cite[Proposition~2.8]{Manivel2019}, so Matsushima's theorem
\cite{Matsushima1957} excludes it.

Finally, write each model as $G/P$ with $G$ semisimple and
simply connected.  As in the proof of
\Cref{cor:homogeneous-complete}, $qB$ is $G$-linearized.
A compact real form of $G$ acts transitively.  Averaging a Hermitian inner product on
$H^0(Y,qB)$ over this group gives an invariant Fubini--Study
metric from $|qB|$.  Its Ricci form differs from $2p/q$ times
its K\"ahler form by an exact invariant form.  Averaging a global
$\partial\bar\partial$-potential for the difference makes the
potential constant, so the metric is Einstein.  Bando--Mabuchi uniqueness
\cite[Theorem~A(ii)]{BandoMabuchi1987} identifies the two metrics
after an automorphism, and \Cref{thm:calabi} identifies the full
immersions.
\end{proof}

\subsection{The degree of a local image}

The first step for a germ is to show that its Zariski closure
cannot have dimension larger than the source.  The Veronese
comparison from \Cref{lem:gauss-extension} controls the denominator
of the Gauss factor even on a singular closure.

\begin{lemma}\label{lem:degree-continuation}
Under the hypotheses of \Cref{thm:small-degree}, if $n\ge2$ then
$\lambda>0$ and $Z$ is the compact continuation of the image.
\end{lemma}

\begin{proof}
Work in the span $\PP^N$ and put $x=n+1$, $t=\dim Z$ and $j=N-t$.
Suppose $\lambda\le0$ and write $k=a/b\ge x$ in lowest terms.
Here $k$ is rational by \Cref{thm:hulin-package}.
If $t=n$, \Cref{lem:gauss-extension} makes $Z$ a smooth compact
Einstein submanifold, contrary to Hulin's theorem \cite{Hulin2000}.
Thus $t\ge x$.

Let $W=\gamma(Z)$ in Pl\"ucker space, with its reduced structure.
In the proof of \Cref{lem:gauss-extension} we saw that
$\nu_a(Z)$ and $\nu_b(W)$ are projectively equivalent in their spans.
In particular $\dim W=t$ and
\[
                         a^t\deg Z=b^t\deg W.
\]
Indeed, the Hilbert function of a Veronese image satisfies
$h_{\nu_s(V)}(m)=h_V(sm)$, since every monomial of degree $sm$
is a product of $m$ monomials of degree $s$.  Comparing leading
coefficients gives the formula even for singular $Z$.
Hence $b^t\mid\deg Z$.  Since $2^t\ge2^x>x+2\ge\deg Z$, we have $b=1$.

A general zero-dimensional linear section of $Z$ spans $\PP^j$,
as in the proof of \eqref{eq:hilbert-lower}.  Thus $j\le\deg Z-1\le x+1$.
Multiplication by a nonzero linear form gives $h_Z(x)\le h_Z(k)$.
By \eqref{eq:hilbert-lower} in dimension $t$ and \Cref{prop:gv}
in dimension $n$,
\[
  1+\frac{jx}{t+x}
     \le\frac{h_Z(x)}{\binom{t+x}{x}}
     \le\frac{\binom{t+j+1}{x}}{\binom{t+x}{x}}.
\]
The last expression is convex in the integer $j$ by Pascal's identity.
It is strictly smaller than the first at $j=0$, and at $j=x+1$
the first minus the last is
\[
 \frac{x(x-1)(t^2-x-2)}{(t+x)(t+1)(t+2)}>0
 \qquad(t\ge x\ge3).
\]
This contradicts the displayed inequalities throughout the interval.

Thus $\lambda>0$.  By \Cref{lem:positive-continuation} the image
is open in a connected compact submanifold of $\PP^N$.
This submanifold is algebraic by Chow's theorem, so it is $Z$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:small-degree}]
For curves the argument of \cref{sec:completion} gives the rational
normal curves of degrees one through four.  For $n\ge2$ apply
\Cref{lem:degree-continuation} and put $Y=Z$.  If $n\ge3$, then
$q^nD\le n+3<2^n$, so $q=1$ and \Cref{thm:root-degree} gives the
list.  For $n=2$, the two possible values $D=1,2$ allow $q=1,2$
in the first case and only $q=1$ in the second.  This adds the
quadratic Veronese surface.  Completeness gives a covering of the
simply connected model as in \cref{sec:completion}.
\end{proof}

\section{Reflections and codimension four}
\label{sec:codimension-four}

The spinor tenfold in \Cref{thm:small-degree} has Gauss factor
three.  In codimension four the same factor leads, in dimension
six, to a double cover.  Its covering involution acts as a
reflection on the space of sections.  We first explain why the
Einstein equation prevents this.

\subsection{A reflection obstruction}

A unitary reflection fixes a hyperplane pointwise and acts by a
scalar $\zeta\ne1$ on its orthogonal line.  The standard quadric
is preserved by coordinate reflections and has Gauss factor one.

\begin{lemma}\label{lem:reflection}
Let $Y\subset\PP(V)$ be a smooth compact connected linearly full
submanifold of positive dimension with induced K\"ahler--Einstein
metric.  If $k>1$, no unitary reflection of $V$ preserves $Y$.
\end{lemma}

\begin{proof}
Hulin's compact positivity theorem gives $\lambda>0$, so
\Cref{lem:common-root} applies.  For a unit lift $v$ of a point of $Y$, write $\widehat T_vY$
for the tangent space of the affine cone and let $P_v$ be a unit
Pl\"ucker vector of this space.  Taking absolute values in
\eqref{eq:common-power} and dividing by the diagonal norms gives
\begin{equation}\label{eq:reflection-pairing}
             |\langle P_v,P_w\rangle|
               =|\langle v,w\rangle|^k .
\end{equation}
Indeed, the two exponents in \eqref{eq:common-power} have ratio
$d/q=k$.

Suppose a reflection $A$ preserves $Y$ and let $u$ be a unit vector
on its exceptional line.  If $[u]\in Y$, the differential of $A$
there acts by $\zeta^{-1}$ on both tangent and normal spaces.
Equivariance of the second fundamental form would force it to
vanish, since its two tangent arguments contribute $\zeta^{-2}$.
The Gauss map would then have zero differential at $[u]$, contrary
to $\Gamma^*g_{\FS}=kg$.

Choose $[v]\in Y$ maximizing $|\langle v,u\rangle|^2$ for unit
lifts.  By fullness and the preceding paragraph the maximum lies
strictly between zero and one.  Differentiating in each complex
tangent direction gives
\[
             W=\widehat T_vY\cap v^\perp\subset u^\perp .
\]
Hence $A$ fixes $W$ pointwise.  Set $w=Av$.  The two affine
tangent spaces are $\CC v\oplus W$ and $\CC w\oplus W$.  Using
the same orthonormal basis of $W$ in both wedges reduces
\eqref{eq:reflection-pairing} to
\[
                |\langle v,w\rangle|=|\langle v,w\rangle|^k.
\]
The points are distinct, so $v\perp w$.

In the affine chart at $[v]$ write a local lift as a graph over $W$,
\[
 s(z)=v+z+f(z)w+r(z),\qquad
 r(z)\perp\operatorname{span}\{v,w,W\}.
\]
Tangency gives $\ell=\operatorname{ord}_0 f\ge2$, and fullness
makes $\ell$ finite since $f=\langle s(z),w\rangle$.
Pair $s\wedge\partial_1s\wedge\cdots\wedge\partial_ns$ with $w$
wedged with the chosen basis of $W$.  In these coordinates the
pairing is the determinant
\[
 \det\begin{pmatrix} f & \partial_1 f & \cdots & \partial_n f\\
                     z & \multicolumn{3}{c}{I_n}
      \end{pmatrix}
        = f-\sum_j z_j\partial_j f .
\]
Its leading term is $(1-\ell)f_\ell$, where $f_\ell$ is the first
nonzero homogeneous part of $f$.  Take $z=ta$ with $f_\ell(a)\ne0$.
As $t\to0$, the normalizing factors in \eqref{eq:reflection-pairing} tend to
positive constants.  After division by $|t|^\ell$ the left side
therefore tends to a positive limit, whereas the right side is
$O(|t|^{(k-1)\ell})$ and tends to zero since $k>1$.
\end{proof}

\subsection{Special Gushel--Mukai varieties}

A smooth special Gushel--Mukai variety of dimension $3\le n\le6$
is a double cover $\pi:Y\to Z$ of a smooth quintic del Pezzo
$n$-fold $Z$ with fundamental class $L$, branched along a smooth
member of $|2L|$.  Its fundamental class $H_0=\pi^*L$ satisfies
\[
             -K_Y=(n-2)H_0,\qquad H_0^n=10.
\]
In the cone description the quadric misses the vertex.  Completing
the square gives $y^2=f(x)$, where $x$ are the coordinates on $Z$.
Every smooth Gushel--Mukai sixfold is special, with
$Z=\Gr(2,5)$ \cite[Proposition~2.22 and Section~2.5]{DK2018}.

\Needspace{3\baselineskip}
\begin{proposition}\label{prop:special-gm}
For a smooth special Gushel--Mukai variety of dimension $4\le n\le6$
there is no projective immersion inducing a K\"ahler--Einstein
metric with hyperplane bundle $mH_0$ if $\gcd(m,n-2)=1$.
\end{proposition}

\begin{proof}
Suppose there is such an immersion.  By
\Cref{lem:compact-group-normalization} we may arrange that the
covering involution is isometric.  This change preserves $H_0$,
since the Picard group is torsion-free and $-K_Y=(n-2)H_0$.
Coprimality gives $B=H_0$ in \Cref{lem:common-root}.
The double cover formula gives the eigenspace decomposition
\[
           H^0(Y,H_0)=H^0(Z,L)\oplus\CC y ,
\]
with the involution acting by $+1$ and $-1$, respectively.  By
\Cref{lem:section-count} the first summand has dimension $n+4$.
Thus the support embedding of the root $S$ has codimension $c\le4$.

For $n\ge5$ its secants fill the span by \Cref{lem:root-secants}.
For $n=4$ we still have $n\ge2c-4$, and the only possible
exception in Zak's theorem is the Segre fourfold of degree six
\cite[Theorem~2.3]{Park2026}.  Our degree is ten.  Thus in every
case $S$ has positive definite coefficient form on the dual of its
minimal support $U$.

The covering involution acts on $H_0=\pi^*L$ and preserves
$g_S=g/m$, hence preserves $S$ by \Cref{lem:kernel-uniqueness}.
It therefore preserves $U$ and acts unitarily on $U^*$.  The
embedding by $U$ separates the two points of an unbranched fiber,
so $U$ cannot be contained in the invariant summand.  It must
contain $\CC y$.  The action on $U^*$ is consequently a reflection,
whereas the Gauss factor of this embedding is
$n+1-(n-2)=3$.  This contradicts \Cref{lem:reflection}.
\end{proof}

This excludes odd $m$ in dimensions four and six, and $3\nmid m$
in dimension five.  For a sixfold and even $m$ the common root
lies on $2H_0$ or $4H_0$, and the argument no longer gives a
reflection.  For special threefolds the branch divisor is
anticanonical on the base.  We will exclude every polarization
in \Cref{cor:cyclic-cover-index-range}.

\subsection{The reduction}

For a full immersion in $\PP^{n+4}$ with $n\ge4$, integrality
leaves two possible indices once projective space and the quadric
are excluded.  The larger index leads to the Segre fourfold.
For the smaller one the preceding obstruction gives a bound on
the dimension.

\begin{proposition}
\label{prop:codimension-four-reduction}
Let $n\ge4$ and let
\[
 \varphi:(X^n,g)\longrightarrow(\PP^{n+4},g_{\FS})
\]
be a linearly full holomorphic isometric immersion from a connected
K\"ahler--Einstein manifold.  Its image is open in a compact connected
projective submanifold $Y\subset\PP^{n+4}$.  The hyperplane bundle
$H=\OO_Y(1)$ is primitive, and exactly one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $n=4$ and a projective-unitary transformation takes $Y$ to
the standard Segre embedding of $(\PP^2\times\PP^2,\OO(1,1))$ in $\PP^8$.
\item $n=4$ or $5$, and $-K_Y=(n-2)H$.  In this case $Y$ has
Fano coindex three and Gauss factor $k=3$.
\end{enumerate}
\end{proposition}

\begin{proof}
By \Cref{thm:strict}, the compact continuation exists and
$\lambda/2\ge n-2$.  Write $-K_Y=rA$ and $H=sA$ with $A$ primitive.
The argument of \Cref{prop:coindex-low} still excludes $\PP^n$ and
$Q^n$.  Indeed, at $s=1$ their spans have dimensions $n$ and $n+1$,
and at $s\ge2$ both dimensions are at least
$\binom{n+2}{2}-1>n+4$ for $n\ge4$.  Hence $r\le n-1$, so
\[
 1\le s\le\frac{r}{n-2}\le\frac{n-1}{n-2}<2.
\]
Thus $H=A$ and $r\in\{n-2,n-1\}$.

If $r=n-1$, linear fullness and \Cref{lem:section-count} give
\[
 n+5\le h^0(Y,H)=n+H^n-1.
\]
Thus $H^n\ge6$.  Since $n\ge4$, the only possibility in
\Cref{thm:fujita-high-degree} is $n=4$ and
$(Y,H)\simeq(\PP^2\times\PP^2,\OO(1,1))$.
Its complete system has nine sections and its standard product metric
is K\"ahler--Einstein.  Bando--Mabuchi uniqueness followed by Calabi
rigidity identifies the given embedding with the standard Segre image,
up to a projective-unitary transformation.

Suppose $r=n-2$, so $k=3$.  If $n\ge6$, Barth--Larsen gives
$\Pic(Y)=\mathbb Z H$ \cite[Theorem~2.1]{Park2026}, and
\Cref{lem:mukai-count} gives $H^n=10$.  Thus $Y$ has genus six.
By Bayer--Kuznetsov--Macr\`i \cite[Theorem~1.1(b), pp.~112--113]{BKM2026}
the smooth model has dimension at most six and in dimension
six is a quadric section of the cone over $\Gr(2,5)$ missing
the vertex.  It is therefore special, contradicting
\Cref{prop:special-gm} with $m=1$.
\end{proof}

In dimensions four and five the remaining coindex-three case
allows subsystems of the fundamental linear system.  We impose
no restriction on the Picard rank.

\subsection{Surfaces and threefolds}

For surfaces we saw after \Cref{thm:ambient-bounds} that no full
example occurs in $\PP^6$.  For threefolds, compact continuation
still holds in $\PP^7$ and $\PP^8$.  Lee's classification of the
polarizations replaces the integrality argument in this case.

\begin{corollary}\label{cor:threefold-spans}
Let $X$ be a connected K\"ahler--Einstein threefold with a linearly
full holomorphic isometric immersion into $\PP^N$, where $N=7$
or $8$.  Then $N=7$ and, up to projective-unitary congruence, the
image is a connected open subset of the Segre threefold
$(\PP^1)^3$ or the incidence flag $\operatorname{Fl}(1,2;3)$
in its $\OO(1,1)$ embedding.
\end{corollary}

\begin{proof}
By \Cref{thm:ambient-bounds} the image is open in a compact
K\"ahler--Einstein threefold $Y$ with the same span.
Lee \cite[Corollary~1.5]{Lee2026} identifies $Y$ with a rational
homogeneous variety and writes $H=\OO_Y(1)=mL_0$, where $L_0$
is very ample and $m$ is a positive integer.
By \Cref{cor:homogeneous-complete}
the embedding uses the complete system $|H|$.  Applying
\eqref{eq:hilbert-lower} to the embedding by $|L_0|$ gives
\[
             9\ge N+1=h^0(Y,mL_0)\ge\binom{m+3}{3}.
\]
Hence $m=1$.  The only pair on Lee's list with $L_0^3>6$ is
$(\PP^1\times\PP^2,\OO(2,3))$, and this bundle has $30$ sections.
Thus $H^3\le6$, and \Cref{thm:small-degree} gives the assertion.
\end{proof}

\part*{Part II. Anticanonical obstructions}

\section{The anticanonical kernel and its support}
\label{sec:further}

We now drop the codimension bound and assume that the source $Y$
is compact and connected.  Hulin's compact positivity theorem
\cite{Hulin2000}, in the immersion formulation of
\cite[Theorem~4.2, p.~52]{LoiZedda2018}, gives $\lambda>0$ for
any projectively induced K\"ahler--Einstein metric on $Y$.
Our first aim is to eliminate
the polarization.  This requires only
\Cref{prop:polarization-decomposition,lem:common-root}.

The resulting kernel gives two ways to test a variety.
When its support is small, the signature of its coefficient
form restricts the geometry of the anticanonical embedding.
When a finite group acts on $Y$, we can instead restrict the
kernel and its derivatives to a component of the fixed locus.
This second argument works even when the support is large.

\medskip
\noindent\begin{minipage}{\linewidth}
\small
The table summarizes exclusions for smooth varieties.
Here $H_0$ denotes the fundamental class on a special Gushel--Mukai
variety.  For complete intersections $H=\OO_Y(1)$ and $-K_Y=rH$.
The coprime row omits linear spaces and quadrics.
In both cyclic rows $\ell\ge2$, $d\ge1$ and the branch divisor
is a smooth member of $|\ell dL|$ on a smooth connected Fano base
$Z$ with $-K_Z=r_ZL$, $L$ ample.  On $\PP^n$ take $L=\OO(1)$.
In the coordinate powers row all degrees are at least two, a single
quadric is excepted, and each of $n-1$ coordinates occurs only
through a power of order at least two.

\medskip
\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
Variety & Polarizations excluded & Result\\ \hline
$V_5$ & All & \Cref{cor:V5-all-polarizations}\\
Special Gushel--Mukai, $4\le n\le6$ & $mH_0$, $\gcd(m,n-2)=1$ & \Cref{prop:special-gm}\\
Special Gushel--Mukai threefolds & All & \Cref{cor:cyclic-cover-index-range}\\
Complete intersections, $r=1$, $n\ge2$ & All & \Cref{thm:index-one-ci-all-polarizations}\\
Fano complete intersections, $n\ge2$ & $mH$, $\gcd(m,r)=1$ & \Cref{cor:ci-coprime-polarization}\\
Cyclic covers, $r_Z\le\ell d$, $n\ge2$ & All & \Cref{cor:cyclic-cover-index-range}\\
Cyclic covers of $\PP^n$, $\ell d\ge\max(3,n)$ & All & \Cref{cor:projective-cyclic-covers}\\
Two quadrics, $n\ge2$ & All & \Cref{prop:two-quadrics-all-polarizations}\\
Coordinate powers, $n\ge2$ & All & \Cref{prop:two-quadrics-all-polarizations}
\end{tabular*}
\end{minipage}
\smallskip

\subsection{The anticanonical kernel}

For a projective polarization $H$ on $Y$, the Pl\"ucker line bundle
of the Gauss map is $K_Y+(n+1)H$.  Dividing the $(n+1)$st power of
the projective kernel by the Gauss kernel thus eliminates $H$.
The common root in \Cref{lem:common-root} shows that the quotient
extends across the zeros of the denominator.  Lee
\cite[Lemma~2.1]{Lee2026} obtains the same kernel up to scale
by polarizing the reciprocal of the metric determinant.
The diagonal of the kernel and the metric it induces are positive.
We make no positivity assumption on its coefficient form.

\begin{lemma}\label{lem:anticanonical-kernel}
Let $(Y^n,g)$ be compact, connected and K\"ahler--Einstein with
$\lambda>0$, and let $\varphi:Y\to\PP^N$ be a holomorphic isometric immersion.
There is a Hermitian section
\[
 R\in H^0\bigl(Y\times\bar Y,(-K_Y)\boxtimes\overline{-K_Y}\bigr)
\]
with positive diagonal whose logarithm induces the K\"ahler metric
\[
 g_R=\frac\lambda2 g,\qquad \Ric(g_R)=2g_R.
\]
The metric $g_R$ determines $R$ up to a positive constant.
Its minimal support defines an embedding.  In particular, $-K_Y$ is
very ample.  Moreover,
\[
 |R(x,\bar y)|^2<R(x,\bar x)R(y,\bar y)\qquad(x\ne y).
\]
\end{lemma}

\begin{proof}
Write $\lambda/2=p/q$ in lowest terms and
$H=\varphi^*\OO_{\PP^N}(1)=qB$, $-K_Y=pB$ as in
\Cref{prop:polarization-decomposition}.  By \Cref{lem:common-root},
the projective kernel $F$ and the Gauss kernel $G$ have the form
\[
 F=aS^q,\qquad G=bS^d,\qquad d=(n+1)q-p\ge0,
\]
where $a,b>0$ and $S$ is a Hermitian kernel on $B$ with positive
diagonal.  Hence
\[
 R=\frac{F^{n+1}}G=\frac{a^{n+1}}b S^p.
\]
The last expression defines a Hermitian kernel on $pB=-K_Y$ even
where $G$ vanishes.  Its diagonal is positive, and
\eqref{eq:common-power} gives
\[
 R^q=c^{-1}F^p,\qquad c=b^q/a^d.
\]
Taking logarithmic curvatures gives $g_R=(p/q)g$, and hence
$\Ric(g_R)=2g_R$.  Uniqueness up to scale follows from
\Cref{lem:kernel-uniqueness}.  In particular, projective realizations
of different positive multiples of the same metric give proportional
kernels, since rescaling $g$ divides $\lambda$ by the same factor.

By \Cref{prop:polarization-decomposition}, $\varphi$ is an embedding.
Thus the lifts of distinct points are nonproportional, so $F$ satisfies
strict Cauchy--Schwarz off the diagonal.  The identity $R^q=c^{-1}F^p$
gives the same inequality for $R$.  Hence the evaluation vectors of
its minimal support separate points.  The support map is an immersion
since $g_R$ is positive, so compactness makes it an embedding.
\end{proof}

\subsection{The signed Gram kernel}\label{subsec:signed-gram}

The Einstein equation expresses a power of $R$ as a Gram determinant.
We give the construction for any Hermitian kernel, since we will
also use it on fixed divisors.

Let $K$ be a Hermitian kernel on a line bundle $L$ over a compact
complex manifold $Z$ of dimension $m$.  In a basis of its minimal
support let $v$ be the local column of section values and $A$ the
coefficient form on the dual space.  Pair the vectors
\[
 v\wedge\partial_1v\wedge\cdots\wedge\partial_mv
\]
at two points by the form $\bigwedge^{m+1}A$.  We denote the
resulting \emph{signed Gram kernel} by $W_K$.

\begin{lemma}[Signed Gram identity]\label{lem:signed-gram}
If $K$ has positive diagonal and its minimal support has dimension
$u$, then $W_K$ is a kernel on $K_Z+(m+1)L$ of rank at most
$\binom{u}{m+1}$.  In the corresponding local frames,
\[
 W_K=\det\begin{pmatrix}
 K & (K_{\bar j})\\
 (K_i) & (K_{i\bar j})
 \end{pmatrix}
 =K^{m+1}\det g_K,
\]
where $g_K$ off the diagonal is the matrix of mixed logarithmic
derivatives in $x,\bar y$ wherever $K(x,\bar y)\ne0$.  If $g_K>0$ on $Z$, then
$W_K$ has positive diagonal and
\[
 g_{W_K}=(m+1)g_K-\tfrac12\Ric(g_K).
\]
\end{lemma}

\begin{proof}
As in \Cref{lem:common-root}, the wedge transforms by a Jacobian
determinant and the $(m+1)$st power of the frame factor.  This
gives the stated bundle, and the dimension of the exterior power
gives the rank bound.  The pairing of the wedges is the displayed
determinant of pairings.  In particular, we obtain the same kernel
if we use a larger space of sections with a degenerate coefficient
form.  The Schur complement of the entry $K$ has entries
\[
 K_{i\bar j}-\frac{K_i K_{\bar j}}K
 =K\,\partial_i\partial_{\bar j}\log K.
\]
This proves the identity.  When $g_K>0$, logarithmic
differentiation on the diagonal gives the curvature formula.
\end{proof}

For any Hermitian kernel $R$ on $-K_Y$ with positive diagonal,
$g_R>0$ and $\Ric(g_R)=2g_R$, both $W_R$ and $R^n$ are kernels
on $-nK_Y$.  By \Cref{lem:signed-gram},
\[
 g_{W_R}=(n+1)g_R-\tfrac12\Ric(g_R)=ng_R=g_{R^n}.
\]
By \Cref{lem:kernel-uniqueness},
\begin{equation}\label{eq:signed-gram-power}
 W_R=cR^n,\qquad c>0.
\end{equation}

\subsection{Anticanonical section counts}
\label{subsec:section-counts}

We use \eqref{eq:signed-gram-power} to bound the dimension of the
anticanonical system.  The applications in the following sections
are independent of these bounds.

We extend the rank comparison for del Pezzo surfaces in
\cite[proof of Theorem~1.1, Step~3b]{CaibarLoiSurfaces}.
For a sum of squared norms, the rank of a power of the kernel counts
the independent products of sections.  With coefficients of both
signs, cancellation can lower that rank.  Sylvester's rank inequality
bounds the loss.  The Einstein equation gives an upper bound for
the same rank through the number of components of the wedge.

\Needspace{3\baselineskip}
\begin{lemma}
\label{lem:signed-anticanonical-span}
Let $Y^n$, $n\ge1$, be a compact connected manifold carrying a projectively induced
K\"ahler--Einstein metric, and let $R$ be the anticanonical kernel from
\Cref{lem:anticanonical-kernel}.  Write $U\subset H^0(Y,-K_Y)$ for its
minimal support and $u=\dim U$.  If $h_U(m)$ denotes the homogeneous
coordinate Hilbert function of the image of its support map, then
\begin{equation}\label{eq:signed-anticanonical-span}
 2h_U(n)-\binom{u+n-1}{n}\le\binom u{n+1}.
\end{equation}
\end{lemma}

\begin{proof}
Since $U$ is minimal, the coefficient matrix $A$ of $R$ in a basis
of $U$ is nonsingular.
Let $A_n$ be the coefficient matrix of the image of the $n$th
tensor power of $R$ in $\Sym^nU\otimes\overline{\Sym^nU}$.
Diagonalizing $A$ shows that $A_n$ is nonsingular.  Put $D=\dim\Sym^nU=\binom{u+n-1}{n}$.
The multiplication map
$\mu:\Sym^nU\to H^0(Y,-nK_Y)$ has rank $h_U(n)$.
In coordinates, the coefficient matrix of $R^n$ is $\mu A_n\mu^*$.
Since $\mu A_n$ and $\mu^*$ both have rank $h_U(n)$, Sylvester's
rank inequality gives
\[
 \rank(R^n)\ge2h_U(n)-D.
\]

By \eqref{eq:signed-gram-power}, $\rank(R^n)=\rank W_R\le\binom u{n+1}$.
\end{proof}

The bound \eqref{eq:signed-anticanonical-span} uses only the rank
of the coefficient form.  To bound $\dim U$ from below we return
to \eqref{eq:signed-gram-power} and keep track of the signs.  The secant lines of the support image
give a lower bound on the positive index of the coefficient form.
On a suitable linear section the form is positive definite, so there
is no cancellation in the rank of the restricted kernel.

\begin{proposition}\label{prop:small-anticanonical-system}
Let $Y^n$, $n\ge2$, be compact, connected and K\"ahler--Einstein,
and suppose its metric is projectively induced.  If the minimal
support of its anticanonical kernel has dimension $u$, then
\[
 4h^0(Y,-K_Y)\ge 4u\ge 7n+10.
\]
\end{proposition}

\begin{proof}
Identify $Y$ with its image in $\PP(U^*)=\PP^{u-1}$ and write
$e=u-1-n$.  Let $(a,b)$ be the signature of the nonsingular
coefficient form $A$ of $R$, so $a+b=u$.

If $b=0$, this embedding induces $g_R$ in suitable coordinates,
with Gauss factor $k=n$.  For $e\ge2$, \Cref{thm:endpoint} gives
$e>n$.  For $e\le1$, \eqref{eq:hilbert-lower} and \Cref{prop:gv}
would give $\binom{2n}{n}\le n+2$, impossible for $n\ge2$.
Thus $u\ge2n+2$, which suffices.

Suppose $b>0$.  We will show that
\[
 a\ge\tfrac32 n+2,\qquad u+b\ge 2n+3.
\]
Adding gives the assertion since $a+u+b=2u$.

\smallskip\noindent\textit{The positive index.}
By the strict inequality in \Cref{lem:anticanonical-kernel}, $A$ is
positive definite on the span of any two distinct points of $Y$.
The same holds on every tangent line by the Schur complement
calculation in \Cref{lem:signed-gram}, since $g_R>0$.
These lines fill $\Sec(Y)$, as in the proof of
\Cref{lem:veronese-secant}.  Thus the projectivization of a negative
$b$-plane misses $\Sec(Y)$, so $\dim\Sec(Y)\le a-1$ and projection
from this center embeds $Y$ in $\PP^{a-1}$.  Since $Y$ is smooth
and nondegenerate, Zak's projection theorem gives $3n\le2(a-2)$
\cite[Section~3, Theorem~3 and Remark~2]{Zak1983}
(see also \cite[Section~3, (9)]{Nash2024}).  This proves
the first inequality.

\smallskip\noindent\textit{A positive linear section.}
Suppose $u+b\le2n+2$.  Since $a\ge3n/2+2$ and $b\ge1$,
\[
 e=a+b-1-n\ge n/2+2.
\]
On the other hand $e+b\le n+1$, so $e\le n$ and
$n-b\ge e-1$.  In particular $n\ge4$, $e\ge4$ and
$2n-b\ge n+e-1=u-2$.

Cut $Y$ by a general $\PP^{a-1}$ on which
$A$ is positive definite.  Such planes form a nonempty open set in
the usual topology, so we may impose the usual Bertini conditions.
The section $D$ is smooth, connected and nondegenerate of dimension
$n-b$ and codimension $e$ in this plane, as in the proof of
\eqref{eq:hilbert-lower}.  Since the restricted form is positive
definite, the rank of $R^n$ on $D$ equals $h_D(n)$.  Thus
\[
 h_D(n)\ge\binom{2n-b}{n}+e\binom{2n-b-1}{n-1}
 \ge\left(1+\frac{en}{n+e-1}\right)\binom{u-2}{n}.
\]

For the second inequality we replaced $2n-b$ by $u-2=n+e-1$
in both binomial coefficients and used
$\binom{u-3}{n-1}=\frac{n}{n+e-1}\binom{u-2}{n}$.

By \eqref{eq:signed-gram-power} the restriction of $W_R$ to $D$
is a positive multiple of the restricted kernel $R^n$, hence is
positive semidefinite.  If $T$ restricts the ambient wedge sections
to $D$, the coefficient matrix is $T(\bigwedge^{n+1}A)T^*$.
The adjoint $T^*$ embeds any positive subspace for this matrix
into a positive subspace for $\bigwedge^{n+1}A$.  Thus the rank
is bounded by the positive index of the latter form.
In an orthogonal basis choose
one positive and one negative vector.  Wedging either with the same
$n$ of the remaining $u-2$ vectors gives two basis elements of
opposite signs.  Consequently
\[
 h_D(n)\le\binom u{n+1}-\binom{u-2}{n}.
\]
Combining the bounds and dividing by $\binom{u-2}{n}$ gives
\[
 2+\frac{en}{n+e-1}\le\frac{u(u-1)}{(n+1)e}
 =2+\frac ne+\frac{e-1}{n+1}.
\]
This is impossible, since $e\le n$ and $2n\le4(e-2)\le e(e-2)$ give
\[
 \frac{en}{n+e-1}>\frac e2\ge\frac ne+1>\frac ne+\frac{e-1}{n+1}.\qedhere
\]
\end{proof}

Continue to assume $n\ge2$.
If $u\le2n+1$, the numerator $p$ of $\lambda/2$ must be one.
Since $R$ is proportional to $S^p$, its support lies in the span of the
degree-$p$ products of sections of the support of $S$.  For $p\ge2$,
\Cref{lem:veronese-secant} would give $p=2$ and
$(Y,B)\simeq(\PP^n,\OO(1))$, contrary to $-K_Y=pB$ for $n\ge2$.

Small values of $u$ also bear on the question of Lazarsfeld and
Van de Ven about unbounded secant deficiency
\cite[Section~3]{Nash2024}.  For $u\le2n+1$ the signature
$(a,b)$ above has $b>0$, and the proof gives
\[
 2n+1-\dim\Sec(Y)\ge 2n+2-a\ge4n+5-2u.
\]
In particular, $u\le2n-2$ would give a smooth variety with proper
secant variety and secant deficiency at least nine.  A family with
$2n-u$ unbounded above would give unbounded secant deficiency.

\section{Complete intersections and the quintic del Pezzo threefold}
\label{sec:examples}

\subsection{The hyperplane bundle of a complete intersection}

Suppose an ambient Hermitian form defines a kernel on the hyperplane
bundle.  Positivity of the diagonal and of the induced metric forces
the form to be positive definite on each tangent space to the
punctured affine cone.  For the complete intersections considered
below, these tangent spaces cover the ambient vector space.

\Needspace{3\baselineskip}
\begin{lemma}
\label{lem:ci-tangent-positivity}
Let $X^n\subset\PP^{n+c}$ be a smooth complete intersection of degrees
$d_1,\ldots,d_c\ge2$, with $1\le c\le n$.  Let $A$ be a Hermitian form
on $\CC^{n+c+1}$ such that $A(w,w)>0$ on the nonzero cone over $X$.
If $\log A(w,w)$ induces a positive K\"ahler metric on $X$, then
$A$ is positive definite.
\end{lemma}

\begin{proof}
Fix $0\ne v\in\CC^{n+c+1}$ and let $F_i$ be the homogeneous
defining equations of $X$.  The conditions
\[
  \partial_vF_i(w)=0,\qquad 1\le i\le c,
\]
cut out on $X$ the points $[w]$ at which $v$ is tangent to the
affine cone.  These equations have positive degrees $d_i-1$.
Since $c\le\dim X$, the projective dimension theorem gives a
common zero $[w]\in X$, even if some equations vanish identically.

If $v\in\CC w$, then $A(v,v)>0$ by hypothesis.  Otherwise the
projective tangent vector represented by $v$ at $[w]$ has squared
length
\[
 0<\frac{A(v,v)}{A(w,w)}
 -\frac{|A(v,w)|^2}{A(w,w)^2},
\]
so again $A(v,v)>0$.
\end{proof}

This converts a Hermitian kernel on the hyperplane bundle into a
projective realization, to which the codimension obstruction applies.

\Needspace{3\baselineskip}
\begin{proposition}
\label{prop:ci-fundamental-kernel}
Let $X^n$, $n\ge2$, be a smooth Fano complete intersection with
hyperplane bundle $H=\OO_X(1)$.
Assume that $X$ is neither a linear space nor a quadric.
There is no Hermitian kernel on $H$ with positive diagonal whose
logarithm induces a positive K\"ahler--Einstein metric.
\end{proposition}

\begin{proof}
Remove linear defining equations and write the remaining degrees as
$d_1,\ldots,d_c\ge2$.  Adjunction gives
\[
 -K_X=rH,\qquad
 r=n+c+1-\sum_i d_i>0.
\]
Since $\sum_i d_i\ge2c$, we have $c\le n$.  Suppose such a kernel
exists.  Complete intersections are linearly normal, so the kernel
is represented by a Hermitian form on $\CC^{n+c+1}$.
By \Cref{lem:ci-tangent-positivity}, this form is positive definite.
The metric is consequently induced by a projective-linear transform
of the complete embedding by $H$.
Its Einstein constant is $2r$, and its Gauss factor is
\[
 k=n+1-r=\sum_i(d_i-1)\ge c.
\]
If $c\ge2$, this contradicts \Cref{thm:endpoint}.
If $c=1$, the degree $d_1$ is at least three and $k=d_1-1\ge2$.
Now \Cref{prop:gv} and \eqref{eq:hilbert-lower} give
\[
 n+2\ge h_X(k)\ge\binom{n+k}{n}\ge\binom{n+2}{2}>n+2.\qedhere
\]
\end{proof}

When the hyperplane bundle is anticanonical, this excludes every
projective polarization.

\Needspace{3\baselineskip}
\begin{theorem}\label{thm:index-one-ci-all-polarizations}
Let $X^n$, $n\ge2$, be a smooth complete intersection with
$-K_X=\OO_X(1)$.
Then no K\"ahler--Einstein metric on $X$ admits a holomorphic isometric
immersion into a finite-dimensional complex projective space.
\end{theorem}

\begin{proof}
The anticanonical kernel supplied by \Cref{lem:anticanonical-kernel}
would be a positive-diagonal Hermitian kernel on $H=\OO_X(1)$ inducing
a positive K\"ahler--Einstein metric.  Neither a linear space nor a
quadric of dimension at least two satisfies $-K_X=H$.
Thus \Cref{prop:ci-fundamental-kernel} gives a contradiction.
\end{proof}

More generally, for $-K_X=rH$ and projective polarization $mH$,
the common root in \Cref{lem:common-root} is a kernel on
$\gcd(m,r)H$.  When $m$ and $r$ are coprime we can again apply
\Cref{prop:ci-fundamental-kernel}.

\begin{corollary}\label{cor:ci-coprime-polarization}
Let $X^n$, $n\ge2$, be a smooth Fano complete intersection, neither a
linear space nor a quadric, and write $-K_X=rH$ with
$H=\OO_X(1)$.
If $m\ge1$ is an integer with $\gcd(m,r)=1$, no holomorphic immersion
into finite-dimensional projective space with polarization $mH$
induces a K\"ahler--Einstein metric.
\end{corollary}

\begin{proof}
Suppose $g$ were induced by such an immersion.  Its Einstein ratio
would be $\lambda/2=r/m$ in lowest terms.  Thus
\Cref{lem:common-root} applies with $q=m$ and $B=H$.
It gives a Hermitian kernel on $H$ with
positive diagonal whose logarithm induces the K\"ahler--Einstein
metric $g/m$.
This contradicts \Cref{prop:ci-fundamental-kernel}.
\end{proof}

\subsection{Del Pezzo manifolds of degree five}

On $V_5$ even the case $m=2$ of \Cref{prop:V5-not-Einstein}
suffices to exclude every polarization.  Indeed,
\Cref{lem:anticanonical-kernel} would give a kernel on $-K_{V_5}=2H$.
Thus no positive multiple of the K\"ahler--Einstein metric on $V_5$
\cite{CheltsovShramov2009} is projectively induced.

\begin{remark}
The space of $\operatorname{SU}(2)$-invariant Hermitian forms on
$H^0(V_5,H)^*\simeq\Sym^6\CC^2$ has real dimension one.
On $H^0(V_5,2H)^*$ it has dimension three.  Indeed, the hyperplane
sequences in the proof of \Cref{lem:section-count} and Kodaira
vanishing give $h^0(V_5,2H)=7+6+10=23$.
By \eqref{eq:hilbert-lower} the restriction of quadrics has rank
at least $10+3\cdot4=22$.  Its source $\Sym^2(\Sym^6\CC^2)$ has
irreducible summands of dimensions $13,9,5,1$ by Clebsch--Gordan.
Equivariance forces the first two to occur in the image.  Their
invariant complement in the target is a trivial line.  Hence
\[
 H^0(V_5,2H)^*\simeq\Sym^{12}\CC^2\oplus\Sym^8\CC^2\oplus\CC.
\]
The line argument allows zero and negative coefficients on these summands.
\end{remark}

Together with \Cref{prop:V5-45}, the threefold obstruction
gives the classification in degree five without any restriction
on the polarization.

\Needspace{3\baselineskip}
\begin{corollary}\label{cor:quintic-all-polarizations}
Let $(Y^n,H)$, $n\ge3$, be a smooth polarized del Pezzo manifold of
degree five.  If $Y$ carries a K\"ahler--Einstein metric induced by a
holomorphic isometric immersion into a finite-dimensional complex
projective space, then
\[
 (Y,H)\simeq\bigl(\Gr(2,5),\OO_{\Gr(2,5)}(1)\bigr).
\]
Up to an automorphism, the metric is $m$ times the standard Pl\"ucker
metric for an integer $m\ge1$.  Every such multiple occurs, and its
linearly full realization is the complete system $|mH|$, up to a
projective-unitary transformation.
\end{corollary}

\begin{proof}
Here $H$ is ample.  To apply Fujita's classification directly, note
that $\Delta(Y,H)=n+H^n-h^0(Y,H)=1$.  Indeed, Kodaira vanishing
gives the roots $-1,\ldots,-(n-2)$ of the Hilbert polynomial.
Serre duality, the leading coefficient and $\chi(\OO_Y)=1$ then give
\[
 \chi(tH)=\binom{t+n-2}{n-2}
       \left(1+\frac{5t(t+n-1)}{n(n-1)}\right).
\]
In particular $h^0(Y,H)=\chi(H)=n+4$.  Fujita's degree-five
classification \cite[Corollary~12.17 and Theorem~12.18]{Fujita1981}
now gives $Y=V_5^n$ with $3\le n\le6$.
The dimensions four and five are excluded by \Cref{prop:V5-45}, and
dimension three by \Cref{cor:V5-all-polarizations}.
Thus $Y=\Gr(2,5)$, whose Picard group is generated by $H$.
The immersion has polarization $mH$ for some integer $m\ge1$.
The standard Pl\"ucker metric is K\"ahler--Einstein, and its multiple
by $m$ is induced by the degree-$m$ Veronese composition.
By Bando--Mabuchi uniqueness \cite[Theorem~A(ii)]{BandoMabuchi1987},
every K\"ahler--Einstein metric in this class is the pullback of
that multiple by an automorphism.
Finally, \Cref{cor:homogeneous-complete} and Calabi rigidity identify
the linearly full realization with the complete system $|mH|$.
\end{proof}

The obstruction also applies to regular quantization, which
requires all sufficiently large integral multiples of one fixed
metric to be balanced.  We state the argument in a form that will
also apply to complete intersections.

\begin{corollary}\label{cor:V5-csck-quantization}
Let $Y$ be a compact connected K\"ahler manifold with
$H^{1,1}(Y,\mathbb R)=\mathbb R c_1(Y)$ and $c_1(Y)\ne0$.
If $Y$ admits no projectively induced K\"ahler--Einstein metric
in any polarization, then it admits no projectively induced
K\"ahler metric of constant scalar curvature and no regular
quantization.  In particular both exclusions hold for $V_5$.
\end{corollary}

\begin{proof}
By the cohomological hypothesis and the $\partial\bar\partial$-lemma,
the Ricci form of a
constant-scalar-curvature metric differs from a constant multiple of its
K\"ahler form by $i\partial\bar\partial f$ for a global real function
$f$.  Taking the trace shows that $\Delta f$ is constant.  Integration
makes this constant zero, and compactness makes $f$ constant.
Thus the metric is K\"ahler--Einstein, proving the first assertion.

Suppose $g$ admits a regular quantization.  For all large $m$
the balanced metric $mg$ has constant Rawnsley function.
Hence the coefficient $a_1$ in the Tian--Yau--Zelditch expansion
is constant, so $g$ has constant scalar curvature
\cite[Section~1, (1)--(2)]{CannasAgheduLoi2019}.  The coherent
states map for $mg$ pulls back the Fubini--Study form of
\cite[Section~4, (10)]{CannasAgheduLoi2019} to $m\omega_g$.
That form uses $i/(2\pi)$ in place of our $i/2$.  Thus
$\pi m g$ is projectively induced and still has constant scalar
curvature, contradicting the first assertion.

For $V_5$ the cohomological condition follows from weak Lefschetz,
and \Cref{cor:V5-all-polarizations} supplies the obstruction.
\end{proof}

Thus $V_5$ cannot provide a nonhomogeneous compact example for the
regular quantization question of Cannas Aghedu and Loi
\cite[Section~1]{CannasAgheduLoi2019}.

\section{Fixed divisors and cyclic covers}\label{sec:cyclic}

Let a finite-order automorphism fix a divisor $D$ pointwise.
Along $D$ the Einstein equation relates the tangential metric to a
single normal coefficient of the anticanonical kernel.  By adjunction
this coefficient is itself a kernel on $-K_D$.  The resulting
restriction on $D$ applies in particular to the ramification divisor
of a cyclic cover.

\begin{theorem}[Obstruction from a fixed divisor]\label{thm:fixed-obstruction}
Let $Y^n$, $n\ge2$, be a compact connected complex manifold carrying
a projectively induced K\"ahler--Einstein metric.  Suppose a
finite-order automorphism fixes a smooth connected divisor $D$
pointwise and acts nontrivially on its normal line.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The bundle $-K_D$ is globally generated and nontrivial.
It admits a Hermitian kernel $Q$ with positive diagonal such that
$Q$ divides its signed Gram kernel $W_Q$.
\item If $n\ge3$ and $D$ is isomorphic to a smooth hypersurface
of degree $d$ in $\PP^n$, then $d\le n-1$.
\end{enumerate}
\end{theorem}

In \textup{(ii)} the embedding of $D$ need have no relation to the
projective immersion of $Y$.  Adjunction and \textup{(i)} already
give $d\le n$.  At $d=n$ the bundle $-K_D$ is the hyperplane bundle,
and it is the divisibility in \textup{(i)} that excludes this case.

\subsection{Restriction to a fixed divisor}

We first work with a kernel invariant under the automorphism.
Write $P$ for its restriction and $Q$ for its mixed normal
derivative.  In the following formula, as throughout, the restriction
of a kernel to $D$ means its restriction to $D\times\bar D$.

\begin{lemma}[Restriction to a fixed divisor]\label{lem:fixed-divisor}
Let $Y^n$, $n\ge2$, be compact and connected, and let $R$ be a
Hermitian kernel on $-K_Y$ with positive diagonal, $g_R>0$ and
$\Ric(g_R)=2g_R$.  Suppose a finite-order automorphism preserving
$R$ fixes a smooth connected divisor $D$ pointwise and acts
nontrivially on its normal line.  Set $L=(-K_Y)|_D$ and $P=R|_D$.
In equivariant coordinates the mixed normal derivative of $R$
defines a Hermitian kernel $Q$ on $L-N_{D/Y}=-K_D$.
Both $P$ and $Q$ have positive diagonal, $g_P=g_R|_D>0$, and
\begin{equation}\label{eq:fixed-divisor}
 W_PQ=cP^n,\qquad
 -\partial\bar\partial\log\det g_P=\partial\bar\partial\log Q
 \qquad(c>0).
\end{equation}
\end{lemma}

\begin{proof}
The normal multiplier is a root of unity $\zeta\ne1$, constant
on $D$ by connectedness.  Averaging local coordinates over the
cyclic group with the corresponding characters gives coordinates
$(z,w)$ in which $D=\{w=0\}$ and the action is
$(z,w)\mapsto(z,\zeta w)$.  Use the anticanonical frame
$\partial_{z_1}\wedge\cdots\wedge\partial_{z_{n-1}}\wedge\partial_w$.
In these frames on the two factors put
\[
 Q(z,\bar t)=
 \left.\partial_w\partial_{\bar v}
 R\bigl((z,w),(\bar t,\bar v)\bigr)\right|_{w=v=0}.
\]
The two frame characters cancel.  Invariance therefore makes both
first normal derivatives vanish along $D\times\bar D$.

On an overlap the change of coordinates has the form
\[
 z'=\psi(z)+O(w^2),\qquad w'=a(z)w+O(w^2).
\]
Its Jacobian determinant is invariant under the action, so it has
no linear term in $w$ and restricts to $a\det D\psi$.  In the
coefficient of $R$ the change of anticanonical frame contributes
this determinant.  Differentiation in $w'$ cancels the factor $a$.
The conjugate calculation on the second factor proves the asserted
transformation law for $Q$.  For an involution, pure quadratic terms
in the normal variables may occur, but they do not contribute to $Q$.

Along $D$ the metric matrix has tangential block $g_P$ and normal
entry $Q/P$, with mixed entries zero.  In particular $Q$ has positive
diagonal.  Restricting \eqref{eq:signed-gram-power} gives on the diagonal
\[
 cP^n=W_R|_D=P^{n+1}\frac QP\det g_P=QW_P.
\]
Polarization gives the kernel identity.  Since $W_P=P^n\det g_P$
on the diagonal, logarithmic differentiation gives the other
identity in \eqref{eq:fixed-divisor}.
\end{proof}

At this stage $Q$ has positive diagonal.  We make no assumption
on the sign of $g_Q$.  A toric analogue of the first identity occurs in Di Scala and
Sombra \cite[Definition~3.13 and Theorem~3.14]{DiScalaSombra2026}.
There the monomials in the first lattice layer next to a facet
supply the normal factor.  Their Proposition~3.19 shows how the
generalized Einstein condition passes to faces.

\subsection{Divisibility of the signed Gram kernel}

The first identity in \eqref{eq:fixed-divisor} forces $P$ to
vanish wherever $Q$ vanishes.  For the divisibility of $W_Q$ we
can allow arbitrary multiplicities in the divisor of $Q$.
For a related calculation of orders in a logarithmic Hessian
in two Laurent variables, see Huang \cite[Lemma~4.1]{Huang2026}.

\begin{lemma}\label{lem:fixed-divisibility}
Let $X$ be a compact connected complex manifold of dimension $m\ge1$.
Let $P$ and $Q$ be Hermitian kernels with positive diagonal on
a line bundle $L$ and on $-K_X$, respectively.  If
\[
 W_PQ=cP^{m+1},\qquad c\ne0,
\]
then $Q\mid W_Q$.  If in addition the zero divisor of $Q$ is
reduced, then $P=QT$ for a Hermitian kernel $T$ on $L+K_X$
with positive diagonal.
\end{lemma}

\begin{proof}
At a general point of a component of the zero divisor of $Q$ on
$X\times\bar X$, let $s$ and $\nu$ be the orders of $Q$ and $P$.
Then $(m+1)\nu\ge s>0$.  In local frames $P^s=Q^\nu u$ for a
holomorphic unit $u$.  Put $a=\nu/s$.  The matrices of mixed
logarithmic derivatives in the two variables satisfy
\[
 g_P=a g_Q+E,\qquad E_{i\bar j}=s^{-1}\partial_i\partial_{\bar j}\log u,
\]
where $E$ is holomorphic.  Using the coordinate frame of $-K_X$,
we have $\det g_P=c/Q$.  Taking the Schur complement of the entry
$Q$ gives
\[
 cQ^m=Q^{m+1}\det g_P
 =\det\begin{pmatrix}
 Q & (Q_{\bar j})\\
 (aQ_i) & (aQ_{i\bar j}+QE_{i\bar j})
 \end{pmatrix}
 \equiv a^m W_Q\pmod{Q}.
\]
The congruence is modulo the full ideal $(Q)$, since every entry
of $QE$ belongs to this ideal.  As $m\ge1$ and $a\ne0$, the order
of $W_Q$ is at least $s$.  Thus $W_Q/Q$ has no divisorial poles
and is holomorphic on the smooth product.

If the divisor is reduced, $\nu\ge1$ on each component gives
$Q\mid P$.  The quotient inherits Hermitian symmetry and positivity
on the diagonal.
\end{proof}

The distinction between the two conclusions is necessary.
For the standard hyperplane kernel $P$ on $\PP^1$ take $Q=P^2$.
Then $W_P$ is a nonzero constant and $W_PQ=cP^2$, but $Q\nmid P$.

\subsection{The hypersurface case}

We now show that the divisibility just proved is impossible
for a hyperplane kernel on a smooth hypersurface of degree at least
three.  The key point is that its signed Gram kernel pairs the
gradients of a defining polynomial.  A general fiber of the gradient
map would supply too many distinct linear factors.

\begin{lemma}\label{lem:hypersurface-gram}
Let $X^m\subset\PP^{m+1}$, $m\ge1$, be a smooth hypersurface of
degree $d\ge3$.  If $Q$ is a Hermitian kernel on $H=\OO_X(1)$
with positive diagonal, then $Q\nmid W_Q$.
\end{lemma}

\begin{proof}
Write $X=\{f=0\}$.  By the hypersurface exact sequence,
\[
 H^0(\PP^{m+1},\OO(j))\simeq H^0(X,jH)\qquad(0\le j<d).
\]
Thus $Q$ is the restriction of a bilinear form
$\widetilde Q(x,\bar y)=x^{\mathsf T}A\bar y$ with Hermitian
matrix $A$.  The projective radical misses $X$ by positivity
on the diagonal.  Since every projective line meets $X$, we have
$\rank A\ge m+1$.

For a local lift $\xi$ of $X$, the wedge
$\xi\wedge\xi_{z_1}\wedge\cdots\wedge\xi_{z_m}$ represents,
under the identification
$\bigwedge^{m+1}\CC^{m+2}\simeq(\CC^{m+2})^*$ given by a volume
form, a covector proportional to $df_\xi$.  Indeed, both annihilate
the tangent space to the cone.  The components of the wedge and
the partial derivatives of $f$ are sections of the same bundle
$K_X+(m+1)H=(d-1)H$, and neither tuple has a common zero on $X$.
The proportionality factor is therefore constant.

By \Cref{lem:signed-gram}, $W_Q$ is the restriction, up to a
nonzero constant, of the pairing $\widetilde W_Q$ of the gradients
of $f$ by the cofactor matrix of $A$.  Indeed, this is the matrix of
$\bigwedge^{m+1}A$ in the dual coordinates, even when $A$ is singular.
If $Q\mid W_Q$, lift the quotient in bidegree $(d-2,d-2)$ by the
above restriction isomorphism in both variables.  Injectivity in
bidegree $(d-1,d-1)$ then gives
$\widetilde Q\mid\widetilde W_Q$ on the ambient product.

Consider the gradient map
\[
 \nabla f:\PP^{m+1}\longrightarrow\PP^{m+1},
 \qquad [x]\longmapsto[f_{x_0}(x):\cdots:f_{x_{m+1}}(x)].
\]
Its coordinates have no common zero by Euler's identity and
smoothness of $X$.  Since $(\nabla f)^*\OO(1)=\OO(d-1)$ is ample,
no fiber contains a curve.  Thus the map is finite and surjective
of degree $(d-1)^{m+1}$.  In particular $\widetilde W_Q$ is
nonzero, since the cofactor matrix is nonzero.

If $\rank A=m+1$, the cofactor matrix has rank one, so
$\widetilde W_Q$ is the product of a polynomial in $x$ and a
polynomial in $\bar y$.  The bilinear form $\widetilde Q$ is
irreducible since its rank is at least two.  It cannot divide
this product.

If $\rank A=m+2$, the cofactor matrix is nonsingular.  Over
$\CC$ the gradient map is generically \'etale, so its general
fiber consists of $(d-1)^{m+1}$ distinct points $y_j$.
The polynomials $\widetilde W_Q(\cdot,\bar y_j)$ are proportional
because the gradients are proportional, and are nonzero by
surjectivity.  Thus the linear forms $\widetilde Q(\cdot,\bar y_j)$
divide a single nonzero polynomial of degree $d-1$.  They are
pairwise nonproportional since $A$ is nonsingular.  This contradicts
$(d-1)^{m+1}>d-1$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:fixed-obstruction}]
Hulin's compact positivity theorem makes $Y$ Fano.  By
\Cref{lem:compact-group-normalization} we may arrange that the
automorphism preserves the projectively induced metric.  Its
normalized anticanonical kernel $R$ is then invariant by
\Cref{lem:anticanonical-kernel,lem:kernel-uniqueness}.
Applying \Cref{lem:fixed-divisor,lem:fixed-divisibility} gives a
kernel $Q$ on $-K_D$ with positive diagonal and $Q\mid W_Q$.
Its support has no base points, so $-K_D$ is globally generated.

If $-K_D$ were trivial, $Q$ would be constant in a global
trivialization.  By \eqref{eq:fixed-divisor}, $g_P$ would be
Ricci-flat.  A positive multiple of $g_P$ is the restriction to $D$
of the projectively induced metric.  This contradicts Hulin's
compact positivity theorem \cite{Hulin2000} on $D$, since
$\dim D\ge1$.  This proves \textup{(i)}.

If $D\subset\PP^n$ is a smooth hypersurface of degree $d$, adjunction
gives $-K_D=(n+1-d)H$.  By \textup{(i)}, $d\le n$.  For $d=n\ge3$,
$Q$ is a kernel on $H$, contrary to \Cref{lem:hypersurface-gram}.
\end{proof}

The dimension restriction in \Cref{thm:fixed-obstruction}\textup{(ii)}
is necessary.  An
involution of $\PP^2$ can fix a line pointwise, and the
anticanonical embedding of that line is a conic.

\subsection{Cyclic covers}

We consider cyclic covers obtained by taking the $\ell$th root
of a section of $\ell dL$.  Thus $Y$ is given by $y^\ell=f$ in the
total space of $dL$, where $f$ cuts out the smooth branch divisor.
For the reduced ramification divisor, adjunction often suffices to apply
\Cref{thm:fixed-obstruction}\textup{(i)}.

\Needspace{3\baselineskip}
\begin{corollary}\label{cor:cyclic-cover-index-range}
Let $Z$ be a smooth connected Fano manifold of dimension at least two,
and let $L$ be an ample line bundle with $-K_Z=rL$, where
$r\in\mathbb Z_{>0}$.  Let $\ell\ge2$ and $d\ge1$, and let
$\pi:Y\to Z$ be the smooth cyclic cover of degree $\ell$ branched
over a smooth member of $|\ell dL|$.
If $r\le\ell d$, then no K\"ahler--Einstein metric on $Y$ admits
a holomorphic isometric immersion into a finite-dimensional complex
projective space.
\end{corollary}

\begin{proof}
The cover is connected since
$\pi_*\OO_Y=\bigoplus_{j=0}^{\ell-1}\OO_Z(-jdL)$ and $L$ is ample.
Put $H=\pi^*L$.  The reduced ramification divisor $D$ is cut out
by the covering coordinate, a section of $dH$.  A generator of the
deck group fixes $D$ pointwise and multiplies the normal coordinate
by a primitive $\ell$th root of unity.  The canonical bundle formula
and adjunction give
\[
 -K_Y=\bigl(r-(\ell-1)d\bigr)H,\qquad -K_D=(r-\ell d)H|_D.
\]
On each component of $D$ the latter bundle is antiample if
$r<\ell d$ and trivial if $r=\ell d$.  Both cases contradict
\Cref{thm:fixed-obstruction}\textup{(i)}.
\end{proof}

In particular, if $-K_Z=\ell L$, the cyclic cover branched over
a smooth anticanonical divisor is excluded by the equality case
$d=1$.  This excludes every smooth special Gushel--Mukai threefold,
since its base is the quintic del Pezzo threefold with
$-K_Z=2L$ and its branch divisor belongs to $|2L|$.

For covers of projective space the ramification divisor is itself
a hypersurface.  Part~\textup{(ii)} of \Cref{thm:fixed-obstruction}
therefore gives one more dimension than the index bound.

\Needspace{3\baselineskip}
\begin{corollary}\label{cor:projective-cyclic-covers}
Let $\ell\ge2$, $d\ge1$ and $1\le n\le\ell d$.  Let
$\pi:Y\to\PP^n$ be the cyclic cover of degree $\ell$ obtained
by taking the $\ell$th root of a section of $\OO_{\PP^n}(\ell d)$
with smooth zero divisor.  Then $Y$ admits a projectively induced
K\"ahler--Einstein metric if and only if $\ell d=2$.
\end{corollary}

\begin{proof}
If $\ell d=2$, then $\ell=2$ and $d=1$.  The cover is a smooth
quadric in $\PP^{n+1}$, with $n=1$ or $2$, and the standard
quadric metric gives the assertion.

Suppose $\ell d\ge3$.  For $2\le n<\ell d$ apply
\Cref{cor:cyclic-cover-index-range} with $r=n+1$ and $L=\OO(1)$.
If $n=\ell d$, the reduced ramification divisor maps isomorphically
onto the smooth degree-$n$ branch hypersurface in $\PP^n$.
It is connected and the deck generator acts nontrivially on its
normal line.  Thus \Cref{thm:fixed-obstruction}\textup{(ii)}
excludes a projectively induced K\"ahler--Einstein metric.
Finally, for $n=1$ the canonical bundle formula gives
\[
 -K_Y=\bigl(2-(\ell-1)d\bigr)\pi^*\OO_{\PP^1}(1).
\]
The coefficient is nonpositive, contradicting Hulin's compact
positivity theorem if the metric were projectively induced.
\end{proof}

\Needspace{3\baselineskip}
\begin{corollary}\label{cor:quartic-double-solids}
Neither a smooth quartic double solid nor a double cover of $\PP^4$
branched over a smooth quartic threefold admits a projectively induced
K\"ahler--Einstein metric in any polarization.
\end{corollary}

\begin{proof}
Take $\ell=d=2$ in \Cref{cor:projective-cyclic-covers}.
The two cases use parts \textup{(i)} and \textup{(ii)} of
\Cref{thm:fixed-obstruction}, respectively.
\end{proof}

For a degree-$n$ hypersurface in $\PP^{n+1}$, symmetry in one
coordinate suffices.

\begin{corollary}\label{cor:cyclic-index-two-hypersurface}
Let $Y\subset\PP^{n+1}$ be a smooth hypersurface of degree $n\ge3$.
If its equation has the form $F(y^\ell,x_0,\ldots,x_n)=0$
for some $\ell\ge2$, then $Y$ admits no projectively induced
K\"ahler--Einstein metric in any polarization.  This includes the
cyclic hypersurfaces $y^n+f(x_0,\ldots,x_n)=0$.
\end{corollary}

\begin{proof}
The derivative in $y$ vanishes on $y=0$, so this hyperplane
cuts out a smooth connected degree-$n$ hypersurface in $\PP^n$.
Multiplication of $y$ by a primitive $\ell$th root of unity fixes
it pointwise and acts nontrivially on its normal line.
Apply \Cref{thm:fixed-obstruction}\textup{(ii)}.
\end{proof}

All smooth degree-$n$ hypersurfaces in $\PP^{n+1}$ for $n\ge3$
admit K\"ahler--Einstein metrics by the uniform K-stability theorem
of Abban and Zhuang \cite[Theorem~1.1]{AbbanZhuang2022} and the
Yau--Tian--Donaldson theorem.  For the Fermat family, existence
was already known by Tian's theorem.

\begin{corollary}\label{cor:fermat-index-two}
For $n\ge3$, the Fermat hypersurface
\[
 \{x_0^n+\cdots+x_{n+1}^n=0\}\subset\PP^{n+1}
\]
admits K\"ahler--Einstein metrics, but none of their positive constant
multiples is induced by a holomorphic isometric immersion into a
finite-dimensional complex projective space.
\end{corollary}

\begin{proof}
For existence see \cite[Theorem~4.3]{Tian1987}.
The projective obstruction follows from
\Cref{cor:cyclic-index-two-hypersurface}, with
$f=x_0^n+\cdots+x_n^n$.
\end{proof}

\section{Fixed curves and complete intersections in~coordinate~powers}
\label{sec:powers}

Arezzo, Ghigi and Pirola
\cite[Proposition~3.2 and Corollary~3.1, pp.~196--197]{AGP2006}
used coordinate projections and their
ramification divisors to prove the existence of K\"ahler--Einstein
metrics on smooth Fano complete intersections defined by diagonal
equations of the same degree.  These include all smooth intersections
of two quadrics in $\PP^5$.  We use the same symmetries to test
projective induction.

Hano's theorem \cite[p.~197]{Hano1975} concerns the metric induced
by the given complete-intersection embedding.  In dimension at least
three an embedding by a subsystem of $|mH|$ with $m>1$ cannot itself
have complete-intersection image, since weak Lefschetz would make
$mH$ primitive.  The obstruction below is independent of the
polarization.  It comes from a curve fixed pointwise by a finite group.

\begin{theorem}\label{thm:fixed-curve}
Let $Y$ be a compact connected complex manifold of dimension at least two
carrying a projectively induced K\"ahler--Einstein metric.
For any finite group of holomorphic automorphisms of $Y$, every
one-dimensional connected component of the common fixed locus
is isomorphic to $\PP^1$.
\end{theorem}

\begin{proof}
Let $C$ be such a component for the group $\Delta$.
Since $Y$ is Fano by Hulin's theorem,
\Cref{lem:compact-group-normalization} allows us to take the metric
to be $\Delta$-invariant.  The normalized metric of
\Cref{lem:anticanonical-kernel} is then invariant as well.
By \Cref{lem:kernel-uniqueness} the natural action on $-K_Y$
preserves its kernel $R$.  Put $P=R|_{C\times\bar C}$.

Where $R(x,\bar y)\ne0$, the mixed logarithmic Hessian of $R$
pairs $T_xY$ and $T_{\bar y}\bar Y$ perfectly.  Indeed, in the
coordinate frames of $-K_Y$, \Cref{lem:signed-gram} and
\eqref{eq:signed-gram-power} give
\[
  \det\bigl(\partial_{x_i}\partial_{\bar y_j}\log R\bigr)
       =W_R/R^{n+1}=c/R,\qquad n=\dim Y.
\]
Frame changes contribute separate logarithms and leave the pairing
unchanged.  At a pair of fixed points the pairing remains perfect
on the invariant subspaces.  Given a nonzero invariant vector,
pair it nontrivially with a second vector and average the latter
over $\Delta$.  The value of the pairing is unchanged.
A finite action is locally linearizable at a fixed point by averaging
a chart against the inverse tangent representation.  Thus along $C$
the invariant tangent space is precisely the tangent line of $C$.
In local coordinates $z,v$ on $C,\bar C$ it follows that
\[
             h=\partial_z\partial_v\log P\ne0
                   \qquad\text{wherever }P\ne0.
\]

Fix a general point of $\bar C$ and contract this pairing with
a nonzero tangent vector there.  We get a meromorphic differential
on $C$.  We claim that it has no zeros and has at least one pole.
Indeed, $P$ is nonzero on the diagonal, so no fiber of either
projection is contained in its zero divisor.  Each fiber meets
that divisor since $-K_Y$ is ample.  Every irreducible component
therefore dominates both factors.  The singular points of the reduced divisor and the
ramification points of both projections on its normalization
form finite sets.  A general fiber avoids their images.

At such a point write $P=f^a u$, where $f$ is a reduced local
equation, $a\ge1$ and $u$ is a unit.  Since $f_z f_v\ne0$, the term
$-a f_z f_v/f^2$ in $h$ gives a double pole, regardless of $a$.
If there are $s$ distinct intersection points, the degree of the
differential gives $2g(C)-2=-2s$.  Thus $g(C)=0$.
\end{proof}

The proof also gives $s=1$.  For a related one-variable calculation
in the toric setting, see Di Scala and Sombra
\cite[Proposition~4.1]{DiScalaSombra2026}.

\subsection{Complete intersections in coordinate powers}

For the next application it suffices to have symmetries in $n-1$
coordinates.  Setting them equal to zero cuts out the fixed curve.

\begin{proposition}\label{prop:two-quadrics-all-polarizations}
Let $Y^n\subset\PP^{n+c}$ be a smooth complete intersection of
$c\ge1$ hypersurfaces of degrees $d_i\ge2$, with $n\ge2$.
Suppose that in some coordinates $Y$ is cut out scheme-theoretically
by $c$ equations of these degrees which are polynomials in
\[
      x_1^{\ell_1},\ldots,x_{n-1}^{\ell_{n-1}},x_n,\ldots,x_{n+c+1},
      \qquad \ell_j\ge2 .
\]
Then $Y$ admits a projectively induced K\"ahler--Einstein metric
if and only if it is a quadric hypersurface.
In particular, a smooth intersection of two quadrics admits no
such metric in any polarization.
\end{proposition}

\begin{proof}
Let $\prod_{j=1}^{n-1}\mu_{\ell_j}$ rotate the first $n-1$
coordinates independently and fix the others.  This finite group
preserves each defining equation.  The section $C$ given by
$x_1=\cdots=x_{n-1}=0$ is nonempty by the projective dimension
theorem.  Along $C$ the first $n-1$ Jacobian columns vanish.
The remaining columns therefore have rank $c$, so $C$ is a smooth
complete intersection curve in $\PP^{c+1}$, hence connected.
In any chart with a remaining coordinate nonzero the common fixed
set is exactly $C$ in that chart.  Thus $C$ is a connected component
of the fixed locus.

By \Cref{thm:fixed-curve} a projectively induced Einstein metric
would force $C$ to be rational.  With $H=\OO_Y(1)$, adjunction gives
\[
          K_C=\left(\sum_{i=1}^c(d_i-1)-2\right)H|_C.
\]
The coefficient can be negative only for a single quadric, which
carries the standard induced metric in suitable coordinates.
Finally, two quadrics with smooth complete intersection can be
diagonalized simultaneously \cite[Proposition~2.1, pp.~36--37]{Reid1972},
so we may take every $\ell_j=2$.
\end{proof}

For surfaces the exclusion also follows from
\cite[Theorem~1.1]{CaibarLoiSurfaces}.  For diagonal equations of
the same degree, the coordinate sections above are among the
fixed loci studied in \cite[Section~4.2, Proposition~3]{HidalgoEtAl2024}.

When all coordinates occur through powers of the same order, the
quotient by the coordinate rotations also gives a criterion for
the existence of K\"ahler--Einstein metrics.

\begin{proposition}\label{prop:coordinate-cover-existence}
Let $Y\subset\PP^N$ be a smooth Fano complete intersection of
positive dimension and codimension $c\ge1$, cut out scheme-theoretically by
\[
 F_j(x_1^\ell,\ldots,x_{N+1}^\ell)=0,\qquad 1\le j\le c,
\]
for some $\ell\ge2$.  Let $Z\subset\PP^N$ be defined by
$F_1=\cdots=F_c=0$.  Then $Z$ is smooth and Fano.
If $Z$ admits a K\"ahler--Einstein metric, then so does $Y$.
\end{proposition}

\begin{proof}
Consider the finite surjective map
\[
 \pi:Y\longrightarrow Z,\qquad [x_i]\longmapsto[x_i^\ell].
\]
In a chart $x_h=1$, Euler's identity expresses column $h$ of
the homogeneous Jacobian on $Y$ in terms of the other columns.
The columns with $x_i=0$ vanish.  Hence there is a nonzero
${c\times c}$ minor using only $i\ne h$ with $x_i\ne0$.  The chain
rule gives a nonzero minor in the same columns for the equations
of $Z$.  Thus $Z$ is smooth, since $\pi$ is surjective.
Put $d_j=\ell\deg F_j$ and $H=\OO_Y(1)$.
By adjunction
\[
 -K_Y=aH,\qquad a=N+1-\sum_{j=1}^c d_j>0.
\]
Since $Z$ has defining degrees $d_j/\ell$, it too is Fano.

Suppose $Z$ carries a K\"ahler--Einstein metric.  We apply the
covering criterion of Arezzo, Ghigi and Pirola
\cite[Proposition~2.4, p.~190]{AGP2006}.  The fibers are precisely
the orbits of $(\mu_\ell)^{N+1}/\mu_\ell$, with the diagonal
subgroup in the denominator.  If $s$ coordinates
vanish, solve for the same $c$ nonzero coordinates on both sides
using the minor above.  Taking powers is locally invertible in
each remaining nonzero coordinate.  Thus the local form is
\[
 (z,w_1,\ldots,w_s)\longmapsto(z,w_1^\ell,\ldots,w_s^\ell).
\]
In particular the locus with all coordinates nonzero is dense.
The group acts freely there, so $\pi$ is Galois.
Its ramification divisor is
$(\ell-1)\sum_i(Y\cap\{x_i=0\})$, numerically equivalent to
$-\beta K_Y$ with $\beta=(N+1)(\ell-1)/a$.
The density of a pulled-back volume form is a positive smooth factor
times $\prod_{j=1}^s|w_j|^{2(\ell-1)}$.  Integrability of its
negative power of exponent $\alpha>0$ along the ramification
divisor reduces in each normal coordinate to
\[
     \int_0^\epsilon r^{1-2\alpha(\ell-1)}\,dr<\infty
             \quad\Longleftrightarrow\quad\alpha(\ell-1)<1 .
\]
The supremum in
\cite[(40)--(42), p.~190]{AGP2006} is therefore $1/(\ell-1)$, and the
required inequality $\ell-1<\beta$ follows from $a<N+1$.
\end{proof}

For diagonal equations of degree $d$, taking $\ell=d$ makes $Z$ a
linear space.  Existence also follows from
\cite[Proposition~3.2, pp.~196--197]{AGP2006}.

\Needspace{3\baselineskip}
\begin{corollary}\label{cor:diagonal-examples}
Let $Y^n\subset\PP^{n+c}$, $n\ge2$, be a smooth complete
intersection of $c\ge1$ hypersurfaces of degree $d\ge2$,
diagonal in the same coordinates.  If $2\le c(d-1)\le n$, then
$Y$ admits K\"ahler--Einstein metrics, but no positive multiple
of any such metric is projectively induced.
\end{corollary}

\begin{proof}
By adjunction $-K_Y=(n+1-c(d-1))H$ is ample.
Take $\ell=d$ in \Cref{prop:coordinate-cover-existence}.
Then $Z=\PP^n$, so $Y$ admits a K\"ahler--Einstein metric.
Since $c(d-1)\ge2$, \Cref{prop:two-quadrics-all-polarizations}
excludes projective induction, also after rescaling.
\end{proof}

The covering in this corollary is the generalized Fermat construction
\cite[Section~2.2]{HidalgoEtAl2024}.  Zhuang uses this quotient to prove
K-stability for Fano Fermat hypersurfaces of degree at least three
and for smooth Fano complete intersections of two quadrics
\cite[Corollary~4.17 and its proof, pp.~220--221]{Zhuang2021}.

For the Fano complete intersections excluded in every polarization
above, weak Lefschetz gives $H^{1,1}(Y,\mathbb R)=\mathbb R c_1(Y)$
when $n\ge3$.  Thus \Cref{cor:V5-csck-quantization} excludes
projectively induced metrics of constant scalar curvature and
regular quantizations as well.

\section{Recovering projective embeddings}\label{sec:recovery}

Recall that $H=qB$, $-K_Y=pB$ and $d=(n+1)q-p$.
Up to positive constants, the projective, Gauss and anticanonical
kernels are $S^q$, $S^d$ and $S^p$, respectively, for the common
root $S$ of \Cref{lem:common-root}.  Since $S^q$ and $S^d$ are sums
of squared norms, so is $S^m$ for every $m$ in the semigroup
\[
 \langle q,d\rangle=\{iq+jd:i,j\in\mathbb Z_{\ge0}\}.
\]

\Needspace{3\baselineskip}
\begin{proposition}\label{prop:recovery-scales}
Keep the notation of \Cref{lem:common-root} and let $R$ be the kernel
of \Cref{lem:anticanonical-kernel}.  For every positive
$m\in\langle q,d\rangle$, the metric $(m/q)g$ is induced by an
embedding given by a subsystem of $|mB|$.  This holds in particular
for every positive integer $m\ge(q-1)(d-1)$.  Hence $\ell g_R$
is induced by a projective embedding for every integer
\[
 \ell\ge\max\left\{1,\left\lceil\frac{(q-1)(d-1)}{p}\right\rceil\right\}.
\]
For all sufficiently large $m$ one can use the complete system
$|mB|$, and for all sufficiently large $\ell$ the complete system
$|-\ell K_Y|$.
\end{proposition}

\begin{proof}
For $m=iq+jd>0$ with $i,j\ge0$, the kernel
\[
 F^iG^j=a^ib^j S^m
\]
is a sum of squared norms of products of projective and Pl\"ucker
coordinates.  Its logarithm induces $(m/q)g$, so the corresponding
map is an immersion, hence an embedding by
\Cref{prop:polarization-decomposition}.

Suppose now that $m\ge1$ and $m\ge(q-1)(d-1)$.  Since
$\gcd(q,d)=1$, choose $0\le j<q$ with $jd\equiv m\pmod q$.
Then $m-jd\ge1-q$ is a multiple of $q$, so $m=iq+jd$ with $i\ge0$.
This includes $d=0$, when $q=1$.  Taking $m=\ell p$ gives the
asserted range for $\ell g_R$ since $g_R=(p/q)g$.

For this choice of $j$, the products above span $H^0(Y,mB)$ for
all sufficiently large $m$.  Indeed, let $W_j$ be the span of the
products of $j$ Pl\"ucker coordinates, with $W_0=\CC$.
Since $W_j$ is base-point-free and $\varphi$ is an embedding,
evaluation gives a surjection
\[
 W_j\otimes\OO_{\PP^N}\longrightarrow\varphi_*\OO_Y(jdB).
\]
Twist by $\OO_{\PP^N}(i)$ and apply Serre vanishing to the kernel.
The resulting map on sections is surjective for all sufficiently
large $i$, uniformly in the finitely many $j$.  Thus $S^m$ has a
positive definite coefficient matrix in a basis of $H^0(Y,mB)$.
After a change of basis the complete system induces $(m/q)g$.
Taking $m=\ell p$ again gives the assertion for $|-\ell K_Y|$.
\end{proof}

Without an initial projective immersion, positive curvature and
strict Cauchy--Schwarz suffice to recover embeddings by all sufficiently
large powers.  We use the line bundle case of a theorem of
Catlin and D'Angelo \cite[Theorem~1]{CatlinDAngelo1999}.

\begin{proposition}\label{prop:recover}
Let $L$ be a holomorphic line bundle over a compact connected complex
manifold $Y$ and $P$ a Hermitian kernel on $L$ with positive diagonal.
Suppose that $g_P>0$ and
\[
 |P(x,\bar y)|^2<P(x,\bar x)P(y,\bar y)\qquad(x\ne y).
\]
Then for every sufficiently large integer $m$ the coefficient form
of $P^m$ on $H^0(Y,L^m)^*$ is positive definite.  In a suitable basis
the complete system $|L^m|$ gives an embedding inducing $mg_P$.
\end{proposition}

\begin{proof}
The diagonal of $P$ defines a Hermitian metric of negative
curvature on $L^{-1}$ since $g_P>0$.  Thus $L$ is ample.
The strict inequality concerns nonzero vectors over distinct
base points, as in the proof of
\cite[Proposition~2, (11)]{CatlinDAngelo1999}.  These are precisely
the two conditions \textup{(SGCS-1)} and \textup{(SGCS-2)} of
Tan and To \cite[p.~970]{TanTo2020}.

Apply the theorem of Catlin and D'Angelo in the form given in
\cite[Theorem~2.1, p.~972]{TanTo2020}, with the constant metric
on the trivial auxiliary line bundle.  For all large $m$, $P^m$
is a maximal sum of Hermitian squares.  In other words, we can
write $P^m$ as a sum of Hermitian squares of a basis of
$H^0(Y,L^m)$.  Hence the coefficient form is positive definite
on the full dual space.
Since $L^m$ is then very ample, the resulting embedding induces
$g_{P^m}=mg_P$.
\end{proof}

On the anticanonical bundle this gives a converse to
\Cref{lem:anticanonical-kernel}.

\begin{theorem}[Anticanonical characterization]
\label{thm:anticanonical-characterization}
Let $(Y,g_0)$ be a compact connected K\"ahler manifold with
$\Ric(g_0)=2g_0$.  The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Some positive constant multiple of $g_0$ is projectively induced.
\item There is a Hermitian kernel $R$ on $-K_Y$ with positive diagonal,
\[
 g_R=g_0 \quad\text{and}\quad
 |R(x,\bar y)|^2<R(x,\bar x)R(y,\bar y)\qquad(x\ne y).
\]
\item For every sufficiently large integer $\ell$, the complete
system $|-\ell K_Y|$ in a suitable basis gives an embedding
inducing $\ell g_0$.
\end{enumerate}
\end{theorem}

\begin{proof}
If $g=tg_0$ is projectively induced with $t>0$, then its Einstein
constant is $2/t$.  Hence \Cref{lem:anticanonical-kernel} gives
\textup{(ii)} with $g_R=g/t=g_0$.  Applying \Cref{prop:recover} to
$R$ gives \textup{(iii)}, which implies \textup{(i)}.
\end{proof}

Since constant rescaling preserves the isometry group, the compact
case of Loi and Zedda's homogeneity conjecture
\cite[Conjecture~4.2, p.~60]{LoiZedda2018} is equivalent to
homogeneity of every $(Y,g_0)$ satisfying
\Cref{thm:anticanonical-characterization}\textup{(ii)}.
This formulation connects the conjecture with Hermitian analogues
of Hilbert's seventeenth problem.  It imposes no definiteness
condition on the coefficient form of $R$ itself.

\subsection*{What remains of the homogeneity conjecture}

For a complete source, compactness would follow from positivity.
By \Cref{thm:hulin-package} and the observation following it, only
$\lambda<0$ remains to be excluded for $n\ge2$, and
\Cref{thm:ambient-bounds} then forces the span to have dimension
at least $2n+3$.  For a compact source the problem is to recognize
homogeneity from the normalized kernel $R$.  The bounds from Part~I
involve the support $U_S$ of the common root $S$.  We write $c=\dim U_S-1-n$, whereas $u=\dim U_R$ in
\cref{subsec:section-counts}.

\begin{corollary}\label{cor:remaining-range}
Suppose a compact connected K\"ahler--Einstein manifold $(Y^n,g)$
is projectively induced and is not homogeneous.  Let $B$ be the
bundle of the common root, $D=B^n$, $-K_Y=pB$ and
$\kappa=n+1-p$.  Denote by $c$ the codimension of the support
embedding of the root.  Then $n\ge3$, $c\ge4$ and
\[
            D\ge n+4,\qquad \kappa\ge3,\qquad
            D\ge c(\kappa-1)+2.
\]
If $c=4$, then $n\le5$.  If $n\ge2c-1$, then $\kappa\ge4$, $c\ge5$ and
\[
 2c-1\le n\le3c-4,\qquad
 D\ge c\left\lceil\frac{n-c}{2}\right\rceil+2.
\]
\end{corollary}

\begin{proof}
Curves and surfaces are homogeneous by
\cite[Theorem~13]{Calabi1953} and
\cite[Theorem~1.1]{CaibarLoiSurfaces}.  If $c\le3$, then $n\ge3\ge2c-3$, and
\Cref{lem:root-secants,thm:main} give homogeneity.  Thus $c\ge4$,
and $D\ge n+4$ by \Cref{thm:root-degree}.  As in its proof,
$\kappa\le1$ would give projective space or a quadric.  If
$\kappa=2$, then $D\ge7$ and \Cref{thm:fujita-high-degree}
gives either the blowup excluded by Matsushima in the proof of
\Cref{prop:degree-ge-six} or $\PP^3$ polarized by $\OO(2)$.
The invariant metric argument in \Cref{thm:root-degree} also
applies to the latter.  Thus $\kappa\ge3$, and
\Cref{lem:root-genus} gives the degree estimate.

If $c=4$ and $n\ge6$, then $n\ge2c-3$.  By \Cref{lem:root-secants}
the root therefore gives a full isometric embedding of $(Y,g/q)$
in $\PP^{n+4}$, contrary to \Cref{prop:codimension-four-reduction}.

If $n\ge2c-1$, the root induces a projective immersion with Gauss
factor $\kappa$ by \Cref{lem:root-secants}, so $\kappa<c$ by
\Cref{thm:ambient-bounds}.
For $\kappa=3$, \Cref{lem:mukai-count} would give $D=2c+2\le n+3$.
Thus $\kappa\ge4$ and $c\ge5$.  The equality cases in
\Cref{thm:line-bound} are homogeneous, so
$n\le2\kappa+c-2\le3c-4$.  Substitution in
$D\ge c(\kappa-1)+2$ gives the last bound.
\end{proof}

For a compact counterexample, Lee's threefold theorem
\cite[Theorem~1.1]{Lee2026} improves the lower bound in
\Cref{cor:remaining-range} to $n\ge4$.  In particular, if the
support embedding of the common root has codimension four,
only dimensions four and five remain.

If $n>2c$, such a counterexample would also contradict the
conjecture on lines in \cref{sec:lines}.  In that range one could
try to use the polarized Gauss identity \eqref{eq:common-power}
to constrain the hyperplanes tangent along a line.  Even when the
dual is a hypersurface, special tangent hyperplanes can have
positive-dimensional contact loci.

In larger codimension a degree bound alone cannot account for all
homogeneous examples.  For the Segre embedding of $(\PP^1)^n$
with its Einstein product metric we have
\[
               B=H,\qquad D=n!,\qquad c=2^n-1-n .
\]
Moreover, \Cref{thm:anticanonical-characterization} allows
arbitrarily high anticanonical multiples of the same normalized
metric.  It remains to understand the restrictions imposed by
\eqref{eq:signed-gram-power} on a kernel of large support, even
in the absence of symmetries with fixed curves or divisors.

\raggedbottom

{\small
\medskip
\noindent\textsc{Mirel Caib\u{a}r}\\
Department of Mathematics, The Ohio State University,\\
1760 University Drive, Mansfield, OH 44906, USA\\
\emph{Email address:} \href{mailto:caibar@math.ohio-state.edu}{\texttt{caibar@math.ohio-state.edu}}

\medskip
\noindent\textsc{Andrea Loi and Roberto Mossa}\\
Dipartimento di Matematica e Informatica, Universit\`a di Cagliari,\\
Via Ospedale 72, 09124 Cagliari, Italy\\
\emph{Email addresses:} \href{mailto:loi@unica.it}{\texttt{loi@unica.it}} (A.~Loi),
\href{mailto:roberto.mossa@unica.it}{\texttt{roberto.mossa@unica.it}} (R.~Mossa)
\par}

\end{document}